\documentclass[11pt,a4paper]{article}
\usepackage{anyfontsize}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{array,booktabs}
\usepackage[margin=2.5 cm]{geometry}
\usepackage{enumerate,needspace}
\usepackage{graphicx,tikz}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[noabbrev,nameinlink]{cleveref}
\hypersetup{
  pdfstartpage=29,
  pdfstartview=Fit,
  pdfkeywords={Section 4.9, Higher-order terms in the self-intersection},
  pdftitle={Dual intersection graphs for semistable models of modular curves},
  pdfauthor={Paolo Dolce, Paul Alexander Helminck, Pietro Mercuri},
  pdfsubject={With applications to stable Faltings heights and essential minima}
}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\spc}{\mathrm{sp}}
\newcommand{\nsc}{\mathrm{ns}}
\newcommand{\stomega}{\overline\omega_{\mathrm{st}}^{\,2}}
\newcommand{\arxiv}[1]{\mbox{arXiv:} \href{https://arxiv.org/abs/#1}{\nolinkurl{#1}}}

\definecolor{Ucolor}{HTML}{157E85}
\definecolor{Rcolor}{HTML}{B67527}
\definecolor{AScolor}{HTML}{356AA0}
\definecolor{Hcolor}{HTML}{7554A4}
\definecolor{Ocolor}{HTML}{72808D}

\tikzset{
  vertex/.style={
    draw, rounded corners=2pt, align=center, thick,
    minimum height=8mm, inner sep=4pt, font=\small
  },
  ordinary/.style={
    vertex, draw=gray, fill=gray!6,
    minimum width=18mm, font=\scriptsize
  },
  U/.style={
    vertex, draw=Ucolor, fill=Ucolor!8, minimum width=11mm
  },
  R/.style={
    vertex, draw=Rcolor, fill=Rcolor!9, minimum width=11mm
  },
  H/.style={
    vertex, draw=Hcolor, fill=Hcolor!8, minimum width=26mm
  },
  AS/.style={
    vertex, draw=AScolor, fill=AScolor!7, minimum width=26mm
  },
  count/.style={
    fill=white, inner sep=2pt, align=center, font=\scriptsize
  }
}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\theoremstyle{plain}
\newtheorem{lemma}[definition]{Lemma}
\newtheorem{theorem}[definition]{Theorem}
\newtheorem{corollary}[definition]{Corollary}
\newtheorem{proposition}[definition]{Proposition}
\newtheorem*{tamewidth}{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[definition]{Remark}
\newtheorem{example}[definition]{Example}

\numberwithin{equation}{section}

\title{Dual intersection graphs for\\
       semistable models of modular curves\\[0.4cm]
       \small With applications to stable Faltings heights and essential minima}
\author{Paolo Dolce \and Paul Alexander Helminck \and Pietro Mercuri}
\date{}
\begin{document}

\maketitle
\begin{abstract}
Let $N$ be a positive integer. For every prime $p>3$, we determine
the polarized metric graphs of semistable models of $X_0(N)$,
$X_1(N)$, $X_{\spc}(N)$ and $X_{\nsc}(N)$ at $p$. We use the
results of \cite{Wei}, \cite{Hel} and \cite{DHM} to compute the
genera of the irreducible components and the lengths of the edges
of the dual intersection graphs. As an application, we obtain asymptotic formulas for the stable
self-intersection of the Arakelov canonical divisor in all four
families as $N$ tends to infinity through integers coprime to $6$.
In the last section we explain how to adapt the calculation to
residue characteristic $3$, where the automorphism group of the
supersingular elliptic curve acts wildly on the deformation disk.
\end{abstract}

\makeatletter
\@starttoc{toc}
\makeatother

\section{Introduction}

Let $p>3$ be a prime and let $M$ be a positive integer prime to $p$.
The special fiber at $p$ of the model of $X_0(pM)$ constructed
by Deligne and Rapoport \cite{DR} consists of two copies of $X_0(M)$
which intersect at the supersingular points. The dual
intersection graph thus has two vertices, with one edge joining
them for every supersingular point of $X_0(M)$.

We are interested in what happens to this description if we replace
$pM$ by $p^nM$ with $n\geq 2$. On a suitable semistable model we
now have $2n$ ordinary components, which we can describe in terms
of Igusa curves. The single edge associated to a supersingular
point of $X_0(M)$ is replaced by a tree. The vertices corresponding
to the ordinary components occur as leaves in each of these trees.
We obtain the dual intersection graph by identifying the
corresponding leaves.

For applications in Arakelov geometry, we also need to know the
genus of the normalization of each irreducible component and the
thickness of each node.
We view these as the weights of the vertices and the lengths of the
edges of the dual intersection graph, respectively. We refer to the
resulting graph as a \emph{polarized metric graph}.

In \cite{DHM}, we showed how to determine the polarized metric graph
of a semistable model of an arbitrary modular curve at a prime $p>3$.
In this paper, we carry out the group-theoretic calculations needed
to make this description explicit for $X_0(N)$. We do the same for
$X_1(N)$ and for the modular curves $X_{\spc}(N)$ and $X_{\nsc}(N)$
associated to the split and nonsplit Cartan subgroups. In particular,
we obtain a description in terms of trees for all four families.

Let $p>3$ and write $N=p^nM$ with $p\nmid M$. To determine
the graph at $p$, we may take $N$ arbitrary. In particular,
$M$ may be divisible by $2$ or $3$. We consider the compact modular curves
over $\mathbf C_p$ and normalize the valuation by $v_p(p)=1$.
For the Cartan curves we take the Cartan subgroups themselves.
Thus, in the split case, the two complementary cyclic subgroups
are ordered. In the nonsplit case we use the unramified quadratic
algebra at every prime dividing $N$.

\begin{theorem}\label{thm:graphs}
Let $p>3$ be a prime, let $N\geq 1$ and write $N=p^nM$ with
$p\nmid M$. For each of the four modular curves $X$ above, the
constructions in Sections~\ref{sec:zero}--\ref{sec:ns} give the
polarized metric graph of a semistable model of $X$ at $p$.

If $n=0$, the graph consists of a single vertex of weight $g(X)$.
Suppose that $n\geq 1$ and let $S$ be the number of geometric
supersingular points of the corresponding modular curve of level
$M$ at $p$. Then the graph is obtained from $S$ trees by identifying
the leaves corresponding to the same ordinary component. The
number $r$ of ordinary components is given by
\[
\begin{array}{@{}ccccc@{}}
\toprule
 X&X_0(N)&X_1(N)&X_{\spc}(N)&X_{\nsc}(N)\\ \midrule
 r&2n&\displaystyle\sum_{i=0}^{n}\varphi(p^{\min(i,n-i)})&4n&2 .\\
\bottomrule
\end{array}
\]
In particular, the first Betti number of the graph is $(S-1)(r-1)$.
If $g(X)\geq 2$, we obtain the graph of the stable model by
contracting the rational tails and suppressing the rational vertices
of valence two after the identifications.
\end{theorem}

Indeed, the first tree contributes no cycles and each subsequent
tree meets the preceding ones in the same $r$ vertices. This gives
the formula for the first Betti number. To determine the genus of
$X$, we have to add the genera of the irreducible components to
this number.

Figure~\ref{fig:cartans} illustrates this for the two Cartan curves
of level $25$ at $5$. Both graphs are trees. In both cases
we have two ordinary components of genus $6$ on the stable model
and two Hermitian curves of genus $10$. For $X_{\spc}(25)$ we
have in addition eight Artin--Schreier curves of genus $2$. We
thus find
\[
    g(X_{\spc}(25))=2\cdot 6+2\cdot 10+8\cdot 2=48,\qquad
    g(X_{\nsc}(25))=2\cdot 6+2\cdot 10=32.
\]

As an application of Theorem~\ref{thm:graphs}, we compute the
stable self-intersection of the Arakelov canonical divisor.
Both this computation and that of the stable Faltings height
require the graphs at all primes dividing $N$. We therefore assume
that $(N,6)=1$ in the arithmetic applications, so that
Theorem~\ref{thm:graphs} applies at each of these primes.

We assume that $g=g(X)\geq 2$ and
work over a number field over which $X$ has split semistable
reduction. We write
$\stomega$ for the self-intersection on the relatively minimal
regular semistable model, with the absolute normalization of
Section~\ref{sec:arithmetic}. We put
\[
    N_1=\prod_{p\parallel N}p.
\]

\begin{theorem}\label{thm:arith}
As $N$ tends to infinity through integers coprime to $6$, we have
\[
\begin{array}{@{}cl@{}}
\toprule
 X&\stomega/g\\ \midrule
 X_0(N)&2\log N+\log N_1+O(\log\log(3N))\\
 X_1(N)&3\log N+O(\log\log(3N))\\
 X_{\spc}(N)&4\log N+O(\log\log(3N))\\
 X_{\nsc}(N)&4\log N+O(\log\log(3N)).\\
\bottomrule
\end{array}
\]
For $(N,6)=1$ and $g\geq 2$, the corresponding exact formulas are given in
\eqref{eq:zero-square}, \eqref{eq:one-square},
\eqref{eq:split-square} and \eqref{eq:ns-square}, respectively.
\end{theorem}

For squarefree $N$ we have $N_1=N$, so that the leading term for
both $X_0(N)$ and $X_1(N)$ is $3g\log N$. If every prime dividing
$N$ occurs with exponent at least two, then $N_1=1$ and the leading
term for $X_0(N)$ is $2g\log N$. For $X_1(N)$ we still obtain
$3g\log N$. The difference comes from the finite intersections.
For $X_0(N)$, only the primes $p\parallel N$ contribute to the
leading term of these intersections, whereas for $X_1(N)$ every
prime dividing $N$ contributes.

For $X_{\spc}(N)$ the result follows from the isomorphism
$X_{\spc}(N)\simeq X_0(N^2)$, since no prime divides $N^2$
exactly once. We obtain the same asymptotic for $X_{\nsc}(N)$.
In fact, by \eqref{eq:split-asym}
and \eqref{eq:ns-asym}, for both Cartan curves we have
\[
    \frac{\stomega}{g}
    =4\log N-\sum_{p^n\parallel N}
      (1+\mathbf 1_{n\geq 2})\frac{\log p}{p}+O(1).
\]
Thus the difference between the two self-intersections, each
divided by the genus of the corresponding curve, is bounded as
$N$ varies.

\subsection{Related results in the literature}

For $X_0(N)$, the description of Deligne and Rapoport \cite{DR}
applies at every prime $p\parallel N$. The first case in which
additional components of positive genus can occur above the
supersingular points is thus $p^2\parallel N$. This case was
treated by Edixhoven \cite[Theorem~2.1.2]{Edi}. For
$p^3\parallel N$, we refer to Coleman and McMurdy \cite{CM} and
to the explicit description of the semistable covering of $X_0(p^3)$
in \cite[Theorems~9.2 and~9.4]{MC}. Tsushima determined the stable
reduction of $X_0(p^4)$ for $p\geq 13$ in \cite[Theorem~5.13]{Tsu}
and of $X_0(5^4)$ and $X_0(7^4)$ in \cite{Tsu57}. For the
construction of affinoids at higher powers of $p$, see
\cite{TsuTower}. In Section~\ref{sec:tame-indices} we compare
the thicknesses of the nodes above $j=0$ and $1728$ with those
in \cite{MC,Tsu}.

For the description of the ordinary components in terms of Igusa
curves, we use the integral models of Katz and Mazur
\cite[Chs.~12--13]{KM}. For the reduction of the covering
$X(p)\to X(1)$, see Bouw and Wewers \cite[Corollary~3.4]{BoW}.
Temkin \cite{Tem26} describes the blowup of the Katz--Mazur model
at the supersingular points by stabilizing the full marking by
torsion points. For quotients of the Deligne--Rapoport model by
Atkin--Lehner involutions at squarefree level, see Beneish and
Wen \cite{BeW}. In the case of $X_1(N)$, the local calculations
of Imai and Tsushima at level $\mathfrak p^3$
\cite[Propositions~3.1 and~4.7]{IT} can be compared with those
of Section~\ref{sec:one}.

For the two Cartan curves of prime level, Theorem~\ref{thm:graphs}
recovers the descriptions of Edixhoven and Parent
\cite[Theorems~3.4 and~4.3]{EP}. They also determine the
semistable reduction of the curves associated to the normalizers
of the Cartan subgroups \cite[Theorems~3.5 and~4.4]{EP} and study
the corresponding regular models over $\Zp^{\mathrm{ur}}$ in
\cite{EPreg}. We write $X_{\nsc}^+(p)$ for the quotient of
$X_{\nsc}(p)$ by the normalizer involution. As we explain in
Section~\ref{sec:ns}, this involution can already be seen on the
two ordinary components. It interchanges them if
$p\equiv 3\bmod 4$ and preserves each of them if $p\equiv 1\bmod 4$.

One application of these descriptions is the computation of local
heights. For instance, Balakrishnan, M\"uller and Vonk
\cite[Theorems~A and~B, \S3.2 and Theorem~3.8]{BMV} compute the
local heights at the primes of bad reduction that occur in
quadratic Chabauty for $X_{\nsc}^+(p)$. They determine the
rational points of these curves for $p=19,23,29,31$ and show
that all of them are CM points. For the earlier calculations at
levels $13$ and $17$, see \cite{BDMTV19,BDMTV23}. The horizontal
Jacquet--Langlands correspondence of \cite{BMV} gives the Hecke
action on the cohomology of the supersingular components. The
traces of this action occur in the formula of Betts and Dogra
\cite{BD} for the local height of a correspondence. For the
vertical corrections considered in this paper, it suffices to know
the polarized metric graph and the specializations of the cusps.

Related questions arise if one replaces the cusps by CM points.
Rebolledo and Wuthrich \cite{RW} use necklaces to study when
rational CM points on $X_{\nsc}^+(p)$ have the same reduction
away from $p$. Love, Studnia and Vonk
\cite[Theorems~A--C and \S4]{LSV} compute finite intersections of
CM divisors on nonsplit and mixed Cartan normalizer curves, also
at primes of bad reduction. In the determination of the rational
points of $X_{\nsc}^+(121)$, Jaswal
\cite[Lemmas~8.1 and~8.4]{Jas} computes the common parts of the
paths to CM points. At $3$, Ossen \cite[\S7]{Oss} determines the
reduction of a plane quartic quotient of $X_{\nsc}^+(27)$ used by
Balakrishnan, Betts, Hast, Jha and M\"uller
\cite[Theorem~3.4 and Figure~1]{BBHJM}. For $X_0(81)$, we
compare our calculation in Section~\ref{sec:three} with the
stable reduction obtained by McMurdy \cite{McM}.

We now turn to Theorem~\ref{thm:arith}. For squarefree $N$, the
asymptotic for $X_0(N)$ was obtained by Abbes and Ullmo \cite{AU}
and Michel and Ullmo \cite{MU}. In this case, Jorgenson and Kramer
\cite[Theorem~6.2]{JK} determined the asymptotic behavior of the
stable Faltings height of $J_0(N)$. For $X_1(N)$, Mayer
\cite[Proposition~7.6 and Theorem~7.7]{May} obtained a formula
in terms of two cusps and the leading term $3g\log N$ for odd
squarefree $N=N_0qr$ with $(q,r)=1$ and $q,r\geq 4$. Our
calculation in Section~\ref{sec:one} allows arbitrary exponents
of the primes dividing $N$. For estimates of canonical Green
functions at the cusps, see Majumder and von Pippich \cite{MvP}.

If $N$ is not squarefree, we have to distinguish between the
self-intersection on the minimal regular model over $\Z$ and the
stable self-intersection. For $N=p^r$, the former was studied by
Banerjee, Borah and Chaudhuri \cite{BBC} for $r=2$ and by Banerjee,
Chaudhuri and Majumder \cite{BCM} for $r=3,4$. For arbitrary $N$
coprime to $6$, Dolce and Mercuri \cite{DM} determined the
asymptotic on the minimal regular model over $\Z$. Jorgenson,
Kramer, Smajlovi\'c and Spilioti
\cite[Theorems~1.1 and~1.2, Remark~4.4]{JKSS} obtained a
second-order formula on this model and deduced a formula for the
Faltings height in the squarefree case. Their Theorem~4.6 also
treats the archimedean part of the Noether formula for $X_1(N)$
and $X(N)$ in the ranges considered by Mayer \cite{May} and
Grados and von Pippich \cite{GvP}, respectively. In the proof
of Theorem~\ref{thm:zero-asym}, we use their estimates on the
generic fiber and compute the finite intersections on a semistable
model over a number field.

For $X_0(p^2)$, Banerjee and Chaudhuri
\cite[Theorem~3.5 and Corollary~3.6]{BC} computed the stable
self-intersection. This also gives the result for $X_{\spc}(p)$.
For $p\geq 5$ and $r\geq 3$, Banerjee, Chaudhuri and Das
\cite[Theorem~2.1]{BCD} prove that $X_0(p^r)$ has semistable
reduction over an explicit number field. If $p\geq 13$ and there
are at least two supersingular points, they also give a lower
bound for the number of nodes and compute the effective resistance
between the cusps $0$ and $\infty$
\cite[Corollary~2.9 and Proposition~3.5]{BCD}.

For $r=3,4$ they obtain the asymptotic formula for the stable
self-intersection as $p$ tends to infinity. For $r\geq 5$ they
reduce the problem to estimating a Dirichlet integral on the graph,
see \cite[Proposition~3.8 and Theorem~3.9]{BCD}. The trees attached
to the pruned skeleton contribute to this integral, although they
do not affect the effective resistance between the two cusps.
In Remark~\ref{rem:remaining-energy} we compute the remaining
term $F_r$ of \cite[(3.21)]{BCD} using Lemma~\ref{lem:zero-asym}.
For the stable Faltings height and bounds for small points at
prime power level, see also \cite[Corollary~3.10 and
Theorems~4.7 and~4.9]{BCD}.

\subsection{The strategy}

We now explain how we determine the trees in
Theorem~\ref{thm:graphs}. We fix a supersingular point $P$ of the
modular curve of level $M$. We first consider the paths between
the ordinary components above $P$. These can be obtained from
the Bruhat--Tits tree by taking a quotient by the subgroup
corresponding to our level structure, see
\cite[Theorem~3.52 and \S4]{Hel}. This gives the part of the
graph above $P$ that occurs in the pruned skeleton.

To see what we still have to determine, consider $X_0(5^5)$ at $5$,
as in Figure~\ref{fig:five}. There is a single supersingular
$j$-invariant, namely $j=0$. The paths between the gray vertices
give the part of the graph described above. The genus of $X_0(5^5)$ is
$288$, whereas the sum of the genera of the components in this
part of the graph is only $4\cdot 6=24$. The remaining
contribution comes from the trees attached to the vertices
$U_k$ and $R_k$. For instance, the tree attached to $R_2$ contains
four curves of genus $2$, followed by twenty rational curves and
a further hundred curves of genus $2$. Its contribution to the
genus is thus $4\cdot 2+100\cdot 2=208$.

To find these trees we use the semistable covering of the
Lubin--Tate tower constructed by Weinstein \cite[\S\S4--7]{Wei}.
The vertices of the corresponding graph are represented by pairs
$[x,m]$, where $x$ is a CM point and $m$ is a nonnegative integer.
The vertices $U_k$ and $R_k$ correspond to $m=0$ for unramified
and ramified quadratic extensions of $\Qp$, respectively. We want
to know which vertices of level $m+1$ are adjacent to a given
vertex of level $m$ after we pass to the quotient.

Let $K_m$ and $K_{m+1}$ be the groups associated to $x$ and the
two consecutive levels, and let $\Gamma$ be the group by which
we take the quotient, all expressed in the same coordinates.
For a fixed CM field, the vertices we are looking for are
parametrized by the double coset space
\[
    (\Gamma\cap K_m)\backslash K_m/K_{m+1}.
\]
An element fixing a vertex need not act trivially on the
corresponding residue curve. For each representative we thus
determine the action of the stabilizer on this curve. For
instance, the same Hermitian curve can give rise to a curve of genus
$p(p-1)/2$, a curve of genus $(p-1)/2$ or a rational curve on
the quotient. For $X_0(N)$ the first two genera alternate along
the unramified branches of positive level in
Theorem~\ref{thm:zero}. For $X_1(N)$ all the unramified components
of positive level retained in Proposition~\ref{prop:one-reduction}
have genus $p(p-1)/2$.

We can now explain why the two Hermitian curves in
Figure~\ref{fig:cartans} occur in both graphs. For the split
Cartan curve of level $p^n$ we use the isomorphism with
$X_0(p^{2n})$. For the nonsplit Cartan curve of the same level,
the calculation at the vertex between the two ordinary components
gives precisely the unramified tree attached to the central vertex
for $X_0(p^{2n})$, see Section~\ref{sec:ns}. For $p=5$ and $n=2$
this tree has a single level above the root, with $(5+1)/3=2$
Hermitian curves of genus $10$.

It remains to determine the edge lengths. Consider an edge joining
two consecutive vertices on one of these branches. To each vertex
we associate the Shilov point of the corresponding affinoid.
The tropical quasi-logarithms of \cite{DHM} allow us
to determine their images in the framed deformation disk. We first
work over this disk, before taking the quotient by the automorphisms
of the prime-to-$p$ level structure. If the distance between the
images is $\Delta$ and the map on the corresponding annulus has
degree $E$, then the edge has length $\Delta/E$. We compute the
expansion factor $E$ as an index of two stabilizers, see
\eqref{eq:annular}.

For example, consider one of the two edges from $U_2$ to a
Hermitian curve in Figure~\ref{fig:five}. Here $p=5$, $n=5$,
$k=2$ and $m=1$. By \eqref{eq:increments} and
\eqref{eq:zero-slopes} we obtain
\[
    \Delta=\frac{1}{5(5+1)}=\frac{1}{30},\qquad
    E=5^{5-2-1}=25.
\]
The length of the edge is thus $1/750$. Note that the extra
automorphisms at $j=0$ permute the six branches at $U_2$ in two
orbits of length three. This accounts for the two edges in the
figure and leaves the length of either edge unchanged.

We can now see explicitly how such an edge contributes to the
self-intersection. Suppose that an edge of length $\ell$ separates
a tree of genus $G$ from the two cusps used in the calculation.
The degree of the canonical divisor of the graph on this tree
is $2G-1$, since the tree meets the rest of the graph in one
direction. The contribution of the edge to the Dirichlet integral
is therefore $\ell(2G-1)^2$, see \eqref{eq:bridge}. In our example
the two edges at $U_2$ together contribute
\[
    2\cdot\frac{1}{750}(2\cdot 10-1)^2=\frac{361}{375}.
\]
Since these edges do not affect the resistance between the cusps
and remain on the stable graph, their contribution to the
self-intersection is $-\frac{361}{375}\log 5$ by
\eqref{eq:twocusp} and \eqref{eq:threeB}. Thus we need to know
how the genera are distributed over the tree above $P$.

For the global calculation we take $(N,6)=1$. On $X_0(N)$ we
use the cusps $0$ and $\infty$. For $X_1(N)$ we take the average
over the two fibers above these cusps. For
$X_{\nsc}(N)$ the two ordinary components at $p$ correspond to
the two square classes of the norm of a primitive column modulo
$p$. We thus consider pairs of cusps whose norm classes are
distinct at every prime dividing $N$. We show in
Section~\ref{sec:ns-scattering} how this choice of cusps also
allows us to compute the average of the scattering constants.
For both $X_1(N)$ and $X_{\nsc}(N)$, we estimate the remaining
archimedean terms by comparing the Bergman density near the
cusps with that of a complete cylinder of period one, see
Section~\ref{sec:one-archimedean}.

\subsection{Outline of the paper}

In Section~\ref{sec:recipe}, we give the general procedure for
determining the polarized metric graph of a modular curve. In
Section~\ref{sec:arithmetic}, we express the self-intersection of
the Arakelov canonical divisor in terms of two cusps and explain
how to compute the resulting integrals on the graph.

In Section~\ref{sec:zero}, we carry out these calculations for
$X_0(N)$. We briefly explain the relation with our companion
paper. For the determination of the graph up to and including
Section~\ref{sec:zero-exhaustion}, we use only the geometric
results of \cite[\S\S2--4 and Appendix~A]{DHM}, in particular
the calculation of the projections of the Shilov points in
\cite[Theorem~1.1 and \S\S4.5--4.6]{DHM}. The orbit and
stabilizer calculations here give the tables in
\cite[\S\S5.1--5.4, Remark~5.6 and Proposition~5.11]{DHM}.
We use \cite[\S\S5--6]{DHM} starting in
Section~\ref{sec:zero-integrals}, where we compare the two
computations of the self-intersection. We proved the first row of
Theorem~\ref{thm:arith} in \cite[Theorem~6.21, (43)]{DHM}.
In Section~\ref{sec:zero-higher} we compute the higher-order terms
in this formula.
For the applications to the stable Faltings height and the
essential minimum of $X_0(N)$ for general $N$ coprime to $6$,
see \cite[Corollaries~1.2 and~1.3, Theorem~6.23 and Corollary~6.25]{DHM}.

In Sections~\ref{sec:one}, \ref{sec:sp} and~\ref{sec:ns}, we
determine the graphs and the self-intersections for $X_1(N)$,
$X_{\spc}(N)$ and $X_{\nsc}(N)$, respectively.

In Section~\ref{sec:three} we consider residue characteristic
$3$ separately. We first work on the framed deformation disk.
We then use a parameter coming from the Legendre family to
determine the effect of the wild automorphisms on the graph.
We illustrate the method for the maps $X(M)\to X(1)$ for
$M=3,4,5$. We determine the graph of $X_0(3^nM)$ at $3$ for
$n\geq 1$ and $3\nmid M$, and explain the modifications for the
other three level groups. For instance, for $X_0(63)$ we apply
Theorem~\ref{thm:graphs} at $7$ and Theorem~\ref{thm:threecyclic}
at $3$, see Example~\ref{ex:63}.

\Needspace{13\baselineskip}

\section{The polarized metric graph of a modular curve}\label{sec:recipe}

In this section we explain how to determine the dual intersection
graph of a semistable model of a modular curve, together with its
vertex weights and edge lengths. We first describe the ordinary
components and the paths between them. We then explain how to
determine the trees that we have to attach to these paths. We will
use the same procedure in each of the four cases considered in
Sections~\ref{sec:zero}--\ref{sec:ns}.

We use the semistable covering of \cite{Wei} and the actions on the
corresponding residue curves, with the conventions of
\cite[Definition~2.45, Remark~2.46 and Appendix~A]{DHM}.
By \cite[Theorem~4.34 and Remark~4.35]{DHM}, we know the lengths
of the images of the edges in the framed deformation disk. To
determine the lengths on the modular curve, it thus suffices to
calculate the corresponding expansion factors, see
\cite[Theorem~1.1 and its proof in \S4.6]{DHM}. We will see that
we can obtain these from the same stabilizers that we use to
determine the graph.

We fix a prime $p>3$ and put $\kappa=\overline{\F}_p$ and
$C=\widehat{\overline{\mathbf Q}_p}$. Let $G_0$ be a formal group
of height two over $\kappa$. We work on a fixed determinant
component of the infinite-level Lubin--Tate space associated to
$G_0$. As in \cite{DHM}, the framing is a quasi-isogeny from the
fixed formal group to the deformation. We put
\[
 D=\operatorname{End}(G_0)\otimes_{\Zp}\Qp,\qquad
 \mathcal G=\{(g,b)\in\GL_2(\Qp)\times D^\times:
                          \det g=\Nrd b\},\qquad G=\SL_2(\Zp).
\]
We use the right action of $\mathcal G$ on the two universal
covering coordinates given by
\[
    (X_1,X_2)^{(g,b)}=(b^{-1}X_1,b^{-1}X_2)g.
\]
When we take intersections in $\mathcal G$, we identify a subgroup
of $\SL_2(\Qp)$ with its product with $\{1\}$. We write
$P=(E,\eta_M)$ for a supersingular point of the modular curve of
level $M$, where $\eta_M$ denotes the prime-to-$p$ level structure.
The group $\Aut(E,\eta_M)$ acts on the framing through
$\OO_D^\times$.

Since $p\nmid M$, the $M$-torsion is finite \'etale and the
chosen level structure lifts uniquely with a framed deformation
of $E$. Thus the calculation on the framed disk is independent
of $M$. To pass to the modular curve we take the quotient by the
automorphisms preserving $\eta_M$. For $p>3$ even the full group
$\Aut(E)$ has order prime to $p$, so this last quotient is tame
for every $M$.

\subsection{The ordinary components}\label{sec:ordinary}

We write $N=p^nM$ with $p\nmid M$ and $n\geq 1$. In each of our
four examples we can prescribe the level structures at $p$ and
away from $p$ independently, before taking the quotient by the
common sign. Let $H\subset G$ be the inverse image of the subgroup
of $\SL_2(\Z/p^n\Z)$ fixing the chosen level structure at $p$.
For instance, for $X_1(N)$ we impose the condition
$h e_1\equiv e_1\bmod p^n$. At this point we have to distinguish a
generator from its negative, since the sign also acts on the
level structure away from $p$.

We first work with full level structure at $p$ and, if necessary,
an auxiliary full level structure away from $p$. On the ordinary
locus the connected part of the $p^n$-torsion determines a line in
$(\Z/p^n\Z)^2$. This line determines the ordinary component. Up to
Frobenius, a generator of the \'etale quotient gives the remaining
Igusa structure, see \cite[Chs.~12--13]{KM} and \cite[\S7]{Wei}.

We put
\[
 I_j=\{g\in G:g_{21}\in p^j\Zp\},\qquad I_0=G,\qquad
 B_\infty=\bigcap_{j\ge0}I_j
\]
and identify $G/I_n$ with the set of lines by sending a matrix to
the line generated by its first column modulo $p^n$. The ordinary
components of the quotient are thus parametrized by the finite set
\begin{equation}\label{eq:ends}
 H\backslash G/B_\infty=H\backslash G/I_n
       =H\backslash\PP^1(\Z/p^n\Z).
\end{equation}
Indeed, the image of $B_\infty$ modulo $p^n$ is the upper triangular
subgroup, and the kernel of reduction modulo $p^n$ is normal in $G$
and contained in $H$. Each of these components occurs in the
description above every supersingular point $P$.

To determine the genus of an ordinary component, we choose a line
in the corresponding orbit. Its stabilizer in $H$ acts on the
quotient by the line through a character with values in
$(\Z/p^n\Z)^\times$. Since the determinant is one, this character
is the inverse of the character on the line itself. In particular,
the two characters have the same image. We take the quotient of
the full Igusa curve by the action of this image on a generator
and by the action on the auxiliary level structure. The smooth
completion of the quotient gives the curve whose genus we need.

In the examples below we calculate the degree of the resulting
covering and the different at the supersingular points. Together
with the tame contributions at the other branch points, this gives
the genus by the Riemann--Hurwitz formula. For a level structure
in which the two conditions at $p$ and away from $p$ are dependent,
one can carry out the same calculation on a common fine cover.
In this case one takes the orbits of the pairs of level structures
and uses their simultaneous stabilizers.

\subsection{The paths between the ordinary components}\label{sec:paths}

We now fix a supersingular point $P$. We take the vertex of the
Bruhat--Tits tree corresponding to the standard lattice as our
origin. As above, we can identify the vertices at distance $j\geq 1$
from the origin with $G/I_j$ by considering lines modulo $p^j$.
The map which sends a vertex to the preceding vertex on the path
from the origin is then simply reduction modulo $p^{j-1}$.

On the quotient we thus join each element of $H\backslash G/I_j$
to its image in $H\backslash G/I_{j-1}$. For $j\ge n$ the maps
$H\backslash G/I_{j+1}\to H\backslash G/I_j$ are bijective. By
\eqref{eq:ends}, we can therefore complete each of the resulting
rays by the vertex corresponding to an ordinary component.

We subdivide each edge of the Bruhat--Tits tree at its midpoint.
The original lattice vertices and the new vertices correspond to
unramified and ramified CM points, respectively, at linking level
zero. We denote the two types of vertices by $U$ and $R$. These
are the vertices at which we will attach the trees of positive
linking level. Here the midpoint is taken with respect to the
combinatorial metric on the Bruhat--Tits tree.

To determine the metric on the modular curve, let $u$ be a parameter
on the framed deformation disk. We use $v_p(u)$ as our radial
coordinate. For a lattice vertex at distance $j$ from the origin
and a ramified vertex immediately following it, the corresponding
depths are, respectively,
\begin{equation}\label{eq:radial}
 t_j=\frac{p^{1-j}}{p+1},\qquad t'_j=\frac{1}{2p^j}.
\end{equation}
The ordinary boundary has depth zero. On the open interval
$(t_j,t_{j-1})$, the expansion factor corresponding to $HgI_j$ is
\begin{equation}\label{eq:base-slope}
 [I_j:I_j\cap g^{-1}Hg]
   =[G:H]\frac{\#(Hg I_j/I_j)}{[G:I_j]} .
\end{equation}
Indeed, by inversion of double cosets the index on the left hand
side is the cardinality of the corresponding monodromy orbit on
$G/H$, see \cite[Theorem~3.52 and Lemma~4.7]{Hel}. We obtain the
edge lengths by dividing the lengths of the image intervals by
this index. For $j\ge n$ the image of $I_j$ modulo $p^n$ is
independent of $j$, so we can compute the length of the remainder
of the ray in one step. We keep track of the intermediate vertices
until we have determined the trees attached to them.

\subsection{CM points and linking orders}\label{sec:linking-orders}

Let $x$ be a CM point with quadratic field $L$. The choice of a
basis of the rational Tate module gives an embedding $i_{1,x}$ of
$L$ into $M_2(\Qp)$, and the framing gives a second embedding
$i_{2,x}$ into $D$. We denote their product by $\Delta_x$. Let
$\sigma$ be the nontrivial element of $\Gal(L/\Qp)$ and let
$\mathfrak p_L$ be the maximal ideal of $\OO_L$. We use the
decompositions
\[
 \mathfrak A_x=\OO_L\oplus\OO_Lw_1,\qquad
 \OO_D=\OO_L\oplus\OO_Lw_2,\qquad w_i a=a^\sigma w_i .
\]
Here we identify the rational Tate module with $L$ and write
$\mathfrak A_x$ for the order preserving the lattice chain
$(\mathfrak p_L^j)_j$. This is a maximal order in the unramified
case and an Iwahori order in the ramified case. We choose $w_1$
with $w_1^2=1$. We take $w_2^2=p$ in the unramified case and
$w_2^2$ a nonsquare unit in the ramified case.

For $m\geq 0$ we put $r_m=\lceil m/2\rceil$. We put
$r'_m=\lfloor m/2\rfloor$ in the unramified case and $r'_m=r_m$
in the ramified case. In the notation of
\cite[Definitions~4.2.2 and 4.2.5]{Wei} and
\cite[Definition~2.47 and Remark~2.48]{DHM}, the linking order
and the corresponding group are given by
\begin{align}
 \mathcal L_{x,m}&=\Delta_x(\OO_L)+
  (\mathfrak p_L^m\times\mathfrak p_L^m)
  +(\mathfrak p_L^{r_m}w_1\times\mathfrak p_L^{r'_m}w_2),\nonumber\\
 K^1_{x,m}&=\bigl(\Delta_x(L^\times)\mathcal L_{x,m}^{\times}\bigr)
             \cap\mathcal G .\label{eq:linking}
\end{align}
For a fixed choice of basis we write $K_m=K^1_{x,m}$ and put
$D_m=\{h:(h,1)\in K_m\}$. If $m>0$, the condition that the
second coordinate be one forces the common diagonal factor to be
a unit. We thus obtain
\begin{equation}\label{eq:matrix-D}
 D_m=\SL_2(\Qp)\cap(1+\mathfrak p_L^m+\mathfrak p_L^{r_m}w_1).
\end{equation}
Indeed, if $h$ has determinant one, then
$h^{-1}=\Tr(h)I-h$, so that $h^{-1}$ satisfies the same lattice
condition as $h$.

We explain how we use these groups for CM points of nonmaximal
order. For example, let $x_0$ be a CM point of maximal order, put
$S=\diag(1,p)$ and choose $\Phi\in D^\times$ of reduced norm $p$.
For $x_k=x_0^{(S,\Phi)^{-k}}$, we obtain the groups at $x_k$ by
conjugating those at $x_0$ by $(S,\Phi)^k$. We can thus do the
calculation at $x_0$ if we conjugate both $G$ and $H$ in the
opposite direction. More precisely, for
$\gamma_j(h)=S^jhS^{-j}$ we use
\[
                     G_k=\gamma_{-k}(G),\qquad H_k=\gamma_{-k}(H)
\]
in the basis at $x_0$. For a lattice outside the chosen apartment
we also make the corresponding integral change of basis. Note
that $k$ is the conductor exponent in the original basis, whereas
$m$ is the linking level. In particular, we can vary $m$ while
keeping $k$ fixed.

\subsection{The branches at a CM vertex}\label{sec:directions}

We now determine the vertices of level $m+1$ adjacent to a given
vertex $[x,m]$. We refer to these as the children of $[x,m]$.
Recall from \cite[Definition~6.3.1]{Wei} that the vertex $[x,m]$
is the equivalence class of $(x,m)$ under the action of $K_m$.
For a fixed CM field we can represent a child by
$[x^{a^{-1}},m+1]$, where $a\in K_m$. The corresponding coset
is $aK_{m+1}$. The inverse in this expression allows us to use
left multiplication on the cosets for the right action on CM
points.

Let $\Gamma$ be the group acting in our chosen coordinates. We
denote the set of forward directions on the quotient by
$\mathcal D_\Gamma(x,m)$ and the stabilizer acting on the residue
curve of the child in the coordinates at $x$ by $\Gamma(a)$.
We then have
\begin{align}
 \mathcal D_\Gamma(x,m)&=(\Gamma\cap K_m)\backslash K_m/K_{m+1},
               \label{eq:children}\\
 \Gamma(a)&=a^{-1}(\Gamma\cap K_m)a\cap K_{m+1}.
               \label{eq:childstab}
\end{align}
Indeed, the stabilizer of $aK_{m+1}$ in $\Gamma\cap K_m$ is
$(\Gamma\cap K_m)\cap aK_{m+1}a^{-1}$. We obtain
\eqref{eq:childstab} by conjugating this group by $a^{-1}$.

At a ramified vertex of level zero we carry out this calculation
for each of the two ramified quadratic fields. The two fields
give the same midpoint. In fact, in the coordinates at the
reference point the two descriptions give the same bounds on the
same determinant fiber, see
\cite[Remark~4.35 and Appendix~A.1, (68)]{DHM}. The directions
leaving this midpoint still depend on the field. Similarly, if
the subgroup imposes a joint condition on two level structures,
we intersect the stabilizers before passing to their images at
finite level. The orbits of the two projections alone need not
determine the orbits of the subgroup.

Before we take the quotient by the congruence subgroup, the number
of children for a fixed field is given by the following table.
\begin{equation}\label{eq:raw}
\begin{array}{@{}cccc@{}}
\toprule
 {[K_m:K_{m+1}]}&m=0&m>0\text{ odd}&m>0\text{ even}\\ \midrule
 U&p(p^2-1)&p^3&p^3\\
 R\ \text{(one field)}&p^2-1&p&p^2 .\\
\bottomrule
\end{array}
\end{equation}
For $m=0$, we reduce the matrix and quaternion components and
divide out the common diagonal units. In the unramified case this
gives a set in bijection with $\SL_2(\F_p)$. In the ramified case
we obtain triples $(u,v,z)$ with $uv=z^{p+1}$ modulo common
$\F_p^\times$-scalars. This gives the first column.

For $m>0$, the additive indices of the successive orders are
$p^4$ and $p^{1+2(r_{m+1}-r_m)}$ in the unramified and ramified
cases, respectively. The proportions of units in two consecutive
orders agree. By the norm formula and the squares of scalars, the
images of $\det/\Nrd$ are $1+p^m\Zp$ and $1+p^{r_m}\Zp$,
respectively. We obtain the last two columns of \eqref{eq:raw} by
dividing the additive indices by the indices of these successive
images. Thus, to determine all the edges at a given vertex of the
infinite-level graph, we only have to do calculations in finite rings.

\begin{proposition}\label{prop:quaternion}
After projection to the framed deformation disk, a positive odd
unramified level has at least $p^2$ forward CM directions. An even
ramified level has at least $p$ such directions, with at least $p+1$
at level zero. These bounds hold for every conductor.
\end{proposition}
\begin{proof}
We put $P_m=\operatorname{pr}_D(K_m)$. The group of deck
transformations over the framed disk acts trivially on the
quaternion component. For this
group we thus have a surjection from \eqref{eq:children} to
$P_m/P_{m+1}$. To see that the directions counted in this way
are geometric, we can pass to a principal level at which the
finitely many edges at the given vertex are separated. The
points of the residue curve above any point of its quotient form
one orbit under the stabilizer. Moreover, each of the directions
contains the CM end of the corresponding translated ray.

For $j\ge0$ we put $B_j=(\OO_L+\mathfrak p_L^j\OO_Lw_2)^\times$.
We claim that $P_m=L^\times B_{r'_m}$. One inclusion follows
directly from the definition of the linking order. For the other,
let $m>0$ and let $a+bw_2\in B_{r'_m}$. We choose
$t\equiv1\bmod p$ satisfying
\[
 t^2=1-w_2^2 N_{L/\Qp}(b/a).
\]
In the unramified case $t-1$ is divisible by $p^{2r'_m+1}$ and
in the ramified case it is divisible by $p^{r'_m}$. In both cases
we have $a(t-1)\in\mathfrak p_L^m$. Thus $(at,a+bw_2)$ is a unit
of the linking order with the required determinant and reduced
norm. For $m=0$ we use the surjectivity of the determinant on
the units of the chain order.

The diagonal normalizes $B_j$ and we have
$B_j\cap L^\times B_{j+1}=B_{j+1}$. In the unramified case,
after multiplication by a diagonal unit, the coefficient of $w_2$
modulo the next power gives $[B_j:B_{j+1}]=p^2$. In the ramified
case the same calculation gives $p$ for $j>0$. For $j=0$ we
obtain $\F_{p^2}^\times/\F_p^\times$ by reduction. The levels
in the statement are precisely those for which $r'_m$ increases
when we pass from $m$ to $m+1$. Since conjugation preserves the
indices, the bounds are independent of the conductor.
\end{proof}

\subsection{The genera of the residue curves}\label{sec:residue-curves}

We have now determined the vertices above a given vertex. To
determine their weights, we use the action of the group in
\eqref{eq:childstab} on the corresponding residue curve.
We first recall the equations of the curves before taking the
quotient, up to perfection. In the last column we give the genus
$q$ of the smooth projective curve associated to each equation.
\[
\begin{array}{@{}cclc@{}}
\toprule
 \textnormal{Type}&m&\textnormal{Affine model or normalization}&q\\ \midrule
 U&0&xy^p-x^py=1&p(p-1)/2\\
 U&m>0&z^p+z=t^{p+1}&p(p-1)/2\\
 R&\text{odd}&z^p-z=t^2&(p-1)/2\\
 R&\text{even}&\PP^1&0\\
\bottomrule
\end{array}
\]
For $U$ and $m=0$, the homogenization of the equation gives a
smooth plane curve of degree $p+1$. For the two Artin--Schreier
equations we use the fact that if there is a single pole of order
$b$ coprime to $p$, then the different exponent is $(p-1)(b+1)$.
The genus is thus $(p-1)(b-1)/2$.

We recall the restrictions of the actions in
\cite[\S\S4.3, 5.5--5.7]{Wei} to the matrix subgroup. In the
unramified case, let $m>0$ and write an element of $D_m$ as
$1+p^m\gamma+p^{r_m}\beta w_1$. For even $m$ its action on
the Hermitian curve is given by
\[
       (z,t)\longmapsto
   (z+\bar\beta^{\,p}t+\bar\gamma,t+\bar\beta),\qquad
   \Tr(\bar\gamma)=\bar\beta^{\,p+1}.
\]
For odd $m$ it fixes $t$ and acts on $z$ by
$z\mapsto z+\bar\gamma^p$, where $\Tr(\bar\gamma)=0$. In
the ramified case, for $m=2s+1$, we obtain the translation
parameter of $h$ by dividing the field component of $h-1$ by
$\pi_L^{2s+1}$ and reducing modulo $\mathfrak p_L$.

In particular, if the group contains a nontrivial central translation,
the quotient is rational. For a noncentral subgroup of order $p$
in the unramified case, the genus of the quotient is $(p-1)/2$.
We will give the corresponding invariant functions in
Section~\ref{sec:zero}. More generally, we can either determine
the field of invariants or use the Riemann--Hurwitz formula
\[
       2g(C')-2=|J|(2g(C'/J)-2)
          +\sum_{x\in C'}\sum_{i\ge0}(|J_i(x)|-1),
\]
where $J$ is the image of the stabilizer in the automorphism
group of the residue curve $C'$ and the $J_i(x)$ are the lower
ramification groups.

We briefly explain why these computations give the genera of the
components at finite level. We use the comparison in
\cite[Lemma~6.4.2, Theorem~6.4.4 and \S7]{Wei}. For a further
finite quotient, the invariant field of the residue curve agrees
with the residue field of the quotient up to a purely inseparable
extension. Indeed, let $z$ be an invariant element of the residue
field. In the completed local field at a lift of the vertex we
choose a lift of $z$ and take its orbit polynomial under the
stabilizer. If $b$ is the order of the stabilizer, the reduction
of this polynomial is $(T-z)^b$. Its coefficients show that
$z^{p^{v_p(b)}}$ belongs to the residue field of the quotient.
A finite purely inseparable extension of a function field in one
variable over $\kappa$ preserves the genus. Note that we still
have to determine the action on the residue curve when the
corresponding orbit of vertices consists of a single element.

\subsection{The lengths of the edges in the attached trees}\label{sec:edge-lengths}

Let $\xi_{x,m}$ be the Shilov point of the affinoid associated
to $[x,m]$ and let $\eta_{x,m}$ be its image in the framed
deformation disk, see
\cite[Corollary~2.50 and Definitions~2.51 and~2.53]{DHM}.
Suppose that the image of $x$ has conductor exponent $k$.
We write $\Delta_{k,m}$ for the distance between
$\eta_{x,m-1}$ and $\eta_{x,m}$. By taking successive differences
of the depths in \cite[Theorem~4.34 and Remark~4.35]{DHM},
we obtain
\begin{equation}\label{eq:increments}
\begin{array}{@{}ccc@{}}
\toprule
 &m&\Delta_{k,m}\\ \midrule
 U&2j+1,\ j\ge0& p^{-\max(k-j-1,0)}/(p+1)\\
 U&2j,\ j\ge1& p^{1-\max(k-j,0)}/(p+1)\\
 R&2j+1,\ 2j+2,\ j\ge0&p^{-\max(k-\lceil j/2\rceil,0)}/4\\
\bottomrule
\end{array}
\end{equation}
Here $k$ is denoted by $s$ in \cite{DHM}. More precisely, we
have $\Delta_{k,m}=r_{k,m}-r_{k,m-1}$, where for $r_{k,0}$
we use Remark~4.35 of that paper. Thus for $m=1$ the distance
is $p^{-\max(k-1,0)}/(p+1)$ in the unramified case and $p^{-k}/4$
in the ramified case. For the ramified affinoids with $m$ even,
see also \cite[Proposition~A.1]{DHM}.

For instance, for an unramified canonical lift we have $k=0$.
The depths at levels $2j+1$ and $2j$ are then $j+1$ and
$j+p/(p+1)$, respectively. For a ramified canonical lift the
depth at level $m$ is $(m+2)/4$. In both cases the images are
Gauss points of disks centered at the chosen CM point. The
determination of the radii of these disks is where we use the
tropical quasi-logarithms.

We now compute the expansion factor $E_{x,m}$ on the edge from
$[x,m-1]$ to $[x,m]$. Let $D_{x,m}$ be the matrix stabilizer of
$[x,m]$ in the original rational Tate basis. Since the preceding
vertex is determined by $[x,m]$, this group also stabilizes the
directed edge. For the expansion factor and the length
$\ell_{x,m}$ of the edge we obtain
\begin{equation}\label{eq:annular}
 E_{x,m}=[G\cap D_{x,m}:H\cap D_{x,m}],\qquad
 \ell_{x,m}=\frac{\Delta_{k,m}}{E_{x,m}} .
\end{equation}
If we work in the basis at $x_0$ of
Section~\ref{sec:linking-orders}, we replace $G$ and $H$ by
$G_k$ and $H_k$, respectively. For a representative $aK_m$
we also conjugate both groups by the inverse of the matrix
component of $a$. If the resulting subgroup corresponding to $H$
is integral, we can instead use the map which forgets the level
structure in this new basis. In that case we have to recompute
both the projected length and the index in \eqref{eq:annular}.

To prove \eqref{eq:annular}, we pass to a sufficiently deep
principal level as in \cite[\S4.6]{DHM}. The degree of the map
from a given annulus to its image in either quotient is the order
of its effective stabilizer. Indeed, the lifts of a generic point
that lie in the given annulus form one orbit under this stabilizer.
The actions preserve the two ends of the annulus. For a finite
map of annuli the degree is the absolute value of the slope on
the skeleton, as one sees from the dominant exponent in the
Laurent expansion on a subannulus. The common principal subgroup
cancels when we take the ratio of the two degrees. This gives the
index in \eqref{eq:annular}. We obtain the length by dividing the
distance between the two images by this index. If an edge consists
of several such intervals, we first do this for each interval
and then add the lengths.

\subsection{The exceptional \texorpdfstring{$j$}{j}-invariants and stabilization}\label{sec:descent}

So far we have worked on the framed deformation disk. We now have
to take into account the action of $A_P=\Aut(E,\eta_M)$. We first
divide out the signs already contained in $H$. For $X_0(N)$ and
the two Cartan curves this gives a group of order $a_P=|A_P|/2$.
For $X_1(N)$ we use the full group of order $w_P=|A_P|$. The
sign acts trivially on the framed deformation disk itself.

For $p>3$, the automorphism groups of elliptic curves with
$j$-invariants $1728$ and $0$ have orders four and six,
respectively. To determine $A_P$ we have to check which of these
automorphisms preserve the given prime-to-$p$ level structure.
We obtain the corresponding mass formula by counting the orbits
of level structures with weight equal to the reciprocal of the
order of the stabilizer.

We take the quotient of the entire graph above $P$, including
the edges to the ordinary components. At each vertex we take
the quotient of the residue curve by its remaining stabilizer.
For a directed edge the length of its image is the length of the
edge multiplied by the order of the effective stabilizer on the
corresponding annulus. Indeed, for a tame cyclic action preserving
the ends we can choose an equivariant parameter. The corresponding
power of this parameter is then a parameter on the quotient. In
particular, if the group permutes the annuli freely, the length
of the image is the length of any one of the annuli in the orbit.

We can also see the change in the expansion factor directly on
the base. In a coordinate in which the action is linear, the
quotient map is given by $u\mapsto u^a$. The image of a disk
of center $b$ and depth $r$ has depth
\[
                      \min\{ar,r+(a-1)v_p(b)\}.
\]
This follows from the binomial expansion since $a$ is coprime
to $p$. In particular, once we leave the fixed segment the
expansion factor is one, see \cite[Remark~3.32]{DHM}. In the
following sections we determine the action on the first branches
explicitly.

Finally, we identify the vertices corresponding to the same
ordinary component. We now explain how to decide when we have
determined enough of the graph. We take a connected subgraph
containing the paths between the ordinary vertices and all
the vertices of positive genus found so far. For this subgraph
we compare
\begin{equation}\label{eq:exhaust}
   b_1+\sum_v q(v)\quad\text{with}\quad
   1+\frac{\mu}{12}-\frac{c}{2}-\frac{e_2}{4}-\frac{e_3}{3}.
\end{equation}
Here $\mu$ is the projective index, $c$ is the number of cusps
and $e_2,e_3$ are the numbers of elliptic points of orders two
and three, respectively. We obtain $c$ by counting the cycles of
the parabolic generator on the cosets, and $e_2,e_3$ by counting
the fixed cosets of the generators of orders two and three.
The right hand side of \eqref{eq:exhaust} is the genus of the
modular curve by the Riemann--Hurwitz formula.

If the two numbers agree, every remaining connected piece is a
tree of rational components attached at a single vertex. Until
we have proved this equality or obtained a separate bound on the
linking level, we have to continue the calculation even at a
vertex of genus zero. For instance, a rational component at an
even ramified level may meet several components of positive
genus at the next level. The procedure terminates if we increase
both the distance from the origin and the linking level. Indeed,
the genus is accounted for by a finite subgraph, and the
descriptions in \cite{Wei,Hel} include all its vertices of
positive genus and all its cycles.

For the intersection calculations we retain the components
containing the reductions of the marked cusps. To obtain the
unmarked stable graph in genus at least two, we successively
contract the rational tails and suppress the rational vertices
of valence two. In the latter operation we add the lengths of
the two incident edges.

\section{The self-intersection of the Arakelov canonical divisor}\label{sec:arithmetic}

We now explain how to use the polarized metric graph to compute
the finite contributions to the self-intersection of the Arakelov
canonical divisor. For $X_0(N)$ we will use the two cusps $0$ and
$\infty$. Since we will also apply the calculation to the other
three families, we first give the formula for two arbitrary
cusps satisfying the hypotheses of Proposition~\ref{prop:twocusp}.

The graph at $p$ determines the summand at $p$ in
\eqref{eq:twocusp}. To evaluate the sum over all $p\mid N$ in
Sections~\ref{sec:zero}--\ref{sec:ns}, we assume that $(N,6)=1$.
We make the same assumption for the stable Faltings height. Indeed,
the arithmetic Noether formula also involves the total length of
the stable graph at each prime dividing $N$, see \cite[\S6.7]{DHM}.

Let $X$ be one of the four modular curves and suppose that
$g=g(X)\geq 2$. We choose a number field $F$ over which the cusps
under consideration are rational and $X$ has split semistable
reduction. We divide all arithmetic intersection numbers by
$[F:\Q]$. We denote by $\stomega$ the self-intersection of the
relative dualizing sheaf with the Arakelov metric on the relatively
minimal regular semistable model. This number is unchanged if we
extend $F$ and resolve the resulting singularities. Here we use
the Arakelov metric before applying Zhang's admissible correction
\cite[Theorem~5.5]{Zha}.

On the complex curve, we write $G(x,y)$ for the canonical Green
function of mean zero with singularity $-\log|z(x)-z(y)|$ in a
local coordinate $z$. With this normalization the archimedean
contribution to the intersection of two sections is the average
of $G$ over the embeddings of $F$ into $\mathbf C$.

\subsection{The vertical divisors associated to two cusps}

Let $c$ and $b$ be two distinct cusps of $X$. For a prime $p$ we
write $\Sigma_p$ for the polarized metric graph of a semistable
model on which we have retained the components containing the
reductions of $c$ and $b$. We denote the corresponding vertices by
$c_p$ and $b_p$. We put $d=2g-2$ and consider the canonical
divisor $K$ of the graph, its Laplacian $L$ and the divisor
$D_c$ of degree zero given by
\[
 K=\sum_{v}(2q(v)-2+\val(v))[v],\quad
 L=\sum_{e=vw}\frac{(\mathbf e_v-\mathbf e_w)(\mathbf e_v-\mathbf e_w)^t}{\ell_e},
 \qquad D_c=K-d[c_p].
\]
Here $q(v)$ is the genus of the component corresponding to $v$,
$\ell_e$ is the length of the edge $e$ and $\mathbf e_v$ is the
coordinate vector at $v$. A loop contributes two to the valence.
We define $D_b$ in the same way as $D_c$.

We use the convention that $L$ is positive semidefinite. Its
kernel consists of the constant functions. We write $L^+$ for
the inverse of $L$ on their orthogonal complement, extended by
zero on the constants. We put
\begin{align}
 E_p(c,b)&=D_c^tL^+D_b,\qquad
 R_p=r(c_p,b_p)=([c_p]-[b_p])^tL^+([c_p]-[b_p]),\nonumber\\
 Z_p&=K-(g-1)([c_p]+[b_p]),\qquad
 \mathcal E_p=Z_p^tL^+ Z_p .\label{eq:centered}
\end{align}
The quantity $R_p$ is the effective resistance between $c_p$ and
$b_p$. To interpret $E_p(c,b)$, let $f$ and $h$ be solutions
of $Lf=D_c$ and $Lh=D_b$, respectively. We extend these functions
linearly along the edges. If we expand $f^tLh$ as a sum over the
edges, we obtain
\[
    E_p(c,b)=\int_{\Sigma_p}f'h'\,ds,
\]
where $ds$ denotes the length measure. In particular, the integral
is unchanged if we subdivide an edge. Since the derivatives are
independent of the additive constants, we can compute the integral
by fixing the values of $f$ and $h$ at one vertex and solving the
two resulting systems of linear equations. We refer to
$\mathcal E_p$ as the centered energy, since
$Z_p=(D_c+D_b)/2$.

Let $T_p$ be the sum of the lengths of the edges removed when we
contract the rational tails of the chosen model. We write
$\overline G$ for the archimedean average associated to $c$ and
$b$. We will also take averages over Galois-stable sets of pairs
of cusps for which the finite contributions agree. In this case
$\overline G$ denotes the corresponding average over pairs.
Finally, we put
\[
 H_X=-2\widehat h_\Theta([K_X-dc])
\]
for the N\'eron--Tate height term associated to the canonical
principal polarization. By the Manin--Drinfeld theorem
\cite{Man,Dri}, the class of $[c]-[b]$ is torsion, so that $H_X$
is independent of the choice of $c$.

\Needspace{13\baselineskip}
\begin{proposition}[Two cusps]\label{prop:twocusp}
Suppose that the sections corresponding to $c$ and $b$ are disjoint
on the chosen model and that their specializations at the places
above each $p$ agree up to a symmetry of the polarized metric
graph. Then
\begin{equation}\label{eq:twocusp}
 \stomega=-4g(g-1)\overline G+H_X+
             \sum_{p\mid N}(B_p+T_p)\log p ,
\end{equation}
where the rational coefficient $B_p$ is given by
\begin{align}
 B_p&=\frac{E_p(c,c)+E_p(b,b)-2gE_p(c,b)}{d}\nonumber\\
    &=-E_p(c,b)+dR_p=(g^2-1)R_p-\mathcal E_p .\label{eq:threeB}
\end{align}
\end{proposition}
\begin{proof}
Let $H_c$ and $H_b$ be the sections corresponding to the two
cusps and let $\overline\omega$ be the metrized dualizing sheaf
on the chosen regular semistable model. By adjunction, the
multidegree of $\omega-dH_c$ on the components of the special
fiber is $D_c$. We first determine a vertical divisor $V_c$
such that $\mathcal D_c=\overline\omega-dH_c+V_c$ has
intersection number zero with each irreducible component.

Let $v$ be a place above $p$ and let $e_v$ be its ramification
index. On the regular model each edge has length $1/e_v$, so the
geometric intersection matrix of the components is $-L/e_v$.
The vector of coefficients of $V_c$ at $v$ is therefore
$e_v L^+D_c$ up to a constant. We obtain $V_b$ in the same way.
It follows that
\[
 (V_c,V_b)=-\sum_{p\mid N}E_p(c,b)\log p,
 \qquad \sum_{v\mid p} e_v\log\mathrm N v=[F:\Q]\log p .
\]
Here we have used the second equality to sum the local
contributions over the places above $p$. At a prime of good
reduction we use the smooth model, on which the two cusps in our
applications have distinct reductions.

By the Faltings--Hriljac theorem and the arithmetic adjunction
formula \cite{Fal,Hri}, we have
\[
 H_X=(\mathcal D_c,\mathcal D_c)
    =(\overline\omega,\overline\omega)+d(d+2)(H_c,H_c)-(V_c,V_c).
\]
We have a similar equality for $b$. Since $H_c-H_b$ gives a
torsion class on the generic fiber, the self-intersection of
$\mathcal D_c-\mathcal D_b$ is zero. The orthogonality of this
divisor to the components thus gives
\[
 d^2(H_c-H_b,H_c-H_b)=(V_c-V_b,V_c-V_b).
\]
We now take the average of the two expressions for $H_X$ and
use the last equality to eliminate $(H_c,H_c)+(H_b,H_b)$, as in
\cite[Proposition~4.4]{DM}. Since the sections are disjoint,
we have $(H_c,H_b)=\overline G$. This gives the first expression
for $B_p$ in \eqref{eq:threeB} on our chosen model. The other
two expressions follow by expanding the pairings of $D_c-D_b$
and $(D_c+D_b)/2$ with themselves.

It remains to pass to the relatively minimal model. A blowup at a
smooth point of a split fiber adds an edge of length $1/e_v$ and
decreases the geometric self-intersection of the canonical divisor
by one. After summing over the places above $p$ and dividing by
$[F:\Q]$, we thus have to add $T_p\log p$ when we contract the
rational tails. The resolution of a node only subdivides an edge
and leaves the dualizing class unchanged. This proves
\eqref{eq:twocusp}.
\end{proof}

We briefly compare our conventions with those of \cite{DHM}.
The Laplacian defined by the outgoing slopes in
\cite[Definitions~6.2 and~6.4, Proposition~6.6 and Corollary~6.7]{DHM}
is $-L$. The corresponding potential $\varphi_c$ is thus
$-L^+D_c$ up to a constant. The two signs cancel in the Dirichlet
integral, so $E_p(c,b)$ agrees with the integral in (15) of that
paper. The integer denoted there by $D$ is our $d$. Moreover,
the Green function in \cite{DHM} has singularity $-\log|z-w|^2$,
so that $G_{\rm can}=2G$. For $X_0(N)$ the Atkin--Lehner
involution interchanges the cusps $0$ and $\infty$. In particular,
the two diagonal energies agree. With these conventions we recover
\cite[Proposition~6.8, (17)--(19)]{DHM} from
\eqref{eq:twocusp} and \eqref{eq:threeB}, including the sign of
the contribution of the rational tails.

\subsection{The contribution of the attached trees}\label{sec:tree-integrals}

Let $e$ be an edge whose removal separates a tree from the
remainder of the graph. Suppose that neither $c_p$ nor $b_p$ lies
in this tree and denote the sum of its vertex weights by $G_e$.
The degree of $K$ on the tree is $2G_e-1$. Indeed, each internal
edge contributes twice to the sum of the valences and $e$
contributes once. The tree has one more vertex than it has
internal edges, which gives the assertion.

We now sum the equation $Lf=D_c$ over the vertices of the tree.
The contributions of the internal edges cancel, so the slope of
$f$ on $e$, oriented towards the tree, is $2G_e-1$. We obtain
the same slope for $h$ and for the potential associated to
$Z_p$. The contribution of $e$ to both $E_p(c,b)$ and
$\mathcal E_p$ is therefore
\begin{equation}\label{eq:bridge}
                    \ell_e(2G_e-1)^2
\end{equation}
as in \cite[(3.12)]{BCD}. We can thus contract the attached tree
to its vertex of attachment, add the sum of its genera to the
weight of this vertex and compute the integrals on the resulting
graph. We then add \eqref{eq:bridge} for each contracted edge.
Indeed, the pushforward of $K$ is the canonical divisor of the
new graph, since each contraction removes two half-edges and one
vertex.

In our applications the trees attached at a given vertex often
have the same number of branches at each successive level. Suppose
that at level $m$ there are $b_m/a$ vertices of genus $q_m$,
each joined to the preceding level by an edge of length $\ell_m$.
Suppose moreover that the number of children of a vertex depends
only on its level. If we fix a vertex at level $m$, there are
$b_j/b_m$ vertices above it at level $j\ge m$, where we include
the vertex itself for $j=m$. For the genus $G_m$ of the corresponding
subtree and the sum $\mathcal A/a$ of the contributions of all
the edges we thus find
\begin{equation}\label{eq:layer}
       2G_m=\frac{\sum_{j\ge m}2b_j q_j}{b_m},
       \qquad
       \mathcal A=\sum_m b_m\ell_m(2G_m-1)^2 .
\end{equation}
In each of the four examples we will also reduce the calculation
on the remaining graph to a calculation on a single tree.

\paragraph{The height of the canonical divisor.}
For later use we give a description of $H_X$ in terms of the
elliptic points of $X$. Let $\mathfrak E_i$ be the sum of the
elliptic points of order $i$ and put
$\mathfrak E_i^0=\mathfrak E_i-\deg(\mathfrak E_i)[c]$.
The modular discriminant times $(dz)^6$ is a meromorphic
section of the sixth tensor power of the canonical sheaf.
It has order $w_x-6$ at a cusp
$x$ of width $w_x$. At an elliptic point of order $i$, the
change of parameter $z\mapsto z^i$ in centered linear coordinates
gives order $-6(1-1/i)$. By the Manin--Drinfeld theorem we can
replace each cusp in the resulting divisor by $c$ after tensoring
with $\Q$. We obtain
\begin{equation}\label{eq:ellheight}
 [K_X-dc]=-\tfrac12[\mathfrak E_2^0]-\tfrac23[\mathfrak E_3^0]
                  \quad\text{in }J_X(\overline{\Q})\otimes\Q .
\end{equation}
In particular, if the modular curve has no elliptic points,
then $H_X=0$.

\section{The dual intersection graph for \texorpdfstring{$X_0(N)$}{X0(N)}}\label{sec:zero}

We now determine the polarized metric graph of a semistable model of $X_0(N)$ at $p$.
Let $p>3$ and write $N=p^nM$ with $n\geq 1$ and $p\nmid M$. We start with the
paths between the two ordinary components containing the reductions of the cusps $0$ and
$\infty$. For each supersingular point of $X_0(M)$ we have one such path. We will see
that the position of a vertex on this path determines how many linking levels occur in
the tree attached to it.

We first describe the resulting graph and then give the group-theoretic calculations
that lead to it. We keep the two components met by the cusps even if they are contracted
on the stable model, as we will need the specializations of the cusps to compute the
self-intersection of the Arakelov canonical divisor.

\subsection{Description of the polarized metric graph}

For a positive integer $m$, we write $\mu_0(m)$ for the index of
$\Gamma_0(m)$ in $\SL_2(\Z)$ and $c(m)$ for the number of cusps of $X_0(m)$. We have
\[
 \mu_0(m)=m\prod_{\ell\mid m}(1+\ell^{-1}),\qquad
 c(m)=\sum_{b\mid m}\varphi(\gcd(b,m/b)),
\]
where the product runs over the prime divisors of $m$. We put $g_M=g(X_0(M))$ and denote
the set of geometric supersingular points of $X_0(M)$ by $\mathcal S$. For $P=(E,C_M)$
in this set, we put $a_P=\#\Aut(E,C_M)/2$. We will use the following quantities.
\[
 S=\#\mathcal S,\qquad
 W=\sum_P a_P^{-1}=\frac{(p-1)\mu_0(M)}{12},\qquad A=\sum_P a_P .
\]
The equality for $W$ follows from the mass formula. Indeed, on each framed elliptic
curve there are $\mu_0(M)$ cyclic subgroups of order $M$, which we group into orbits
under the action of the automorphism group. To determine how often each value of $a_P$
occurs, let $e_2(m)$ and $e_3(m)$ denote the numbers of elliptic
points of orders two and three on $X_0(m)$ in characteristic zero.
We put
\[
 f_2(X)=X^2+1,\qquad f_3(X)=X^2+X+1.
\]
Then $e_j(m)$ is the number of roots of $f_j$ modulo $m$, with
$e_j(1)=1$. For $j=2,3$ the number of supersingular points with
$a_P=j$ is
\[
  S_j=\frac12\left(1-\left(\frac{\Delta_j}{p}\right)\right)e_j(M),
  \qquad (\Delta_2,\Delta_3)=(-1,-3).
\]
Indeed, the first factor records whether the elliptic curve with the
given automorphism is supersingular. To count the invariant cyclic
subgroups, let $\ell^b\parallel M$. An automorphism with polynomial
$f_j$ acts on $E[\ell^b]$ in a suitable basis by the companion
matrix of $f_j$. To see this, we choose a vector whose reduction
and its image are linearly independent. Such a vector exists
since the action modulo $\ell$ is nonscalar. This is clear if the
polynomial has distinct roots over $\overline{\F}_\ell$. In the
two remaining cases a scalar action would be the identity, whereas
the kernel of the automorphism minus the identity has order $\ell$
and cannot contain $E[\ell]$. In the chosen basis each root modulo
$\ell^b$ gives exactly one invariant line and every invariant line
arises in this way. The same count applies in characteristic zero.

For $\ell\nmid\Delta_j$ with $\ell$ odd, the local factor is
$1+(\frac{\Delta_j}{\ell})$. At the two small primes we have
\[
\begin{array}{@{}ccc@{}}
\toprule
 \ell&e_2(\ell^b)&e_3(\ell^b)\\ \midrule
 2 &\mathbf 1_{b=1}&0\\
 3 &0&\mathbf 1_{b=1}\\
\bottomrule
\end{array}
\]
In fact, the double root of $f_2$ modulo $2$ does not lift modulo
$4$, and the double root of $f_3$ modulo $3$ does not lift modulo
$9$. We multiply the local counts by the Chinese remainder theorem.
Finally $S_1=W-S_2/2-S_3/3$.

\begin{theorem}\label{thm:zero}
Let $p>3$ and $N=p^nM$ with $p\nmid M$ and $n\geq 1$.
Suppose first that $n=1$. The graph has two vertices $c_0,c_\infty$ of weight $g_M$. For
each $P\in\mathcal S$ there is an edge of length $a_P$ joining these vertices.

Suppose now that $n\ge2$. We define a tree $T$ consisting of the path
\[
 c_0,\ U_1,\ R_1,\ U_2,\ \ldots,\ R_{n-2},\ U_{n-1},\ c_\infty
\]
and two additional leaves $O_k^+,O_k^-$ at each $U_k$. For $n=2$ the only interior
vertex of the path is $U_1$. The two end edges have length $B$, the edges incident to an
$R_k$ have length $C/2$ and the edges $U_kO_k^\pm$ have length $\lambda$, where
\begin{equation}\label{eq:zero-lengths}
 B=\frac{1}{p^{n-2}(p+1)},\qquad
 C=\frac{p-1}{p^{n-1}(p+1)},\qquad
 \lambda=\frac{2}{p^{n-2}(p^2-1)} .
\end{equation}
For every $P$ we take a copy of $T$ and multiply all its edge lengths by $a_P$. We then
identify the leaves with the same label in the different copies. We denote the interior
vertices of the copy corresponding to $P$ by $U_{k,P},R_{k,P}$ and put
\[
 h_U(k)=\min(k,n-k),\qquad h_R(k)=\min(k,n-1-k).
\]
The weights of the shared vertices are $q(c_0)=q(c_\infty)=g_M$ and $q(O_k^\pm)=I_{h_U(k)}$, where
\begin{equation}\label{eq:zero-Igusa}
 I_h=1+\frac{W(p^{2h-1}+1)-c(M)(p-1)p^{h-1}-2S}{4}.
\end{equation}
The remaining vertices have weights $q(U_{k,P})=(p+1)/(2a_P)-1$ and $q(R_{k,P})=0$.

We now attach a tree to each of these vertices. We put $h=h_U(k)$ at an unramified
vertex and $h=h_R(k)$ at a ramified vertex. In the following table, $b_m/a_P$ gives the
total number of vertices at linking level $m$ in the tree and $q_m$ gives the genus of
each corresponding irreducible component. We join each vertex at level one to the root.
At each subsequent level the number of branches emanating from any one vertex of the
preceding level is the ratio of the two consecutive counts.
\begin{equation}\label{eq:zero-counts}
\begin{array}{@{}cclcc@{}}
\toprule
 \textnormal{Root}&m&\textnormal{Range}& b_m&q_m\\ \midrule
 U&\text{odd}&1\le m<h&(p+1)p^{2m-2}&p(p-1)/2\\
 U&\text{even}&1\le m<h&(p+1)p^{2m-1}&(p-1)/2\\
 R&2s+1&0\le s<h&2(p+1)p^{2s}&(p-1)/2\\
 R&2s+2&0\le s<h-1&2(p+1)p^{2s+1}&0\\
\bottomrule
\end{array}
\end{equation}
For each edge joining a vertex at level $m$ to the preceding level, we denote its length
by $\ell_m$ and the expansion factor of the forgetful map $X_0(N)\to X_0(M)$ by
$E_{k,m}$. They are given by the following table.
\begin{equation}\label{eq:zero-slopes}
\renewcommand{\arraystretch}{1.45}
\begin{array}{@{}cccl@{}}
\toprule
 \textnormal{Root}&m&E_{k,m}&\ell_m\\ \midrule
 U&\text{all}&p^{n-k-m}&p^{m+\lfloor m/2\rfloor-n+1}/(p+1)\\
 R&2s+1&p^{n-k-s-1}&p^{s+\lceil s/2\rceil-n+1}/4\\
 R&2s+2&p^{n-k-s-2}&p^{s+\lceil s/2\rceil-n+2}/4\\
\bottomrule
\end{array}
\end{equation}
The lengths in \eqref{eq:zero-slopes} are already the lengths over the coarse point $P$,
so there is no further factor of $a_P$. The resulting graph gives the semistable
reduction type up to subdivision and contraction of rational tails. If the genus is at
least two, we obtain the stable graph by performing the contractions after identifying
the leaves.
\end{theorem}

\subsection{Ordinary components and their incidence}

We start the proof of Theorem~\ref{thm:zero} by determining the ordinary components. Let
$B_n$ be the upper triangular Borel subgroup of $\SL_2(\Z/p^n\Z)$. The first column of a
matrix identifies the homogeneous space of cyclic subgroups with the projective line.
Thus we have to determine the $B_n$-orbits on this line. Besides $[0:1]$ and $[1:0]$, we
obtain the representatives
\[
 [1:p^k u],\qquad 1\le k<n,\quad u=1,\epsilon ,
\]
where $\epsilon$ is a nonsquare unit. Indeed, the action of a diagonal matrix multiplies
$u$ by a square, whereas the action of an upper unipotent matrix multiplies $u$ by a
unit congruent to one modulo $p$. Every such unit is a square. The first two orbits
correspond to the components met by the cusps, and the two square classes for a given
$k$ correspond to $O_k^\pm$.

To determine the corresponding Igusa curves we consider the action of the stabilizer of
the line spanned by $(1,p^k u)$. An upper triangular matrix of determinant one with
first diagonal entry $a$ acts on this line by multiplication by $z$ for a suitable
choice of the upper right entry precisely when
\[
 a\equiv z\pmod {p^k},\qquad a^{-1}\equiv z\pmod {p^{n-k}}.
\]
Such an $a$ exists if and only if $z^2\equiv1\pmod {p^{h_U(k)}}$. We thus obtain, up to
a Frobenius twist, the Igusa curve of exponent $h_U(k)$ with generator taken up to sign.
At the two ends all multipliers occur, so in both cases we obtain $X_0(M)$.

We now compute the genus of the Igusa curve in \eqref{eq:zero-Igusa}. Its degree over
$X_0(M)$ is $d_h=(p-1)p^{h-1}/2$. We first show that the exponent of the different over
a supersingular point without extra automorphisms is
\[
 \delta_1=\frac{p^{2h-1}-1}{2}-p^{h-1}.
\]
Before we divide out by the sign, the first step is tame of degree $p-1$. By
\cite[\S12.9]{KM}, the exponent of the different in the step from exponent $i$ to $i+1$
is $(p-1)p^{2i}$. By transitivity, we obtain $p^{2h-1}-2p^{h-1}$ for the full cover. The
map to the quotient by the sign is a ramified double cover with different exponent one.
It follows that the exponent for the full cover is $1+2\delta_1$, which gives the
desired formula.

Suppose now that the supersingular point has index $a$. The map from the framed disk to
the coarse disk is tamely ramified of degree $a$ on both levels. We thus obtain
$a\delta_a+(a-1)=\delta_1+d_h(a-1)$ by transitivity. The cover is unramified at the
cusps. At an ordinary elliptic point of index $j$, the choice of the generator removes
the stabilizer, so the ramification index is $j$. The Riemann--Hurwitz formula now gives
\[
 2I_h-2=d_h\left(2g_M-2+\frac{e_2(M)-S_2}{2}
       +\frac{2(e_3(M)-S_3)}3\right)+\sum_{P}\delta_{a_P}.
\]
We obtain \eqref{eq:zero-Igusa} by substituting the genus formula for $X_0(M)$.

We next determine the lengths of the edges of $T$. We first work on the framed
deformation disk and put $t_i=p^{1-i}/(p+1)$ for $i\ge0$. By \cite[Theorem~3.52, Lemma~4.7 and Theorem~4.9]{Hel}, the group on the open interval $(t_{i+1},t_i)$ of the
canonical segment is the upper Iwahori subgroup of level $i+1$. That is, the lower left
entry is divisible by $p^{i+1}$. At $t_i$ we have the subgroup of level $i$, where for
$i=0$ we take the full group.

For $0\le i<n$ the orbit of $[1:0]$ on this interval has size $p^{n-i-1}$. At $t_i$ it
joins the two orbits of order $i$ for $1\le i<n$, giving the vertex $U_i$. The ramified
point between $U_k$ and $U_{k+1}$ has depth $1/(2p^k)$, which is the midpoint of the two
depths. For the intersection of the two ramified families and the position of the root,
see \cite[Lemma~3.29, Corollary~3.30 and Remark~4.35]{DHM}. We divide the lengths on the
framed disk by the corresponding orbit sizes and obtain
\[
 \frac{t_i-t_{i+1}}{p^{n-i-1}}=C,\qquad
 \frac{t_k}{\varphi(p^{n-k})/2}=\lambda .
\]
For the second equality we used that the orbit size is constant along the entire side
segment up to $t_k$. The orbit of $[0:1]$ has size $p^n$ up to $t_0$. For $n\ge2$ we
have to include the next interval in the edge at this end, so we obtain $t_0/p^n+C=B$.
At the other end the length is $t_{n-1}=B$. For $n=1$ the two lengths add up to
$t_0/p+t_0=1$. Finally, the tame quotient multiplies all these lengths by $a_P$. This
gives the lengths even when the expansion factor of the map to the base changes along an
edge.

\subsection{The congruence subgroup at a CM point}

We now determine which trees we have to attach to the vertices $U_k$ and $R_k$. For the
moment we omit the quotient by $\Aut(E,C_M)/\{\pm1\}$. In a basis at a maximal CM point,
we put $w=\diag(1,-1)$ and choose the following generators for the unramified and
ramified quadratic extensions, respectively.
\[
 \omega=\begin{pmatrix}0&1\\ \delta&0\end{pmatrix}
 \quad(U),\qquad
 \pi=\begin{pmatrix}0&1\\ \delta p&0\end{pmatrix}
 \quad(R).
\]
In the unramified case we take $\delta$ to be a nonsquare unit. In the ramified case we
let $\delta$ run through representatives of the two unit square classes. In either case
we denote the field by $L$, its maximal ideal by $\mathfrak p_L$ and its nontrivial
automorphism by $\sigma$. The order $\mathfrak A=\OO_L\oplus\OO_Lw$ is the full integral
matrix order in the unramified case and the upper Iwahori order in the ramified case. To
pass to conductor exponent $k$, we put $S_k=\diag(1,p^k)$ and consider the conjugate
subgroup
\begin{equation}\label{eq:zero-transport}
 H_k=S_k^{-1}\Gamma_0(p^n)S_k
 =\left\{\begin{pmatrix}A&p^k B'\\p^{n-k}C'&D\end{pmatrix}
          \in\SL_2(\Zp): A,B',C',D\in\Zp\right\}.
\end{equation}
Here $\Gamma_0(p^n)$ denotes the local subgroup. The integral part of $S_k L S_k^{-1}$
in the original coordinates corresponds to the order $\Zp+p^k\OO_L$. The description in
\eqref{eq:zero-transport} allows us to treat the two sides of the path simultaneously,
even when the exponents of the two off-diagonal entries are different.

Let $K_m$ be the determinant-compatible linking group in reference coordinates, and put
$r_m=\lceil m/2\rceil$. Its matrix subgroup for $m\ge1$ is
\[
 D_m=\{g:(g,1)\in K_m\}
    =\SL_2(\Qp)\cap(1+\mathfrak p_L^m+\mathfrak p_L^{r_m}w).
\]
Indeed, the second coordinate forces the common diagonal factor to be an integral unit.
Conversely, the lattice condition implies that both $(g,1)$ and $(g^{-1},1)$ belong to
the linking order, since $g^{-1}-1=(\operatorname{tr}(g)-2)I-(g-1)$. The children at a
reference vertex are indexed by
\[
 ((H_k\cap D_m)\times\{1\})\backslash K_m/K_{m+1}.
\]
If we choose a representative $(\eta,e)$ for a child, then at this child we have to
replace $H_k$ by $\eta^{-1}H_k\eta$. In the next two subsections we will choose the
representatives in such a way that the subgroup remains equal to $H_k$ at every vertex
we retain.

We write $T_0$ for the determinant-one diagonal torus over $\Zp$ and $T_0(p^b)$ for the
subgroup whose first entry is congruent to $1$ modulo $p^b$. By triangular elimination
we can write $H_k$ as the product of a lower unipotent subgroup, $T_0$ and an upper
unipotent subgroup.

We claim that it suffices to consider the action of $T_0$ at the positive levels in
\eqref{eq:zero-counts}. Indeed, the two unipotent subgroups are contained in
$1+p^h\mathfrak A$, where we take $h=h_U(k)$ or $h_R(k)$ as appropriate. In the
unramified case we have $m<h$, and in the ramified case we have $\mathfrak p_L^{2h}=p^h\OO_L$ and $m<2h$. It follows that the two subgroups fix the reference label
and act trivially on the corresponding primitive residue curves. The same argument
applies after conjugation by $\mathfrak A^\times$, since $p^h\mathfrak A$ is a two-sided
ideal. In particular, we do not need to assume that $H_k$ contains all of
$1+p^h\mathfrak A$.

For $z\in\Zp^\times$ we write $\diag(z,z^{-1})=x+vw$, so that
\[
 x-1=\frac{(z-1)^2}{2z},\qquad v=\frac{z-z^{-1}}2 .
\]
We can now compute the intersection of $T_0$ with $D_m$. The conditions are
$v\in\mathfrak p_L^{r_m}$ and $x-1\in\mathfrak p_L^m$. Since $z=x+v$, these imply that
the diagonal matrix belongs to $T_0(p^{r_m})$ in the unramified case and to
$T_0(p^{\lceil m/4\rceil})$ in the ramified case. Conversely, the formulas above for $v$
and $x-1$ show that every element of the indicated subgroup satisfies both conditions.

\subsection{Unramified branches}

We first consider the component corresponding to $U_k$. At linking level zero the action
on $xy^p-x^py=1$ is given by $(x,y)\mapsto(zx,z^{-1}y)$ for $z\in\F_p^\times$. We put
$u=xy$ and $V=x^{p-1}$. These functions generate the invariant field. Indeed, if we
adjoin $x$ we obtain $y$ as well, and the resulting extension has degree $p-1$. We can
now rewrite the equation $uV^2+V=u^p$ as
\[
 Y^2=1+4u^{p+1},\qquad Y=1+2uV .
\]
Its smooth completion has genus $(p-1)/2$.

We now suppose that $h=h_U(k)\ge2$ and determine the initial branches at $U_k$.
Reduction identifies $K_0/K_1$ with $\SL_2(\F_p)$ as a set by removing the common
$\F_{p^2}^\times$ factor of the two entries. The split torus acts freely on the left.
The resulting $p(p+1)$ orbits are parameterized by
\[
 W'=\eta^{-1}w\eta=b\omega+\lambda' w,\qquad
 b\in\F_p,\quad \lambda'\in\F_{p^2},\qquad
 \delta b^2+\operatorname{N}(\lambda')=1.
\]
Indeed, the centralizer of $w$ in $\SL_2(\F_p)$ is the split torus, and a basis of
eigenvectors of a split involution of trace zero can be chosen with determinant one. For
integral lifts, the stabilizer in the torus at level one consists of $x+vW'$ with $v\in p\Zp$ and $x\equiv1\pmod p$. On the Hermitian curve
\[
 \mathcal H:\quad Z^p+Z=T^{p+1}
\]
the coefficient of $\omega$ induces a central translation of $Z$ by
$\overline{vb\omega/p}$, up to Frobenius. If $b\ne0$, then we obtain the whole center
and the invariant field is the rational function field generated by $T$. We are thus
left with precisely the $p+1$ choices for which $b=0$ and
$\operatorname{N}(\lambda')=1$. For each of these we obtain a Hermitian curve of genus
$p(p-1)/2$.

For each of these $p+1$ orbits we can choose a representative whose matrix component is
diagonal. Indeed, we choose $a\in\OO_L^\times$ with $\overline{a^\sigma/a}=\lambda'$ and
put $t=\diag(\operatorname{N}(a)^{-1},1)$. We multiply the representative $(ta,1)$ on
the right by a common diagonal element to obtain $(t,a^{-1})$. Since $t$ normalizes
$H_k$, the congruence subgroup is again the one in \eqref{eq:zero-transport}.

To determine the genera at levels $1\le m<h$, we use the action on the reduction given
in \cite[\S\S4.3, 5.6--5.7]{Wei}. At odd levels an element $1+p^m\gamma+p^{r_m}\beta w$
induces the central translation of $Z$ by $\bar\gamma^p$. At even levels its action is
given by
\[
 (Z,T)\longmapsto(Z+\bar\beta^pT+\bar\gamma,T+\bar\beta).
\]
For $m=2s+1$ we have $x-1\in p^{2s+2}\Zp$, so that the torus acts trivially. Suppose now
that $m=2s$ and write $v=p^s b$. We obtain $x\equiv1+p^{2s}b^2/2\pmod {p^{2s+1}}$ from
the relation $x^2=1+v^2$. The image of the torus is thus the subgroup of order $p$
acting by
$(Z,T)\mapsto(Z+bT+b^2/2,T+b)$ for $b\in\F_p$. The invariant field is generated by $Y=Z-T^2/2$ and $X=T^p-T$, with
\[
 Y^p+Y=-X^2/2 .
\]
By the Artin--Schreier genus formula, the corresponding curve has genus $(p-1)/2$. This
explains the alternation of the two genera in the first two rows of
\eqref{eq:zero-counts}.

It remains to determine the number of branches. We first show that $[K_m:K_{m+1}]$ is
$p^3$ for $m\ge1$. After we cancel the common diagonal, the index of the additive groups
of the two orders is $p^4$. The proportion of units is the same in both orders. By the
norm formula and the squares of scalar units, the image of the determinant divided by
the reduced norm at level $m$ is $1+p^m\Zp$. The index of the two images is therefore
$p$, giving the desired index. We can describe the three residue parameters by
\[
 (B',\gamma)\in\F_{p^2}^2,\qquad \operatorname{Tr}(\gamma)=\operatorname{N}(B').
\]
For $m=2s+1$ we choose representatives $(1,a+p^s B'w_2)$ with $w_2^2=p$ in the division
algebra. For $m=2s$ we choose $(a+p^s B'w,1)$. In both cases $a\equiv 1+p^m\gamma\pmod{p^{m+1}}$ and $\operatorname{N}(a)=1+p^m\operatorname{N}(B')$ for
lifted parameters. The trace equation allows us to lift the parameters successively. The
congruences defining the linking groups distinguish two cosets as soon as the
complementary coefficients differ, or, if these agree, as soon as the remaining
trace-zero coefficients differ.

If $m$ is odd, the congruence condition on the torus is the same at both levels.
Moreover, the representatives have trivial matrix component and hence commute with the
stabilizer. We thus obtain all $p^3$ branches whenever $m+1<h$.

Suppose now that $m=2s$. The subgroup of order $p$ translates the first parameter by
$\F_p$, so we obtain $p^2$ orbits. To decide which of these give rise to curves of
positive genus, we compute the stabilizer of the child represented by $\eta=a+p^sB'w$.
The $L$-component of $\eta^{-1}w\eta$ is
\[
 p^s((B')^\sigma-B')\pmod {p^{s+1}\OO_L}.
\]
The complementary coefficient of the torus element at this child must belong to
$p^{s+1}\OO_L$. We therefore have $v=p^{s+1}u'$, in which case the $L$-component also
satisfies the required congruence. The parameter of the central translation is $\bar u'((\overline{B'})^p-\overline{B'})$ up to Frobenius. We thus obtain precisely $p$
orbits giving curves of positive genus, namely those with $\overline{B'}\in\F_p$. In
each of them we may choose $B'=0$ and replace $(a,1)$ by $(1,a^{-1})$. We can therefore
repeat the same calculation at the next level. This proves the first two rows of
\eqref{eq:zero-counts} in the stated range.

\subsection{Ramified branches}

We next consider the branches at $R_k$. The corresponding curve is rational, and the two
ramified quadratic fields give the same Iwahori midpoint, see \cite[\S6.3 and Figure~2]{Wei}. We obtain two disjoint families of branches at this point. Indeed, by
\cite[Lemma~3.29 and Corollary~3.30]{DHM}, the valuation of the difference of two CM
parameters of conductor exponent $k$ belonging to the two different fields is
$1/(2p^k)$. The projected rays thus separate at the image of the midpoint.

We fix one of the two fields. By reduction modulo the radicals of the two orders, we can
identify the set of cosets at the first step with
\[
 \{(u,v,z)\in(\F_p^\times)^2\times\F_{p^2}^\times:
                   uv=z^{p+1}\}/\{(c,c,c):c\in\F_p^\times\}.
\]
The split torus acts through $(u',u'^{-1},1)$ and intersects the common diagonal
trivially. The $p^2-1$ cosets therefore give $p+1$ orbits for each field. As in the
unramified case, we may choose a representative whose matrix component is diagonal. To
do this, we lift $z$ and choose the two diagonal entries so that their product is the
reduced norm of this lift.

We first compute the genera of the curves on each of these branches. At level $m=2s+1$
the primitive residue curve has equation $Z^p-Z=T^2$. For an element of the matrix
stabilizer we write
\[
 g-I=a+b\pi+(c+d'\pi)w
   =\begin{pmatrix}a+c&b-d'\\ \delta p(b+d')&a-c\end{pmatrix}.
\]
By \cite[\S\S4.3, 5.5]{Wei}, the element $g$ translates $Z$ by
$\tau_{2s+1}(g)=\overline{\delta^{-s}b/p^s}$. Indeed, we obtain this expression by
dividing the $L$-component by $\pi^{2s+1}$ and reducing modulo $\pi$. For $g\in H_k$ we
have
\[
 b=\tfrac12(p^kB'+\delta^{-1}p^{n-k-1}C')\in p^{h_R(k)}\Zp.
\]
It follows that the character vanishes on the reference ray for $s<h_R(k)$. The quotient
curve therefore has genus $(p-1)/2$. If the image of the character were nonzero, the
invariant field would be rational. At every even level the curve is rational.

We now show that there are precisely $p$ new branches at each subsequent step in the
table. For $m\ge1$ the additive index of consecutive linking orders is
$p^{1+2(r_{m+1}-r_m)}$, since the difference of the two field coefficients gains one
digit and each complementary coefficient gains $r_{m+1}-r_m$ digits. Again the
proportion of units is the same in the two orders. The image of the determinant divided
by the reduced norm is $1+p^{r_m}\Zp$, by $\operatorname{Tr}(\pi^m\OO_L)=p^{r_m}\Zp$ and
scalar squares. Consequently the successive group indices are $p$ from odd to even and
$p^2$ from even to odd.

For $0\le s<h_R(k)-1$ we can represent the cosets in the step from level $2s+1$ to level $2s+2$ by
\[
 \left(1,\frac{1+u\pi^{2s+1}}{1-u\pi^{2s+1}}\right),\qquad u\in\F_p ,
\]
where we lift the residue parameters to $\Zp$. The first digit at which two
representatives differ distinguishes their cosets. Their matrix components commute with
the entire stabilizer of the parent vertex. The congruence exponent of the torus $\lceil m/4\rceil$ is unchanged. Hence all $p$ children are distinct in the quotient.

For the step to the next odd level, we choose $w_2$ in the quaternion algebra with
$w_2^2=\nu\in\Zp^\times$. We can represent the $p^2$ children of each of the preceding
vertices by
\[
 (g_{B',C'},1+C'\pi^{s+1}w_2),\qquad
 g_{B',C'}=\varepsilon I+B'\pi^{s+1}w,\qquad B',C'\in\F_p ,
\]
where $\varepsilon\equiv1\pmod p$ and $\varepsilon^2=1+(-\delta p)^{s+1}((B')^2-\nu(C')^2)$. The latter equality is the determinant condition. The two
complementary coefficients distinguish the labels. By the argument with the two-sided
ideal following \eqref{eq:zero-transport}, the unipotent subgroups of $H_k$ act
trivially at the child. To determine the action of the torus, we distinguish two cases.

Suppose first that $s$ is even. We write $v=p^{(s+2)/2}u$. The $L$-component of the
conjugate of $w$ by $g_{B',C'}$ is
\[
 -\frac{2\varepsilon B'\pi^{s+1}}
         {\varepsilon^2+(B')^2(\delta p)^{s+1}} .
\]
After we multiply by $v$, this lies in $\pi^{2s+3}\OO_L$, while the complementary part
lies in $\pi^{s+2}\OO_L$. Thus all labels are fixed. The new translation character is
$-2\delta^{-(s+2)/2}\overline{B'u}$, so precisely the $p$ labels with $B'=0$ give curves
of positive genus.

Suppose now that $s$ is odd. The first matrix component is diagonal. We write
$v=p^{(s+1)/2}u$. Since $\pi^{s+1}=(\delta p)^{(s+1)/2}$, multiplication adds
$\delta^{-(s+1)/2}\bar u$ to $B'$ and fixes $C'$. We obtain $p$ orbits, each of which
has a representative with $B'=0$.

Thus we obtain $p$ branches in both cases. For even $s$ the action fixes all the labels,
and the condition on the genus singles out the desired branches. For odd $s$ the action
on the labels already gives the desired number of orbits. In either case the
representatives we retain have scalar matrix component, so we can continue with the same
congruence subgroup. This proves the last two rows of \eqref{eq:zero-counts}.

\subsection{The tame quotient and the expansion factors}\label{sec:tame-indices}

We now take the quotient by the automorphisms of the pair $(E,C_M)$. We put $a=a_P$. A
generator of $\Aut(E,C_M)$ reduces to a norm-one element $\xi\in\F_{p^2}^\times$ of
order $2a$, since the reduction kernel is pro-$p$. The framing action on the level-zero
coordinates $x,y$ multiplies both by $\xi^{-1}$, up to a Frobenius conjugation after
transport. It fixes $Y=1+2uV$ and multiplies $u$ by a character of order $a$. Thus the
unramified quotient has equation
\[
 Y^2=1+4(u^a)^{(p+1)/a}.
\]
Since $2a\mid p+1$, the smooth completion has genus $(p+1)/(2a)-1$. The four points over
zero and infinity are fixed with faithful tangent characters.

\begin{tamewidth}[Tame widths]
We normalize the valuation by $v_p(p)=1$. The tame quotient multiplies the lengths on
the framed copy of $T$ by $a$. In each family of branches attached to $T$, the quotient
divides the number of branches by $a$ and leaves the width of a representative annulus
unchanged. In particular, the first ramified widths at $n=3,4$ are $1/(4p^2)$ and
$1/(4p^3)$, respectively, and the first unramified width at $n=4$ is $1/(p^2(p+1))$.
\end{tamewidth}
\begin{proof}
In a fixed direction of $T$ the tangent character has order $a$, so the tame quotient of
the annulus has degree $a$. At the first unramified step the stabilizer of a split torus
orbit lies in the intersection of the nonsplit norm-one torus with a conjugate split
torus. The eigenvalues of an element of this intersection lie in $\F_p$ and are
Frobenius conjugate. They coincide, so the element is scalar and its determinant makes
it a sign.

At a ramified root we consider the third coordinate of $(u,v,z)$ in the description of
the first set of cosets. A framing multiplier preserving the orbit must lie in
$\mu_{p+1}\cap\F_p^\times=\{\pm1\}$. The action preserves each of the two fields. In
both the ramified and the unramified case, an element fixing a descendant also fixes the
first vertex on its branch. Thus the effective group permutes the attached annuli
freely, and a representative maps to its image with degree one. The numerical values
follow from the framed lengths in Theorem~\ref{thm:zero}.
\end{proof}

We can now compare the map to $X_0(M)$ in \eqref{eq:zero-slopes} with the projection to
$X(1)$ in \cite[\S5.4]{DHM}. On the common fixed ray the map $X_0(M)\to X(1)$ has slope
$(|\Aut(E)|/2)/a_P$. Once a retained positive-level branch leaves that ray the extra
slope is one by \cite[Remark~3.32]{DHM}.

It remains to calculate the index of the two stabilizers of the annulus. We conjugate
both groups by $S_k$ as in \eqref{eq:zero-transport}, and put
$G_k=S_k^{-1}\SL_2(\Zp)S_k$. For the levels in the table we put
\[
 (f_m,u_m)=
 \begin{cases}
 (m,\lceil m/2\rceil)&U,\\
 (1+\lfloor m/2\rfloor,\lceil m/4\rceil)&R .
 \end{cases}
\]
The intersection with the stabilizer at the reference label is
\[
 D_m\cap G_k=
 \left\{\begin{pmatrix}A&p^k B'\\p^{f_m}C'&D\end{pmatrix}
 \in\SL_2(\Zp): A,D\equiv1\pmod {p^{u_m}}\right\}.
\]
Here $B',C'$ are integral. In either matrix decomposition the upper right entry is
$b-d'$, and the lower left is $\delta(b+d')$ or $p\delta(b+d')$. Since $b-d'$ is
divisible by $p^k$, the required divisibility of $b$ by $p^m$ or $p^{\lfloor m/2\rfloor}$ gives exactly the stated lower left condition, which also implies the bound
on $d'$. The diagonal conditions follow by taking the sum and difference of the diagonal
entries of $g-I$. Conversely the identity
\[
 A+D-2=g_{12}g_{21}-(A-1)(D-1)
\]
gives the required scalar congruence from $A,D\equiv1\pmod{p^{u_m}}$. To obtain the
intersection with $H_k$, we replace $f_m$ by $n-k$. We eliminate the lower left entry
and obtain lower unipotent representatives with parameter in $p^{f_m}\Zp/p^{n-k}\Zp$.
All the changes of basis that we have chosen normalize both ambient groups. We thus
obtain the same expansion factor on every edge entering the given level, namely
\[
 [D_m\cap G_k:D_m\cap H_k]=p^{n-k-f_m}.
\]

By the projection theorem of \cite[Theorem~4.34 and Remark~4.35]{DHM} the image
intervals in the framed disk have lengths
\[
 \frac{p^{1-k+\lfloor m/2\rfloor}}{p+1}\quad(U),
 \qquad \frac{p^{-k+\lceil s/2\rceil}}4
           \quad(R,\ m=2s+1,2s+2).
\]
In the ramified case the projection of the point of odd level bisects the corresponding
CM interval. The two intervals on the framed disk therefore have the same length. On the
modular curve we divide by two different expansion factors, so that the two lengths
differ by a factor of $p$. Once the branch leaves the fixed segment, the tame power map
on the base changes the depths of both endpoints by the same constant. This proves
\eqref{eq:zero-slopes} also at the exceptional invariants.

\noindent\textit{Widths at exceptional invariants.}
For $M=1$ McMurdy and Coleman \cite[Table~1 and the discussion on pp.~423--424]{MC} give
a conjectural value for the width of the first ramified annulus for $n=3$. Tables~4
and~5 of \cite[\S5.4]{Tsu} display an additional factor $i(A)=a_P$ in the three entries
singled out in the tame widths lemma. For $a_P=1$ the formulas agree. For $a_P>1$ the
difference is accounted for by the free action on the attached annuli. This comparison
concerns \arxiv{1109.4378v1}.

Banerjee, Chaudhuri and Das \cite[Tables~6 and~13]{BCD} use the widths of the attached
annuli for weight one and evaluate the sums for the exceptional points separately. For
instance, at $(p,r)=(23,3)$ the thickness of each attached edge is
$279312/(4\cdot23^2)=132$. In their notation the three rows give
$M_T=(48+24+16)\cdot132=11616$. Substitution in the example after their Table~13 gives
$C_3=690114/5819$.

\subsection{The genus of the graph and an example}\label{sec:zero-exhaustion}

We now explain why the two tables in Theorem~\ref{thm:zero} suffice to determine the
graph. We first consider the levels beyond the ranges of \eqref{eq:zero-counts}. At
these levels we have to consider the action of the two unipotent subgroups in
\eqref{eq:zero-transport}.

In the unramified case, suppose that $m\ge h_U(k)$. One of the two subgroups contains
$1+p^m X$ for an elementary matrix $X$ with nonzero off-diagonal entry modulo $p$. After
any integral change of basis the reduction of $X$ is still nonzero and nilpotent. Its
projection to $\F_{p^2}$ in the decomposition $M_2(\F_p)=\F_{p^2}\oplus\F_{p^2}w$ is
therefore nonzero, since every nonzero element of $\F_{p^2}w$ is invertible. The
projection has trace zero and thus gives a nontrivial central translation for both odd
and even $m$.

In the ramified case, suppose that $s\ge h_R(k)$. Then $H_k$ contains either $1+p^s E_{12}$ or $1+p^{s+1}E_{21}$, where $E_{ij}$ is a matrix unit. If $\mathfrak J$ denotes
the radical of the Iwahori order, the two possibilities correspond to the two coordinate
axes of $\mathfrak J^{2s+1}/\mathfrak J^{2s+2}$. Conjugation by an Iwahori unit
preserves each of these axes, since the action factors through the diagonal residue
torus. It follows that $b=(g_{12}+g_{21}/(p\delta))/2$ still has valuation $s$. We thus
obtain a nonzero translation at level $2s+1$. In both cases we can choose the
representatives for the forward branches to be units of the corresponding orders by
canceling the common diagonal factor.

To finish the proof of Theorem~\ref{thm:zero}, we show that the genus of the graph we
have constructed is equal to the genus of $X_0(N)$. In particular, this will rule out
the possibility that a branch we have omitted contains a component of positive genus at
some later level.

For a root of either type we first sum the genera of the components in the attached
tree, including the root itself. We obtain
\begin{equation}\label{eq:zero-totals}
 G_U(h,a)=\frac{p^{2h-1}+1}{2a}-1,\qquad
 G_R(h,a)=\frac{p^{2h}-1}{a}.
\end{equation}
Indeed, by \eqref{eq:zero-counts} the contributions at unramified level $m$ and at
ramified level $2s+1$ are $(p^2-1)p^{2m-1}/(2a)$ and $(p^2-1)p^{2s}/a$, respectively. We
obtain the two formulas by summing the resulting geometric series and adding the genus
at the root.

To compute the first Betti number, we note that each additional tree meets the union of
the preceding trees in the same $2n$ ordinary vertices. Here we have to include the
ordinary vertices of genus zero. The first Betti number is therefore $(S-1)(2n-1)$.

For $n\ge2$ we add the genera of the ordinary components and the contributions in
\eqref{eq:zero-totals} to the first Betti number. This gives
\begin{align*}
 g_\Sigma={}&2g_M+S-1-\frac{c(M)}2\sum_{k=1}^{n-1}\varphi(p^{h_U(k)})\\
 &+W\left(1+\sum_{k=1}^{n-1}p^{2h_U(k)-1}
                   +\sum_{k=1}^{n-2}p^{2h_R(k)}\right)\\
 ={}&2g_M+S-1-\frac{c(M)}2(c(p^n)-2)
     +\frac{\mu_0(M)(p+1)}{12}(p^{n-1}-1).
\end{align*}
For the last equality we used that the first sum counts the cusps with intermediate
denominator. In the expression in parentheses, each power from $p$ through $p^{n-2}$
occurs twice, whereas $1,p^{n-1}$ occur once. For $n=1$ we obtain the same final
expression directly from the description of the graph with two vertices. The classical
genus formula
\[
 g(X_0(N))=1+\frac{\mu_0(N)}{12}-\frac{c(N)}2-\frac{e_2(N)}4-\frac{e_3(N)}3
\]
now gives the same expression, since $e_j(N)=2(e_j(M)-S_j)$. Thus the connected subgraph
we constructed has the full genus. Any remaining components form rational trees meeting
this subgraph in a single point. This concludes the proof of Theorem~\ref{thm:zero}.

\begin{example}\label{ex:zero-5}
We illustrate the theorem for $X_0(5^5)$, see Figure~\ref{fig:five}. There is a unique
supersingular point and it has index three. We find $I_1=0$, $I_2=6$, and every
unramified root is rational. At each of $U_2,U_3$ we attach two Hermitian curves of
genus ten by edges of length $1/750$. At each of the outer ramified roots $R_1,R_3$ we
attach four curves of genus two.

The tree at $R_2$ has three levels, with $4,20,100$ vertices of genera $2,0,2$,
respectively. The corresponding edge lengths are $1/2500,1/500,1/100$. Since the entire
graph is a tree, we obtain the genus by adding the genera of the components. This gives
\[
 4\cdot6+4\cdot10+2\cdot8+208=288.
\]
To obtain the stable graph, we contract the two cusp edges and the four side edges at
$U_1,U_4$. These two roots are now rational leaves, so we also contract the edges
joining them to their neighboring ramified roots. The total length of the contracted
edges is $3(2B+4\lambda+C)=12/625$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    x=1.74cm, y=1cm, line cap=round,
    vertex/.append style={font=\scriptsize,inner sep=2pt},
    ordinary/.append style={minimum width=14mm},
    count/.append style={inner sep=1.5pt}]
  \node[ordinary] (c0) at (-4,0) {$c_0$\\$g=0$};
  \node[ordinary] (cinfty) at (4,0) {$c_\infty$\\$g=0$};
  \foreach \k/\x/\q in {1/-3/0,2/-1/6,3/1/6,4/3/0}{
    \node[U] (U\k) at (\x,0) {$U_{\k}$\\$g=0$};
    \foreach \d/\sign in {-.49/+, .49/-}{
      \node[ordinary] (O) at (\x+\d,1.72) {$O_{\k}^{\sign}$\\$g=\q$};
      \draw[Ocolor] (U\k) -- (O);
    }
  }
  \foreach \k/\x in {1/-2,2/0,3/2}{
    \node[R] (R\k) at (\x,0) {$R_{\k}$\\$g=0$};
  }
  \draw[thick] (c0)--(U1)--(R1)--(U2)--(R2)--(U3)--(R3)--(U4)--(cinfty);
  \foreach \k/\x in {2/-1,3/1}{
    \node[H] (H\k) at (\x,-1.68) {Hermitian\\$g=10$};
    \draw[Hcolor] (U\k) -- node[count] {$\times 2$} (H\k);
  }
  \foreach \k/\x in {1/-2,2/0,3/2}{
    \node[AS] (A\k) at (\x,-2.98) {Artin--Schreier\\$g=2$};
    \draw[AScolor] (R\k) -- node[count] {$\times 4$} (A\k);
  }
  \node[R,minimum width=26mm] (rat) at (0,-4.53) {Rational\\$g=0$};
  \node[AS] (last) at (0,-6.08) {Artin--Schreier\\$g=2$};
  \draw[AScolor] (A2) -- node[count] {$\times 5$} (rat);
  \draw[AScolor] (rat) -- node[count] {$\times 5$} (last);
\end{tikzpicture}
\caption{The graph of $X_0(5^5)$ at $5$ before stabilization. The gray vertices represent ordinary components. Each vertex is labeled with its genus $g$. All vertices on the horizontal path have genus zero. An edge marked $\times d$ represents $d$ copies of the entire branch starting with that edge. Thus the rational vertices below $R_2$ separate $4\cdot5\cdot5$ leaves of genus two.}
\label{fig:five}
\end{figure}

\subsection{The self-intersection of the Arakelov canonical divisor}\label{sec:zero-integrals}

For the remainder of this section we take $(N,6)=1$ and $g\geq2$.
We now apply Proposition~\ref{prop:twocusp} to the cusps $0,\infty$ of $X_0(N)$. At
every bad prime the two cusps give the multiplicative and component-group types on the
Tate curve in opposite order. They thus meet the two end components of
Theorem~\ref{thm:zero}. Their sections are also disjoint at primes of good reduction. We
put $G_0(N)=G(0,\infty)$ on $X_0(N)$ and $H_0(N)=H_{X_0(N)}$. Here the subscript on
$G_0$ refers to the modular curve.

Suppose first that $n=1$. As in \cite[Lemma~6.11]{DHM}, the two coefficients of the
canonical divisor are both $g-1$. The conductances of the parallel edges add up to $W$,
so that
\begin{equation}\label{eq:once}
 R_p=1/W,\qquad E_p(0,\infty)=-(g-1)^2/W,\qquad B_p=(g^2-1)/W .
\end{equation}

Suppose now that $n\ge2$. We follow the calculation in \cite[Lemma~6.13 and Proposition~6.14]{DHM}, where the normalized degree denoted by $d$ corresponds to our
$\delta=d/W$. The idea is to reduce the two divisor problems on the full graph to
divisor problems on a single tree.

We first contract each of the trees in \eqref{eq:zero-counts} to its root. The new
weights at the roots are given by \eqref{eq:zero-totals}. On the tree $T$ of
Theorem~\ref{thm:zero}, with the lengths before multiplication by $a_P$, we put
\begin{equation}\label{eq:kappa}
\begin{array}{@{}ccccc@{}}
\toprule
 v&c_0,c_\infty&O_k^\pm& U_k&R_k\\ \midrule
 \kappa(v)&(2g_M-2+S)/W&Q_{h_U(k)}
     &p^{2h_U(k)-1}+1&2(p^{2h_R(k)}-1)\\
\bottomrule
\end{array}
\end{equation}
where $Q_h=(2I_h-2+S)/W$. The unramified and ramified roots have valences four and two,
respectively. It follows from the formulas for their weights that the coefficient of the
canonical divisor at such a vertex in the copy over $P$ is $a_P^{-1}\kappa(v)$. At each
ordinary vertex we assign to this copy the fraction $1/(a_PW)$ of the corresponding
coefficient. We thus obtain the divisor $a_P^{-1}(\kappa-\delta[c_i])$ for the cusp
$c_i$, where $\delta=d/W$.

The global divisor has degree zero. Since the divisors on the individual copies are
positive multiples of the same divisor, each of these divisors has degree zero as well.
We can therefore solve the Laplacian equation on $T$ and use the same values of the
potential on all the copies. Indeed, if we multiply the edge lengths by $a_P$, each
outgoing slope is divided by $a_P$. At every shared vertex the prescribed fractions add
up to one.

We denote the path in $T$ from $c_0$ to $c_\infty$ by $\mathcal P$. For an edge $e$ of
this path, let $P_e$ be the sum of the coefficients of $\kappa$ on the side of $e$
containing $c_0$. For $V=U,R$ we write $\mathcal A_V(h;n)$ for the sum $\mathcal A$ of
\eqref{eq:layer} with the numbers of vertices and the lengths given in
\eqref{eq:zero-counts}--\eqref{eq:zero-slopes}. We take an empty sum to be zero. For an
edge entering level $m$ of an attached tree, the genus $G_m$ of the part separated from
the root is given by the following table.
\begin{equation}\label{eq:far}
\begin{array}{@{}ccc@{}}
\toprule
 V&m&2G_m\\ \midrule
 U&\text{odd}&p(p^{2(h-m)}-1)/(p+1)\\
 U&\text{even}&(p^{2(h-m)}-1)/(p+1)\\
 R&2s+1&(p^{2(h-s)}-1)/(p+1)\\
 R&2s+2&p(p^{2(h-s-1)}-1)/(p+1).\\
\bottomrule
\end{array}
\end{equation}
We obtain these expressions by summing the geometric series in \eqref{eq:layer}. To
compute the two slopes on an edge of $\mathcal P$, we sum the two Laplacian equations on
the side containing $c_0$. All internal slopes cancel. The product of the two remaining
slopes is $P_e(P_e-\delta)$. On a side edge ending at an ordinary vertex, the product is
$Q_h^2$. Together with the contributions of the attached trees this gives
\begin{align}
 \frac{E_p(0,\infty)}{W}
  ={}&\sum_{e\in\mathcal P}\ell_eP_e(P_e-\delta)
       +2\lambda\sum_{k=1}^{n-1}Q_{h_U(k)}^2 \nonumber\\
   &+\sum_{k=1}^{n-1}\mathcal A_U(h_U(k);n)
    +\sum_{k=1}^{n-2}\mathcal A_R(h_R(k);n).             \label{eq:zero-energy}
\end{align}
Indeed, the contribution of the copy over $P$ is $1/a_P$ times the expression on the
right, including the sums over the attached trees. For the difference of the two
potentials on $T$, the absolute value of the slope is $\delta$ along $\mathcal P$ and
zero on all the other branches. We thus obtain the following formula for the resistance
between the cusps.
\[
 R_p=\frac{2B+(n-2)C}{W}
     =\frac{12}{\mu_0(N)}\left(n+\frac{2}{p-1}\right).
\]
The last expression gives $1/W$ also at $n=1$.

We still have to determine which rational tails are contracted. In genus at least two a
nonzero correction occurs only for $M=1$, see \cite[Remark~6.15]{DHM}. If $a$ denotes
the index of the unique supersingular point, the nonzero corrections are given by
\begin{equation}\label{eq:zerotails}
\begin{array}{@{}cccc@{}}
\toprule
 (p,n)&(13,n\ge2)&(7,n\ge3)&(5,n\ge3)\\ \midrule
 T_p&2aB&2aB+4a\lambda&2aB+4a\lambda+aC .\\
\bottomrule
\end{array}
\end{equation}
Indeed, the attached trees end in vertices of positive genus. A rational leaf can
therefore occur only if $S=1$. The mass formula forces $M=1$ and $p\le13$, and for
$p=11$ there are two supersingular invariants. After we contract the two end edges,
\eqref{eq:zero-Igusa} shows that we also have to contract the four outer ordinary side
edges precisely for $p=5,7$. For $p=5$ the two outer unramified roots then have genus
zero and valence one. This accounts for the last term in the table.

\begin{corollary}\label{cor:zero-square}
Suppose that $(N,6)=1$ and $g\geq 2$.
With $E_p$ as in \eqref{eq:once} and \eqref{eq:zero-energy}, the stable
self-intersection of the Arakelov canonical divisor on $X_0(N)$ is given by
\begin{align}
 \stomega={}&-4g(g-1)G_0(N)+H_0(N)\nonumber\\
 &+\sum_{p^n\parallel N}
 \left\{\frac{12d}{\mu_0(N)}\left(n+\frac{2}{p-1}\right)
        -E_p(0,\infty)+T_p\right\}\log p .\label{eq:zero-square}
\end{align}
\end{corollary}
\begin{proof}
The formula follows from Proposition~\ref{prop:twocusp} by substituting the expressions
for the resistance and the mixed integral into \eqref{eq:threeB}.

For example, at $N=37$ the three parallel unit edges give $g=2$, $B_{37}=1$, and
$T_{37}=0$. For $N=5^5$ we return to Example~\ref{ex:zero-5}. We contract the attached
trees and sum the coefficients of the canonical divisor on the side of each successive
path edge containing the first cusp. Here we include the coefficients of the side leaves
on the same side. We obtain
\[
             -1,\ -1,\ 15,\ 79,\ 495,\ 559,\ 575,\ 575 .
\]
It follows that $E_5(0,\infty)=-191594/1875$ and $R_5=11/625$. After we add
$T_5=12/625$, the coefficient of $\log 5$ is $210572/1875$.
\end{proof}

\subsection{Higher-order terms in the self-intersection}\label{sec:zero-higher}

In \cite[Theorem~6.21, (43)]{DHM} we proved that, as $N$ tends
to infinity through integers coprime to $6$, the stable
self-intersection on $X_0(N)$ satisfies
\[
 \frac{\stomega}{g}=2\log N+\log N_1+O(\log\log(3N)).
\]
We now compute the coefficient of $(\log p)/p$ for each
$p^n\parallel N$. We will see that this coefficient depends
only on $n$ and that, once we include these terms in the
formula above, the error is bounded independently of $N$,
see Theorem~\ref{thm:zero-asym}.

We first compute the terms of order $g/p$ in $B_p+T_p$ using
the formulas of Section~\ref{sec:zero-integrals}. For $n\geq 2$ we put
\[
 \beta_n=
 \begin{cases}
 3& n=2,\\
 7/2& n=3,\\
 5/2& n=5,\\
 2& n=4\ \text{or}\ n\ge6 .
 \end{cases}
\]
\begin{lemma}\label{lem:zero-asym}
For $n\ge2$ we have $B_p+T_p=\beta_n g/p+O(g/p^2)$, uniformly in $p,n,M$. For $n=1$ the estimate is
\[
 B_p=g(1+2/p)+O\bigl(g/p^2+c(N)+e_2(N)+e_3(N)+1\bigr).
\]
\end{lemma}
\begin{proof}
We write $A_N=\mu_0(N)/12=Wp^{n-1}(p+1)/(p-1)$. We have $c(p^{2u})=p^{u-1}(p+1)$ for
$u\ge1$ and $c(p^{2u+1})=2p^u$. Together with the genus formula, these identities give
$g\asymp A_N$ in genus at least two and
$g/W=p^{n-1}(1+O(1/p))$. Here we used that $c(M)\le\mu_0(M)$ and that the number of
elliptic points is bounded by $2\mu_0(M)$. For $n=1$ the result now follows from
\eqref{eq:once} by expanding $(p+1)/(p-1)$.

We may thus assume that $n\ge2$. By the explicit formulas for the resistance and the
tail correction, both $dR_p$ and $T_p$ are $O(g/p^2)$, since $np^{-n}\ll p^{-2}$.

It remains to compute the four sums in \eqref{eq:zero-energy} after multiplication by
$W/g$. We start with the $n-1$ edges on the path from the left endpoint to the center.
For the first edge we have $P_e=1+O(1/p)$ by \eqref{eq:kappa}. For the $i$-th edge, with
$2\le i\le n-1$, we obtain $P_e=2p^{i-1}(1+O(1/p))$. Indeed, we have
\[
 Q_h=\tfrac12(p^{2h-1}+1)-6\,c(M)p^{h-1}/\mu_0(M),
\]
so the leading term comes from the coefficient at the preceding root, together with the
coefficients at its two side leaves if the root is unramified. The sum of the earlier
coefficients is $O(1/p)$ times this term. By symmetry we obtain the same contributions
on the other half of the path.

The two edges nearest the center contribute $-4/p+O(p^{-2})$ in total, using length $B$
if $n=2$ and $C/2$ otherwise. The remaining terms sum to $O(p^{-2})$ by summing a
geometric series.

A pair of side edges contributes $p^{4h-2n-1}(1+O(1/p))$, giving $1/p$ to first order
exactly when $n$ is even, at $h=n/2$.

We now consider the contributions from the attached trees. At a given root,
\eqref{eq:far} gives the following leading terms of $(W/g)b_m\ell_m(2G_m-1)^2$, each
with relative error $O(1/p)$.
\[
\begin{array}{@{}ccc@{}}
\toprule
 &m&\textnormal{Leading expression}\\ \midrule
 U&2j+1&p^{4h-2n-1-j}\\
 U&2j+2&p^{4h-2n-2-j}\\
 R&2s+1,\ 2s+2&\tfrac12 p^{4h-2n+1-\lfloor s/2\rfloor}\\
\bottomrule
\end{array}
\]
If we decrease $h$ by one, the leading term is divided by $p^4$, and each value of $h$
occurs at most twice. For the unramified trees, only the first level $m=1$ at the
central root can contribute a term of order $1/p$. This occurs when $n$ is even and
$n\ge4$.

For the ramified trees, a term of order $1/p$ occurs only when $n$ is odd and
$h=(n-1)/2$. Both $s=0$ and $s=1$ give the same power of $p$ whenever the corresponding
levels occur. Thus the central ramified tree contributes $1/(2p)$ to first order for
each $1\le m\le\min(4,n-2)$. The remaining geometric sums are $O(p^{-2})$. We now
subtract the mixed integral as in \eqref{eq:threeB} and obtain the stated values of
$\beta_n$.
\end{proof}

To obtain the coefficient of $(\log p)/p$ in $\stomega/g$, we
add the contribution $-4$ from the archimedean term to the
coefficient in Lemma~\ref{lem:zero-asym}.

\begin{theorem}\label{thm:zero-asym}
We put $\rho_1=2$ and $\rho_n=4-\beta_n$ for $n\ge2$. As $N$ tends
to infinity through integers coprime to $6$, we have
\begin{equation}\label{eq:zero-asym}
 \frac{\stomega}{g}
 =2\log N+\log N_1-\sum_{p^n\parallel N}\rho_n\frac{\log p}{p}+O(1).
\end{equation}
\end{theorem}
\begin{proof}
For the Green function and the height term on the generic fiber we use
\cite[Proposition~2.4 and Theorem~4.1]{JKSS}. In our convention these give
\[
 -4g(g-1)G_0(N)+H_0(N)
 =2g\log N-4g\sum_{p\mid N}\frac{p\log p}{p^2-1}+O(g).
\]
These two terms are independent of the chosen integral model. For the finite
contributions we apply Lemma~\ref{lem:zero-asym} to \eqref{eq:zero-square}. The sum of
$(\log p)/p^2$ converges and
$(c(N)+e_2(N)+e_3(N)+1)\log N=o(g)$ by $c(N)\le\sqrt N\,\tau(N)$ and $e_i(N)\le\tau(N)$,
with $\tau$ the divisor function. This proves \eqref{eq:zero-asym}. Finally, we have
\begin{equation}\label{eq:logsum}
       \sum_{p\mid N}\frac{\log p}{p}\ll\log\log(3N)
\end{equation}
as one sees by splitting the sum at $\log(3N)$ and applying Chebyshev's estimate to the
first part. We thus recover the first row of Theorem~\ref{thm:arith}.
\end{proof}

For $X_{\spc}(N)\simeq X_0(N^2)$ only the coefficients $\rho_{2n}$
occur. We will see in Sections~\ref{sec:sp} and~\ref{sec:ns} that
the same correction term occurs for $X_{\nsc}(N)$. It follows that
the two self-intersections, each divided by the corresponding
genus, differ by a bounded amount.

\Needspace{24\baselineskip}
\begin{remark}\label{rem:remaining-energy}
Let $N=p^r$ with $r\geq 3$ and $p\geq 17$, so that $S\geq 2$
and $T_p=0$. We compute the remaining energy $F_r$ of Banerjee,
Chaudhuri and Das \cite[Proposition~3.8]{BCD}. Put
$e=(p^2-1)p^{2r-4}$. Since a node of thickness $t$ gives an edge
of length $t/e$, their energy $E_r$ is $e\mathcal E_p$.

The divisor $Z_p$ of \eqref{eq:centered} has coefficient $-a$ at
the two ends and $b$ at $O_1^\pm$ and $O_{r-1}^\pm$, where
$a=g+1-S$ and $b=2I_1+S-2$. By \eqref{eq:kappa}, the current
from each of these vertices into the copy over $P$ is its
coefficient divided by $a_PW$. Thus the first sum in
\cite[(3.21)]{BCD} vanishes for every $r\geq 3$. We subtract
the contributions of these six families of edges and use
\eqref{eq:threeB} to obtain
\[
 \frac{F_r}{e}
 =\mathcal E_p-\frac{2Ba^2+4\lambda b^2}{W}
 =(g^2-1)R_p-B_p-\frac{2Ba^2+4\lambda b^2}{W}.
\]
For fixed $r$, the genus formula and \eqref{eq:zero-Igusa} give
$g=\frac{p^{r-1}(p+1)}{12}(1+O_r(p^{-2}))$ and
$b=W(p-11)/2$. By \eqref{eq:zero-lengths} we thus have
\[
 \frac{(g^2-1)R_p}{g}=r+\frac{2}{p}+O_r(p^{-2}),\qquad
 \frac{2Ba^2+4\lambda b^2}{Wg}=2+\frac{2}{p}+O_r(p^{-2}).
\]
The terms $2/p$ cancel. Lemma~\ref{lem:zero-asym} now gives
\[
 \frac{F_r}{eg}=r-2-\frac{\beta_r}{p}+O_r(p^{-2}).
\]
In particular, $F_r/(eg)$ tends to $r-2$, which is the criterion
in \cite[Theorem~3.9]{BCD} for $\stomega\sim 2g\log(p^r)$.

For the applications to heights we can take $N=p^r$ directly in
\cite[Corollaries~1.2 and~1.3]{DHM}. Since $N_1=1$, we obtain
$h_F^{\rm st}(J_0(N))\sim (g/6)\log N$. For every $\epsilon>0$
and all sufficiently large $p$, only finitely many geometric
points $x$ satisfy
$\widehat h_\Theta([x]-[\infty])\leq (1/4-\epsilon)\log N$,
whereas infinitely many satisfy the same inequality with
$1/2+\epsilon$ in place of $1/4-\epsilon$.
\end{remark}

\section{The dual intersection graph for \texorpdfstring{$X_1(N)$}{X1(N)}}\label{sec:one}

We now determine the polarized metric graph of \(X_1(N)\). To see how the
calculation differs from the one for \(X_0(N)\), we first consider the
action on the Bruhat--Tits tree. In this case we fix a generator of the
cyclic subgroup. The stabilizer of this generator fixes a finite subtree
pointwise. We will see that the distance of a vertex to the boundary of this
subtree determines how many levels of the corresponding CM tree we have to
attach. In particular, the unramified components that occur at positive
linking level all have the genus of the Hermitian curve.

\subsection{The ordinary vertices and the fixed subtree}

Let \(p>3\) and write \(N=Mp^n\), with \(p\nmid M\) and \(n\ge1\).
We allow \(M\) to be divisible by \(2\) or \(3\). We put
\[
 J(m)=m^2\prod_{\ell\mid m,\ \ell\ {\rm prime}}(1-\ell^{-2}),
 \qquad C(m)=\sum_{a\mid m}\varphi(a)\varphi(m/a),
 \qquad D_n=J(p^n).
\]
Let \(P=(E,P_M)\) run through the \(S\) geometric supersingular points of
\(X_1(M)\). Since the matrix group fixes a generator, it does not contain
\(-1\). We thus have to use the order \(w_P=|\Aut(E,P_M)|\) of the full
automorphism group. For \(M=1\) this order is \(2\) if the \(j\)-invariant
is different from \(1728\) and \(0\), and it is \(4\) and \(6\),
respectively, at these two points.

To determine \(w_P\) for \(M>1\), let \(\alpha\) be a nontrivial
automorphism fixing \(P_M\). Then \(P_M\) belongs to the kernel of
\(1-\alpha\). For \(\alpha=-1\) this kernel is \(E[2]\). For \(\alpha\)
of order \(3,4,6\), the degree of \(1-\alpha\) is \(3,2,1\), respectively,
as one sees by composing with \(1-\alpha^{-1}\). In particular, \(w_P=1\)
for \(M\ge4\). For the two remaining levels we obtain the following.
\begin{enumerate}
\item For \(M=2\) we have \(w_P=2\), with one exception if \(1728\)
is supersingular. An automorphism of order four fixes one nonzero
point of \(E[2]\) and interchanges the other two. The fixed point
gives one \(P\) with \(w_P=4\).
\item For \(M=3\) we have \(w_P=1\), with one exception if \(0\)
is supersingular. An automorphism of order three fixes two nonzero
points of \(E[3]\). They are interchanged by the sign and hence give
one \(P\) with \(w_P=3\).
\end{enumerate}
There are \(J(M)\) choices for \(P_M\) on a fixed elliptic curve.
By the orbit formula the sum of \(1/w_P\) over the points above its
\(j\)-invariant is \(J(M)/|\Aut(E)|\). The supersingular mass formula
thus gives
\[
 W=\sum_P\frac1{w_P}=\frac{J(M)(p-1)}{24}.
\]
We first describe the ordinary components. For \(0\le i\le n\), we put
\(a_i=\min(i,n-i)\) and \(b_i=n-a_i\). The corresponding vertices are of the
form \(I_{i,u}\), where \(u\in(\Z/p^{a_i}\Z)^\times\). For \(a_i=0\) there
is only one such vertex. Up to a Frobenius twist, the normalization of the
component corresponding to \(I_{i,u}\) is an Igusa curve of exponent \(b_i\)
and tame level \(\Gamma_1(M)\), see \cite[\S13.11]{KM} and
\cite[Proposition~2.3.10]{Cais}. Indeed, the exponents of the connected and
\'etale parts are \(i,n-i\). The generator of the part of larger exponent
gives the Igusa structure. The comparison of the two generators up to the
smaller exponent gives the unit \(u\). For \(M\le4\) we first work with
an auxiliary fine level structure and then forget this structure.

We write \(g_b\) for the genus of the Igusa curve of exponent \(b\)
and tame level \(\Gamma_1(M)\). Over a general point of \(X_1(M)\)
there are \(\varphi(p^b)\) choices of the Igusa generator before
we take the quotient by the automorphisms of the pair \((E,P_M)\).
Thus the separable degree over \(X_1(M)\) is \(\varphi(p^b)/2\)
for \(M=1,2\) and \(\varphi(p^b)\) otherwise. We will show below that
\begin{equation}\label{eq:one-ordinary}
 A_b:=2g_b-2+S
 =\varphi(p^b)\left(\frac{J(M)p^b}{24}-\frac{C(M)}2\right)+W.
\end{equation}

We now describe how these components are connected over a given
supersingular point \(P\). On the framed tube we put \(G=\SL_2(\Zp)\) and
\(H_n=\{h\in G:h e_1\equiv e_1\bmod p^n\}\). The quotient \(G/H_n\) is the
set of primitive vectors modulo \(p^n\), so the index of \(H_n\) in \(G\) is
\(D_n\).

We start with the path \(v_0,\ldots,v_n\) in the Bruhat--Tits tree, where
\(v_i=[\Zp e_1+\Zp p^i e_2]\). At each \(v_i\) with \(0<i<n\) we attach a
tree of depth \(a_i\). There are \(p-1\) branches at the first step and each
branch subsequently splits into \(p\) branches. The successive digits of
\(u\), starting with its nonzero residue, determine the path to \(I_{i,u}\).
We identify \(v_0,v_n\) with the two extreme ordinary vertices. We take one
copy of this tree for each \(P\) and glue the copies along the ordinary
vertices with the same label. The number of vertices along which we glue is
thus
\[
 h_n=\sum_{i=0}^n\varphi(p^{a_i}),\qquad
 h_{2j}=(p+1)p^{j-1}\ (j\ge1),\qquad h_{2j+1}=2p^j .
\]

\begin{lemma}\label{lem:one-fixed}
Let \(V\) be a lattice vertex at combinatorial distance \(l\) from the
apartment containing the path above, and let \(v_i\) be its projection onto
this apartment. We put \(\delta(V)=\min(i,n-i)-l\). Then the fixed subtree
of \(H_n\) consists of the vertices with \(\delta(V)\ge0\). At each such
vertex \(H_n\) acts trivially modulo \(p^{\delta(V)}\) on the corresponding
lattice. In the quotient each outward cone gives a ray to the corresponding
ordinary vertex. This gives the tree described above for a single \(P\).
\end{lemma}
\begin{proof}
For a representative \(\Lambda\) of \(V\), we put
\(\nu_V(X)=\max\{a:X\Lambda\subset p^a\Lambda\}\).
The matrices \(T_+=E_{12}\) and \(T_-=p^n E_{21}\) satisfy
\[
 \nu_V(T_+)=i-l,\qquad \nu_V(T_-)=n-i-l.
\]
Indeed, for \(l>0\) we use the basis \(e_1+p^iz e_2,p^{i+l}e_2\) with
\(z\in\Zp^\times\). The lower left entries of the two matrices in this basis
are \(-p^{i-l}z^2\) and \(p^{n-i-l}\), respectively. All other entries have
at least the indicated valuations. For \(l=0\) we use the diagonal basis.
Since both transvection groups \(1+\Zp T_\pm\) lie in \(H_n\), a fixed
vertex necessarily satisfies \(\delta(V)\ge0\). Conversely, for every \(h\in
H_n\) we can write \(h-1\) as an integral linear combination of \(T_\pm\)
and \(p^nE_{11},p^nE_{22}\). The last two matrices have depth at least
\(n-l\). This proves both the assertion about the fixed vertices and the one
about the action on the corresponding lattices.

It remains to identify the ends. Let \(B\subset G\) be the upper triangular
subgroup. By \cite[Theorem~3.52]{Hel}, the ends are parametrized by
\(B\backslash G/H_n\). For a primitive vector \((x,y)^t\) the invariants are
\(i=\min(v_p(y),n)\) and, for \(0<i<n\), \(u=xy/p^i\bmod p^{a_i}\). Indeed,
in the latter case we can first scale \(y\) to \(p^i\). We can then
translate \(x\) by \(p^i\Zp\) and scale it by \(1+p^{n-i}\Zp\). Under
inversion of the double coset the line generated by \((1,p^iz)^t\)
corresponds to \(u=-z\bmod p^{a_i}\). We thus obtain a single orbit of ends
in each boundary cone, with the same labeling for every \(P\).
\end{proof}

\subsection{The two families of attached trees}

For \(n=1\), the two ordinary vertices are joined by one edge of length
\(w_P/(p-1)\) for each \(P\). We now suppose that \(n\ge2\). We denote an
interior lattice vertex by \(U_0\) and insert a vertex \(R_0\) at the
midpoint of every edge joining two interior lattice vertices. For \(w=w_P\)
the genera of these components and the lengths of the edges are given by
\begin{equation}\label{eq:one-core}
\begin{aligned}
 q(U_0)&=\frac{p-1}{2}\left(\frac{p+1}{w}-1\right),
 &q(R_0)&=0,\\
 \ell(U_0,I_{i,u})&=\frac{wp}{D_n},
 &\ell(U_0,R_0)&=\frac{w(p-1)}{2D_n}.
\end{aligned}
\end{equation}
We now attach the CM trees. At a lattice vertex \(V\) the unramified levels
range over \(1\le m<\delta(V)\). At the midpoint of \(VV'\) the ramified
levels range over \(1\le m\le2t-1\), where \(t=\min(\delta(V),\delta(V'))\).
In the following table the second column gives the number of branches
emanating from a single vertex at the preceding level. The last column gives
the length of each of these branches. The two ramified quadratic fields
contribute equally to the first ramified row.
\begin{equation}\label{eq:one-attached}
\begin{array}{@{}cccc@{}}
\toprule
 \textnormal{Child}&\textnormal{Multiplicity}&q&\ell\\ \midrule
 U_1 &p(p^2-1)/w &p(p-1)/2&p^{3-2n}/(p+1)\\
 U_m,\ m\ge2 &p^3 &p(p-1)/2&p^{2m+1-2n}/(p+1)\\ \midrule
 R_1 &2(p^2-1)/w &(p-1)/2&p^{2-2n}/4\\
 R_m,\ m\ge2\ \text{even}&p&0&p^{m+1-2n}/4\\
 R_m,\ m\ge3\ \text{odd}&p^2&(p-1)/2&p^{m+1-2n}/4\\
\bottomrule
\end{array}
\end{equation}

\begin{proposition}\label{prop:one-reduction}
Equations \eqref{eq:one-ordinary}, \eqref{eq:one-core} and
\eqref{eq:one-attached} give the polarized metric graph of \(X_1(N)\)
before stabilization. Its first Betti number is
\((S-1)(h_n-1)\). In particular, the components at positive even unramified
levels also have the genus of the Hermitian curve. At even ramified levels
we retain the rational components whenever they connect two successive odd
levels.
\end{proposition}
\begin{proof}
We first explain why the unramified tree at \(V\) stops at the indicated
level. For \(0\le m<\delta(V)\), the group \(H_n\) acts as the identity
modulo \(p^{m+1}\). Thus it fixes every label and acts trivially on the
corresponding residue curve, independently of the integral basis we choose
for the CM action. For \(m\ge\max(0,\delta(V))\), we choose one of the two
matrices \(T_\pm\) attaining the minimum in Lemma~\ref{lem:one-fixed}. The
element
\(1+p^{m-\delta(V)}T_\pm\) takes the form \(1+p^mT\) in this lattice,
where \(\bar T\) is nonzero nilpotent. At level zero the unipotent
quotient of \(XY^p-X^pY=1\) is rational, with invariant coordinate
the fixed linear form. At positive level the projection of \(\bar T\)
onto \(\F_{p^2}\) along \(\F_{p^2}w_1\) is nonzero, since every nonzero
element in the latter summand is invertible. Thus the residue action
contains a nonzero central translation of \(z\) on
\(z^p+z=y^{p+1}\), with rational invariant field. This excludes all
later positive-genus descendants as well.

We next consider the ramified tree attached to the midpoint of \(VV'\). Let
\(\mathfrak P\) be the radical of the corresponding Iwahori order. Each of
the depths \(\nu_V(T_\pm)\) changes by exactly one along an edge. For
\(t\ge0\) we thus have \(H_n-1\subset\mathfrak P^{2t+1}\). Indeed, each
transvection matrix has depth at least \(t\) at both endpoints and at least
\(t+1\) at one of them. The diagonal terms have depth at least \(t+1\) at
both endpoints. It follows that \(H_n\) fixes all the labels up to level
\(2t-1\) and acts by the trivial translation at each odd level in this
range.

Suppose now that \(m=2s+1\) with \(s\ge t\). We choose \(T_\pm\) attaining
the minimum at an endpoint of depth \(t\) and put \(h=1+p^{s-t}T_\pm\). The
depths of \(h-1\) at the two endpoints are \(s,s+1\). In the standard
Iwahori basis precisely one of
\[
 p^{-s}(h-1)_{12},\qquad p^{-s-1}(h-1)_{21}
\]
is nonzero modulo \(p\). For \(\pi^2=\eta p\) the coefficient of \(\pi\)
in the CM part of \(h-1\), divided by \(p^s\), is half the sum of
the first expression and \(\eta^{-1}\) times the second. Hence the
translation on the Artin--Schreier curve is nonzero in every adapted
basis. The quotient is rational. The argument also applies for \(t<0\),
so no omitted cone carries additional genus.

We can now determine the number of branches. Before taking the tame
quotient, we have to count all the linking cosets at each of the positive
levels that occur. The successive indices are \(p(p^2-1),p^3,p^3,\ldots\) in
the unramified case and \(p^2-1,p,p^2,p,p^2,\ldots\) for each of the two
ramified fields.

The group \(\Aut(E,P_M)\) embeds into \(\mu_{p+1}\) by reduction
and acts on the Drinfeld curve by scalars. Indeed, the reduced norm
of an automorphism is one and the kernel of reduction is a pro-\(p\)
group, whereas \(w\) is prime to \(p\). Every nonidentity element fixes precisely the
\(p+1\) points at infinity. The Riemann--Hurwitz formula thus gives the
genus \(q(U_0)\) in \eqref{eq:one-core}. For either linking order, \((1,a)\)
can stabilize a first branch only if \(\bar a=1\). The tame group therefore
acts freely on the first branches and hence on all subsequent branches. We
only have to divide the first multiplicities by \(w\). The lengths and
genera at positive levels remain unchanged.

We now determine the edge lengths. Let \(e\) be an edge of the Bruhat--Tits
tree whose farther endpoint is at distance \(j\) from \(v_0\). Its
\(G\)-orbit has cardinality \((p+1)p^{j-1}\). The projected interval has
length
\((p-1)p^{1-j}/(p+1)\) by \cite{Hel}. Hence the edge in the framed
\(H_n\)-quotient has length
\((p-1)/(D_n|\operatorname{Orb}_{H_n}(e)|)\).
The successive orbit sizes beyond a boundary vertex are \(p^j\),
\(j\ge1\), by transitivity on its ends. The ray contributes \(1/D_n\).
The tame quotient multiplies these lengths by \(w\), since it preserves
the ends and acts faithfully on each annulus. The two halves of an
interior edge have equal length by transport to an endpoint, where
the projected depths are \(p/(p+1),1/2,1/(p+1)\). This proves
\eqref{eq:one-core}, including the convention for \(n=1\) after adding
both rays.

To compute the length of an edge of positive linking level, we first
transport the lattice vertex in the unramified case, or the nearer endpoint
of the Iwahori edge in the ramified case, to the standard lattice. In these
coordinates we denote the matrix group \(D_m\) of \eqref{eq:matrix-D} by
\(D_{0,m}\), with a superscript \(U\) or \(R\) when necessary. The conjugate
\(H'\) of \(H_n\) is contained in \(D_{0,m}\), and \([G:H']=D_n\)
by invariance of Haar measure under conjugation. Put \(r_m=\lceil m/2\rceil\).
The expansion factors in this reference chart are
\[
 [D^U_{0,m}:H']=p^{2n-m-2r_m},\qquad
 [D^R_{0,m}:H']=p^{2n-m-1}.
\]
Indeed the trace-zero Cayley lattices are
\(p^m\Zp\omega\oplus p^{r_m}\OO_L w_1\) and
\(p^{\lfloor m/2\rfloor}\Zp\pi\oplus\pi^{r_m}\OO_L w_1\).
Their indices in \(p\mathfrak{sl}_2(\Zp)\) and the trace-zero
Iwahori radical are \(p^{m+2r_m-3}\) and \(p^{m-1}\), respectively.
The two initial group indices in \(G\) are \(p(p^2-1)\) and \(p^2-1\).
We divide the increments at a CM point of maximal order given in
\cite[Theorem~4.34 and Remark~4.35]{DHM} by these expansion factors to
obtain the lengths in \eqref{eq:one-attached}. In the unramified case the
increments are \(1/(p+1)\) and \(p/(p+1)\) at odd and even levels,
respectively. In the ramified case the increment is \(1/4\) at every level.
For instance, for \(n=3\) the first ramified edge has length \(1/(4p^4)\).
This agrees with the calculation of the corresponding annulus in the proof
of \cite[Proposition~4.7]{IT} for \(K_1(\mathfrak p^3)\).

We also record the expansion factors at positive levels for the original
forgetful map on the framed spaces. We have
\begin{equation}\label{eq:one-slopes}
 e_m^U=p^{2n-k-m-r_m},\qquad
 e_m^R=p^{2n-1-m-k+\lfloor r_m/2\rfloor},
\end{equation}
where \(k\) is the distance from \(v_0\) to the lattice vertex or to
the nearer endpoint, respectively. Indeed, we choose an apartment through
the path from \(v_0\) to the attachment, continuing through the
ramified edge in that case. The original ambient group in the new
coordinates imposes on \(D_{0,m}\) the extra condition that the
upper right entry lie in \(p^k\Zp\). The two Cayley lattices project
onto \(p^{r_m}\Zp\) and \(p^{\lfloor r_m/2\rfloor}\Zp\) there.
For the first assertion the two-dimensional complementary summand
modulo \(p\) cannot be triangular, since it contains no nonzero
singular matrix. For the second, \(\pi w_1\) has unit upper right
entry and an Iwahori change of basis preserves its nonvanishing
in the upper off-diagonal line. The Cayley transform multiplies
this entry by a unit. The bounds on \(m\) give \(r_m\le k\) in the first
case and \(\lfloor r_m/2\rfloor\le k\) in the second. We thus obtain
\eqref{eq:one-slopes} by dividing the two reference indices by the
corresponding additional indices.

It remains to calculate the genera of the ordinary components. We do this by
computing the degree of the canonical divisor on the graph. This also gives
a check on the number of components in the attached trees. Let \(F_n\) be
\(w\) times the sum of the coefficients of the canonical divisor at the
nonordinary vertices over one \(P\). We contract each CM tree to its root
and add the corresponding coefficients at this vertex. If we include the
contribution to the valence of the root, each branch contributes twice its
total genus. Before we add these contributions, the coefficient of each
interior lattice vertex is \((p^2-1)/w\).

The valences give \(B_j=(h_j-2)/(p-1)\) interior lattice vertices at
exponent \(j\ge1\). If we remove \(m\) successive layers of boundary
vertices, we obtain the tree for \(n-2m\). With both sums restricted to
\(n-2m\ge2\), we thus obtain
\[
 \frac{F_n}{p^2-1}=B_n
 +(p-1)\sum_{m\ge1}p^{3m-1}B_{n-2m}
 +2(p-1)\sum_{m\ge0}p^{3m}(B_{n-2m}-1).
\]
Since \(B_n=pB_{n-2}+2\), we find by subtraction that
\(F_n-p^3F_{n-2}=(p^2-1)h_n\) for \(n\ge3\). Together with the initial
values \(F_1=0,\ F_2=p^2-1\), this gives \(F_n=h_n(p^{n-1}-1)\). The \(S\)
trees are glued along their \(h_n\) leaves, giving the asserted first Betti
number.

We now compare the degree of the canonical divisor on the graph with
the classical genus formula. We explain the cusp count since \(C(M)/2\)
need not be the number of cusps of \(X_1(M)\). On primitive vectors
\((x,y)^t\) modulo \(m\), the translation \((x,y)\mapsto(x+y,y)\)
has \(\varphi(d)\varphi(m/d)\) orbits with \(\gcd(y,m)=d\). Indeed,
there are \(\varphi(m/d)\) choices for \(y\), and \(x\) runs through
the units modulo \(d\) up to translation. Each orbit has length
\(m/d\). The sign fixes such an orbit only if \(2y=0\) and \(2x\)
is a multiple of \(y\) modulo \(m\). By primitivity this implies
\(m\mid4\). For instance, at \(m=4\) the sign preserves the orbit
of \((1,2)^t\), which gives a cusp of width one. At \(m=N\) we have
\(p\mid N\) with \(p>3\), so all the widths are \(N/d\) and the
number of cusps is \(C(N)/2\), even when \(M\mid4\). There are no
elliptic points at level \(N\). We thus obtain
\[
 \sum_{i=0}^n\varphi(p^{a_i})A_{b_i}+WF_n
 =2g-2=\frac{J(N)}{12}-\frac{C(N)}2 .
\]
This determines \(A_n\) inductively, since it occurs twice and all
other exponents are smaller. Formula \eqref{eq:one-ordinary} satisfies
the identity, as follows by splitting the sum at \(n/2\) and using
\[
 \sum_i\varphi(p^{a_i})\varphi(p^{b_i})p^{b_i}
 =2D_n-(p-1)h_np^{n-1}.
\]
This proves the remaining weight formula.
\end{proof}

For example, consider \(X_1(75)\) at \(5\). Here \(M=3\) and the only
supersingular \(j\)-invariant is \(0\). The eight nonzero points of
\(E[3]\) form two orbits of sizes two and six, with \(w_P=3\) and
\(w_P=1\), respectively. Thus \(S=2\) and \(W=4/3\). By
\eqref{eq:one-core} the two trees have central vertices of genera
\(2\) and \(10\), with six edges of length \(1/40\) and \(1/120\),
respectively. We identify the corresponding ordinary vertices, of
which two have genus \(64\) and four have genus zero by
\eqref{eq:one-ordinary}. The first Betti number is five, so we obtain
\(g(X_1(75))=2\cdot64+2+10+5=145\).

\subsection{The two cusp integrals}

For the rest of this section we assume that \((N,6)=1\), so that
the preceding description applies at every prime dividing \(N\).
We now compute the self-intersection of the Arakelov canonical
divisor. Let \(c,b\) be cusps of
\(X_1(N)\) above \(0,\infty\) on \(X_0(N)\), respectively. On the Tate curve
their \(p\)-primary generators generate the component group and the group of
roots of unity, respectively. The cusps thus specialize to the two extreme
ordinary vertices. The two fibers are also disjoint at primes of good
reduction.

We write \(\overline G\) for the average of \(G(c,b)\) as \(c,b\) vary over
the two fibers. Since each fiber is Galois invariant, this average also
gives the average archimedean intersection. Moreover, since \(\Gamma_1(N)\)
has no elliptic points, the divisor of \(\Delta_{\rm mod}(z)(dz)^6\) is
\(\sum_x(w_x-6)[x]\), where \(x\) runs through the cusps and \(w_x\) denotes
the width of \(x\). By the Manin--Drinfeld theorem, \([K_X-dc]\) is thus
torsion.

We write \(c_p,b_p\) for the two extreme vertices and put
\[
 Z_p=K-(g-1)([c_p]+[b_p]),\qquad
 \mathcal E_p=Z_p^t L^+Z_p,\qquad R_p=r(c_p,b_p).
\]
The local combination in \eqref{eq:twocusp} is
\(B_p=(g^2-1)R_p-\mathcal E_p\), by expanding the two endpoint
divisors as \(Z_p\pm(g-1)([c_p]-[b_p])\). All these calculations may
be made before stabilization, with the contraction term \(T_p\) of
\eqref{eq:twocusp} retained.

\begin{proposition}\label{prop:one-energy}
Suppose that \((N,6)=1\) and \(g\ge2\). Then the stable Arakelov
self-intersection is
\begin{equation}\label{eq:one-square}
 \overline\omega_{\rm st}^{\,2}
 =-4g(g-1)\overline G+
 \sum_{p^n\parallel N}
 \left(\frac{24(g^2-1)}{J(N)}
 \left(n+\frac{2}{p-1}\right)-\mathcal E_p+T_p\right)\log p .
\end{equation}
We can compute \(\mathcal E_p\) on the individual trees as follows. We
contract each CM tree of positive linking level to its root, adding the
coefficients of the contracted vertices at the root. In the tree over \(P\)
we assign to each shared leaf the fraction \(1/(w_PW)\) of its coefficient
in \(Z_p\). For each remaining edge we denote by \(s_e\) the sum of the
coefficients on either side of the edge in this tree. For each contracted
edge we write \(G_e\) for the sum of the genera on the side away from the
root. Then
\[
 \mathcal E_p=\sum_{\rm remaining}\ell_e s_e^2+
               \sum_{\rm contracted}\ell_e(2G_e-1)^2 .
\]
The contraction term is zero except for \(N=25,49\), where it
is \(1/5,1/14\), respectively. For \(N>144\) we have
\(\mathcal E_p\ll g/p^2\) uniformly in \(n\).
If \(n=1\) the centered energy is zero.
\end{proposition}
\begin{proof}
We first compute the effective resistance. The path between the two extreme
leaves over \(P\) has length \(w_P[n(p-1)+2]/D_n\). We send the fraction
\(1/(w_PW)\) of a unit current along this path. Since the factor \(w_P\)
cancels, the potential differences between the common leaves are independent
of \(P\).
The potentials therefore glue and we obtain \(R_p=[n(p-1)+2]/(D_nW)\). This
proves \eqref{eq:one-square}.
After contraction all the interior coefficients are proportional
to \(1/w_P\), as the proof of Proposition~\ref{prop:one-reduction}
shows. The specified allocation therefore has degree zero on each
tree, and the same gluing argument gives the currents \(s_e\).
On a contracted bridge the coefficient sum is \(2G_e-1\) by the
degree formula on the far side, with its single outgoing direction.
For \(n=1\) the two vertices have coefficient \(g-1\) in \(K\).

A rational ordinary leaf can occur only if \(S=1\). The mass formula
then forces \(M=1\) and \(p=5,7,13\), by the automorphism orders
and the criteria for supersingularity of \(0,1728\). For \(b\ge2\)
formula \eqref{eq:one-ordinary} gives \(A_b>0\), and for \(b=1\)
a rational leaf occurs only at \(p=5,7\). In genus at least two this
requires \(n=2\). The \(p-1\) intermediate leaves then disappear,
giving \(T_p=(p-1)wp/D_2\). Both extreme vertices remain, and there
are no further rational tails.

We now prove the bound for the energy. We may assume that \(n\ge2\). The
prime-power formula gives \(C(M)/J(M)\le M^{-1/2}\). Since \(p^{b_i}\sqrt
M\ge\sqrt N\), the ordinary coefficients are positive for \(N>144\). The
other coefficients are nonnegative and there are no rational tails. We
obtain an upper bound for the energy by constructing a flow from the
nonextreme vertices to the two ends. The total ordinary mass at
\(a_i=k\ge1\) is \(m_k\ll J(N)p^{-k}\) by \eqref{eq:one-ordinary}.
We distribute this mass among the trees in the proportions
\(1/(w_PW)\) and send it to the nearer end, dividing it equally if the distances are the same. Each path has at most \(2k\) steps of length at most
\(w_Pp/D_n\), counting a subdivided interior edge as one step.
The largest current in the tree over \(P\) is
\(O(J(N)/(pw_PW))\), and the sum of lengths times absolute currents
is \(O(J(N)/(D_nW))\) by summing \(k m_k\). Their product, summed
over \(P\), bounds this energy by \(O(g/p^2)\).

We next send half the interior mass \(F_n/w_P\) of each tree to each end.
The two flows together have the required boundary by reflection.
Each tree has diameter \(O(p^{-n-1})\), since the central part has
diameter \(O(np^{1-2n})\) and the lengths on a CM path increase
geometrically up to \(m\le n/2-1\) or \(m\le n-2\), respectively.
This second energy is at most
\[
 \sum_P(F_n/w_P)^2 O(p^{-n-1})
 \ll Wp^{2n-3}\ll g/p^2 .
\]
The minimum-energy principle and \((x+y)^2\le2x^2+2y^2\) finish the proof.
\end{proof}

\begin{example}\label{ex:one125}
For \(X_1(125)\) at \(5\) there is one supersingular point, with
\(w=6\). The two interior lattice vertices and their common midpoint
have weight zero. Each lattice vertex meets a leaf of weight \(236\)
and four of weight \(6\), and the midpoint has eight Artin--Schreier
leaves of weight \(2\). Thus \(g=536\). The ordinary edges, half
edges and Artin--Schreier edges have lengths \(1/500,1/1250,1/2500\).
The absolute currents on the two types of ordinary edges, the half
edges and the Artin--Schreier edges are respectively \(64,11,16,3\). Consequently
\[
 R_5=\frac7{1250},\qquad
 \mathcal E_5=\frac{2\cdot64^2+8\cdot11^2}{500}
 +\frac{2\cdot16^2}{1250}+\frac{8\cdot3^2}{2500}
 =\frac{11724}{625},\qquad B_5=\frac{1987617}{1250}.
\]
\end{example}

\subsection{An estimate for the archimedean average}\label{sec:one-archimedean}

It remains to estimate \(\overline G\). We first give an argument for an
arbitrary congruence subgroup, since we will also need it for the nonsplit
Cartan curve. We denote the open modular curve by \(Y\), the hyperbolic area
form by \(dA=dx\,dy/y^2\) and the volume by \(V=\int_YdA\). We put
\(\Delta=-y^2(\partial_x^2+\partial_y^2)\). For an orthonormal basis of
differentials \(f_j(z)\,dz\), we write \(B(z)=\sum_{j=1}^g y^2|f_j(z)|^2\)
and put \(\rho=B/g\). Here we use the pairing
$\langle\omega,\eta\rangle=(i/2)\int_Y\omega\wedge\overline\eta$, so that
$\int_Y B\,dA=g$. We let \(U=\Delta^{-1}(\rho-1/V)\) be the solution of mean
zero and put \(Q=\int_Y U\rho\,dA\).

For a cusp $\alpha$ we choose $\sigma_\alpha$ so that the stabilizer acts by
translations of period one. We denote the finite part of the Eisenstein
series \(E_\alpha(z,s)\) at \(s=1\) by \(K_\alpha\), and the scattering
constant at a cusp $\beta$ by \(C_{\alpha\beta}\). We have
\[
 K_\alpha(\sigma_\beta z)=
 \mathbf 1_{\alpha=\beta}y+C_{\alpha\beta}
 -\frac{\log y}{V}+O(e^{-2\pi y}),\qquad
 R_\alpha=\int_Y K_\alpha\rho\,dA .
\]
For distinct cusps we have
\begin{equation}\label{eq:onegreen}
 G(\alpha,\beta)=2\pi\big(C_{\alpha\beta}+1/V-R_\alpha-R_\beta+Q\big).
\end{equation}
Indeed \(\Delta K_\alpha=-1/V\). At \(\beta\) the equation for \(U\)
gives \(U=-(\log y)/V+u_\beta+o(1)\), with no linear term by square
integrability. On truncating all cusps at height \(T\), integration of
the Eisenstein eigenvalue equation gives
\[
 \int_{Y_T}E_\beta(z,s)\,dA
 =\frac{T^{s-1}}{s-1}-\sum_\gamma\phi_{\beta\gamma}(s)\frac{T^{-s}}s,
\]
where \(\phi_{\beta\gamma}\) is the scattering coefficient. The finite
part is \(\log T+o(1)\). Green's identity applied to
\(K_\beta\Delta U-U\Delta K_\beta\) now gives
\(R_\beta-(\log T)/V=u_\beta-(\log T)/V+1/V+o(1)\), since only the
linear term at \(\beta\) contributes to the boundary integral.
It follows that \(2\pi(K_\alpha-U-R_\alpha+Q)\) has the prescribed
singularity, Laplacian and mean. We thus obtain \eqref{eq:onegreen} by
evaluating this function at \(\beta\).

\begin{lemma}\label{lem:cylinders}
Suppose \(V\asymp g\) and \(r\) specified cusps have pairwise disjoint
embedded period-one cylinders \(y>a\), with \(0<a\le1/8\).
For the average \(R_{\rm av}\) over these cusps and
\(D_B=\|B-g/V\|_{L^2(dA)}\), we have
\[
 |V R_{\rm av}|\ll
 1+\frac{|g-V/(4\pi)|}{g}\log(1/a)+\sqrt{a/r}\,D_B,
 \qquad 0\le VQ\ll D_B^2/g.
\]
The bounds allow elliptic points outside the cylinders.
\end{lemma}
\begin{proof}
On the orthogonal complement of the constants in $L^2(Y,dA)$ the positive Laplacian has spectrum in $[3/16,\infty)$ uniformly in the congruence group, by \cite{Sel} and the continuous spectrum bound $1/4$. Thus
\[
 0\le Q=\langle \Delta^{-1}(\rho-1/V),\rho-1/V\rangle_{L^2(dA)}
 \le \frac{16D_B^2}{3g^2}.
\]
We compare the Bergman
density on any one cylinder with the density on the complete cylinder,
\[
 B_*(y)=4\pi y^2\sum_{m\ge1}m e^{-4\pi my}
       =\frac{\pi y^2}{\sinh^2(2\pi y)} .
\]
We claim that uniformly for \(y\ge4a\),
\begin{equation}\label{eq:one-cylinder}
 |B(\sigma_\alpha z)-B_*(y)|
 \ll \sqrt{a(1+1/y)}\, B_*(y).
\end{equation}
If we restrict to \(y>a\), we can bound \(B\) above by the cylinder series with
\(y-a\) in its exponent. The ratio to \(B_*\) is
\(1+O(a+a/y)\). For the reverse bound we choose a unit differential
\(\eta\) attaining the evaluation norm at \(z\) on the complete
cylinder. In the basis \(\sqrt{4\pi m}\,e^{2\pi imz}dz\), Fourier
orthogonality shows that its squared norm below \(2a\) is
\[
 \frac{\sum_{m\ge1}m e^{-4\pi my}(1-e^{-8\pi ma})}
      {\sum_{m\ge1}m e^{-4\pi my}}
 \le 8\pi a\coth(2\pi y).
\]
We multiply \(\eta\) by a cutoff function that increases linearly from zero
to one between \(a\) and \(2a\), and extend the resulting differential by
zero. Since the hyperbolic derivative of the cutoff function is bounded, the
\(\bar\partial\)-norm of this differential is \(O(\sqrt{a(1+1/y)})\). Its
distance in \(L^2\) to the space of holomorphic differentials is bounded by
a constant times the same quantity. Indeed, the nonzero spectra of
\(\bar\partial^*\bar\partial\) on \((1,0)\)-forms and
\(\bar\partial\bar\partial^*\) on top forms agree, and the latter
identifies with half the scalar Laplacian by the K\"ahler identities.
These identities also follow on a torsion-free finite cover by taking
invariants. The discarded part is holomorphic on \(y>2a\), where the
upper comparison at \(z\) bounds its evaluation by a constant times
\(\sqrt{B_*(y)}\) times its norm. The projected differential has norm
at most one, proving \eqref{eq:one-cylinder}.

We now put \(t=4a\), \(f_t(y)=(y-t)_+^2/y\), and
\(L_t=\sum_\alpha(K_\alpha-f_{t,\alpha})\) over the specified cusps,
where \(f_{t,\alpha}\) is extended by zero. The truncation integral
above and differentiation give
\[
 \int_Y L_t\,dA=r(\log t+3/2),\qquad
 \Delta L_t=-r/V+\sum_\alpha \mathbf 1_{y_\alpha>t}\frac{2t^2}{y_\alpha}.
\]
The cylinders are disjoint, so \(\|\Delta L_t\|_2^2\le4rt/3\).
The spectral gap bounds
\(r^{-1}|\int_Y L_t(B-g/V)dA|\ll\sqrt{t/r}\,D_B\).
On each cylinder, \eqref{eq:one-cylinder} gives
\[
 \int_Y f_{t,\alpha} B\,dA
 =\int_t^\infty (1-t/y)^2B_*(y)\frac{dy}{y}+O(1)
 =-\frac{\log t}{4\pi}+O(1).
\]
Indeed the error on \(t<y<1\) is bounded by a constant times
\(\int_t^1\sqrt{a/y}\,dy/y\), and \(B_*(y)=1/(4\pi)+O(y^2)\)
at zero. If we add the two contributions, we obtain
\(gR_{\rm av}=(g/V-1/(4\pi))\log t+O(1+\sqrt{t/r}\,D_B)\),
as asserted.
\end{proof}

\begin{theorem}\label{thm:one-square}
Let \(N\) tend to infinity through integers coprime to \(6\). Uniformly in
the exponents of the primes dividing \(N\), the stable self-intersection of
the Arakelov canonical divisor on \(X_1(N)\) satisfies
\[
 \overline\omega_{\rm st}^{\,2}
 =3g\log N-2g\sum_{p\mid N}\frac{\log p}{p+1}+O(g).
\]
\end{theorem}
\begin{proof}
Here \(V=\pi J(N)/6\), \(g=1+J(N)/24-C(N)/4\), and
\(C(N)\le N\tau(N)=N^{1+o(1)}\), with \(\tau\) the divisor function.
There are \(r=\varphi(N)/2=N^{1+o(1)}\) unramified lifts of each
extreme cusp of \(X_0(N)\). For each fiber separately the cylinders
\(y>1/N\) are disjoint and embedded, as the cusp at infinity on
\(X_0(N)\) has this property and Fricke interchanges the two fibers.

We first estimate the variance of the Bergman density as required in Lemma~\ref{lem:cylinders}.
In fact every period-one cusp cylinder on \(X_1(N)\) embeds above
\(1/N\). In the conjugated group containing the positive translation
\(T:z\mapsto z+1\), the traces of \(\gamma\) and \(\gamma T\) are
\(2\bmod N\). Their difference, the lower left entry of \(\gamma\),
lies in \(N\Z\). Where a normalized cusp height is at least
\(N^{-1/2}\), the upper cylinder comparison gives
\(B\le1/(4\pi)+O(N^{-1/2})\). Elsewhere the injectivity radius is
at least
\[
 \min\big\{\operatorname{arcosh}((N-2)/2),
             \operatorname{arsinh}(\sqrt N/2)\big\}
\]
by the trace bound for hyperbolic elements and the displacement of
parabolic translations. Restriction to a disk of this radius \(u\)
gives the same upper estimate, since its central density is
\(\coth^2(u/2)/(4\pi)\). As \(\int B\,dA=g\), we obtain
\(D_B^2=\int B^2\,dA-g^2/V\ll g/\sqrt N+C(N)\).
The lemma with \(a=1/N\) now gives \(VR_{\rm av}=O(1)\) on each
fiber and \(VQ=O(1)\).

We next compute the average of the scattering constants. The sum of the Eisenstein series over one fiber is the pullback
of the series at the corresponding cusp of \(X_0(N)\), by coset
decomposition. Hence the average scattering constant is
\(C^{(0)}_{0\infty}/r\). In Fricke coordinates the bottom rows in the
constant term give the Dirichlet series
\(N^{-s}\sum_{(m,N)=1}\varphi(m)m^{-2s}\), since the primitive
second entries range over the units modulo \(m\). Integration over
the real line gives the scattering coefficient
\[
 \frac{\sqrt\pi\,\Gamma(s-1/2)\zeta(2s-1)}
 {N^s\Gamma(s)\zeta(2s)}
 \prod_{p\mid N}\frac{1-p^{1-2s}}{1-p^{-2s}} .
\]
Its residue is \(r/V\). The finite part divided by this residue is
\(-\log N+\sum_{p\mid N}2p\log p/(p^2-1)+O(1)\).
Thus \eqref{eq:onegreen} gives
\[
 -4g(g-1)\overline G
 =2g\left(\log N-\sum_{p\mid N}\frac{2p\log p}{p^2-1}\right)+O(g).
\]
The finite sum in \eqref{eq:one-square} equals
\(g(\log N+2\sum_{p\mid N}\log p/(p-1))+O(g)\), by
Proposition~\ref{prop:one-energy}, convergence of
\(\sum_p(\log p)/p^2\), and \(C(N)\log N=o(g)\).
The stated correction follows from
\(2/(p-1)-4p/(p^2-1)=-2/(p+1)\).
\end{proof}

\section{The split Cartan curve \texorpdfstring{$X_{\spc}(N)$}{Xsp(N)}}\label{sec:sp}

In this section we use the isomorphism $X_{\spc}(N)\simeq X_0(N^2)$
to determine the polarized metric graph of $X_{\spc}(N)$. To compute
the expansion factors of the map to $X(1)$, we first recall which
elliptic curve corresponds to a point of $X_{\spc}(N)$ under this
isomorphism.

\subsection{The middle curve in a cyclic isogeny}

A level structure for the split Cartan subgroup consists of an ordered pair
of complementary cyclic subgroups of order $N$. Indeed, the two subgroups
determine a basis up to the action of the diagonal Cartan subgroup. On a
fixed determinant component we can change the generators by $(a,a^{-1})$. If
we put $D_N=\diag(N,1)$, then
\[
 D_N\Gamma_0(N^2)D_N^{-1}
   =\{g\in\SL_2(\Z):g_{12}\equiv g_{21}\equiv0\bmod N\}.
\]
We can describe the corresponding isomorphism $X_0(N^2)\simeq X_{\spc}(N)$
over $\Q$ as follows. We factor a cyclic isogeny of degree $N^2$ as a chain
$E_0\xrightarrow{f} E\xrightarrow{h}E_2$ of isogenies of degrees $N,N$. We
associate to this chain the triple $(E,\ker\widehat f,\ker h)$. Conversely,
to a triple $(E,A,B)$ we associate the chain $E/A\xrightarrow{\widehat q_A}
E\xrightarrow{q_B} E/B$, where $q_A$ and $q_B$ are the quotient maps.

To see that these constructions are inverse to one another, we only have to
check that the composite is cyclic precisely when the two subgroups are
complementary. For every prime $\ell\mid N$, the image $f(E_0[\ell])$ is the
line of order $\ell$ in $\ker\widehat f$. Thus the composite kills
$E_0[\ell]$ precisely when this line coincides with the line of order $\ell$
in $\ker h$. This gives the assertion. Both maps extend to the
compactifications.

We thus obtain the polarized metric graph of $X_{\spc}(N)$ from the one for
$X_0(N^2)$. For $N=p$, see also \cite[Theorem~4.3]{EP} for the special fiber
and \cite[Theorem~3.5]{BC} for the stable self-intersection. Note that the
map to $X(1)$ sends the above chain to the middle curve $E$. Its analytic
expression on $X_0(N^2)$ is therefore $j(Nz)$. We first describe the graph
in coordinates adapted to this projection.

\begin{proposition}\label{prop:split}
Let $p>3$, let $p^n\parallel N$ with $n\geq 1$ and put $M=N/p^n$. We use the supersingular points of
$X_{\spc}(M)\simeq X_0(M^2)$, with the indices $a_P$ and the genera of the
ordinary components given by Theorem~\ref{thm:zero} at tame level $M^2$.
Over each such point we start with the chain of lattice vertices $U_i$,
$1-n\le i\le n-1$, with a vertex $R_{i+1/2}$ between consecutive lattice
vertices. We attach one leaf at each end of the chain and two additional
leaves $I_i^\pm$ at each $U_i$. We put
\[
 h_i=n-|i|,\qquad t_i=\min(h_i,h_{i+1})=n-\tfrac12-|i+\tfrac12|.
\]
The two end vertices have weight $g(X_0(M^2))$. The weight of each of the
two leaves $I_i^\pm$ is $I_{h_i}$ as in \eqref{eq:zero-Igusa}. The
unramified and ramified roots have weights $(p+1)/(2a_P)-1$ and $0$,
respectively. The lengths of an end edge, an edge between consecutive roots
and an edge from $U_i$ to one of the leaves $I_i^\pm$ are given,
respectively, by
\[
 \frac{a_P}{p^{2n-2}(p+1)},\qquad
 \frac{a_P(p-1)}{2p^{2n-1}(p+1)},\qquad
 \frac{2a_P}{p^{2n-2}(p^2-1)}.
\]
The numbers and genera of the components in the trees attached to $U_i$ and
$R_{i+1/2}$ are given by \eqref{eq:zero-counts} with $h=h_i$ and $h=t_i$,
respectively. At positive linking level the edge lengths are
\[
 \ell^U_m=\frac{p^{m+\lfloor m/2\rfloor+1-2n}}{p+1},
 \qquad \ell^R_m=\frac{p^{m+1-2n-\lceil m/4\rceil}}4 .
\]
We obtain the graph by identifying the $4n$ ordinary leaves with the same
labels over all $P$.
\end{proposition}
\begin{proof}
Under the above isomorphism the index $k$ in the description of the graph of
$X_0(N^2)$ is given by $k=n+i$. Indeed, if we put $S_i=\diag(1,p^i)$ and
denote the local split Cartan subgroup by $H$, then
\[
 S_i^{-1}HS_i=S_{n+i}^{-1}\Gamma_0(p^{2n})S_{n+i}
   =G\cap\begin{pmatrix}
      \Zp^\times&p^{n+i}\Zp\\p^{n-i}\Zp&\Zp^\times
   \end{pmatrix}\qquad (|i|<n).
\]
In this basis we thus obtain the same double cosets and the same quotients
of the residue curves. The two coordinate axes give the two ends. The other
lines leave the apartment at some $i$. Since a diagonal matrix of
determinant one multiplies the slope by a square, we obtain two classes of
such lines at $i$. This accounts for the two additional leaves. We obtain
the lengths by replacing $n$ by $2n$ in the formulas for the cyclic
subgroup. The isomorphism at tame level preserves the automorphism groups.
The action of Frobenius permutes the supersingular points and preserves
their indices.
\end{proof}

We now compute the expansion factors of the projection to the middle curve.
The distance to the standard lattice is $k=|i|$ at $U_i$. At $R_{i+1/2}$ we
use the distance to the nearer endpoint, so that $k=\min(|i|,|i+1|)$. We
divide the increments in \eqref{eq:increments} by the lengths obtained
above. For the expansion factors on the framed disk we thus obtain
\[
 E^U_m=p^{2n-m-\max(k,\lceil m/2\rceil)},\qquad
 E^R_m=p^{2n-m+\lceil m/4\rceil-1-\max(0,k-\lfloor\lceil m/2\rceil/2\rfloor)} .
\]
It remains to calculate the expansion factors at linking level zero. On the
apartment the edge from distance $j$ to $j+1$ has expansion factor
$p^{2n-1-j}$ on both halves. The two end edges have expansion factor $p^n$,
and the expansion factor on a side branch at distance $j$ is
$(p-1)p^{2n-1-j}/2$. Indeed, the segment in the apartment is fixed, whereas
an orbit on a side branch at radius $l>j$ has $(p-1)p^{l-j-1}/2$ elements.
The formulas now follow from \eqref{eq:base-slope}.

\subsection{The self-intersection of the Arakelov canonical divisor}

We now take $(N,6)=1$ and $g\geq 2$. We use the images of the
two standard cusps on $X_0(N^2)$. The isomorphism
preserves the Arakelov metric and the principal polarization. For every
$p^n\parallel N$, we denote by $E^{\spc}_p$ the sum in
\eqref{eq:zero-energy} with $(n,M)$ replaced by $(2n,M^2)$. We make the same
substitution in \eqref{eq:zerotails} to obtain $T^{\spc}_p$, which we take
to be zero in all other cases. By Corollary~\ref{cor:zero-square} we have
\begin{align}
 \stomega={}&-4g(g-1)G_0(N^2)+H_0(N^2)\nonumber\\
 &+\sum_{p^n\parallel N}
 \left\{\frac{12d}{N\mu_0(N)}
     \left(2n+\frac2{p-1}\right)-E^{\spc}_p+T^{\spc}_p\right\}\log p .
 \label{eq:split-square}
\end{align}
We have $\mu_0(N^2)=N\mu_0(N)$. Moreover, $\rho_2=1$ and $\rho_{2n}=2$ for
$n\ge2$. Theorem~\ref{thm:zero-asym} thus gives
\begin{equation}\label{eq:split-asym}
 \frac{\stomega}{g}
 =4\log N-\sum_{p^n\parallel N}
           (1+\mathbf 1_{n\ge2})\frac{\log p}{p}+O(1).
\end{equation}
Here the term $\log N_1$ in \eqref{eq:zero-asym} vanishes at level
$N^2$. Each prime $p\parallel N$ still contributes $-(\log p)/p$
to the correction term in \eqref{eq:split-asym}.

\begin{example}\label{ex:split25}
We illustrate the calculation for $X_{\spc}(25)$. The three lattice vertices
and the two ramified vertices correspond to rational curves. The two central
Igusa curves have genus six each. The two Hermitian curves contribute twenty
to the genus and the eight ramified leaves contribute sixteen. We thus find
$g=48$, in agreement with \cite[Proposition~3.6 and the ensuing genus
calculation]{Tsu57}. The mixed integral is $-4667/750$ and the resistance is
$9/125$. The rational tails that we contract have total length $12/125$, so
that $B_5+T_5=1963/150$.
\end{example}

\section{The nonsplit Cartan curve \texorpdfstring{$X_{\nsc}(N)$}{Xns(N)}}\label{sec:ns}

We now consider the nonsplit Cartan curve $X_{\mathrm{ns}}(N)$. At each
prime power dividing $N$ we take the group of units of the unramified
quadratic algebra as our local Cartan subgroup. Throughout this section we
use the Cartan subgroup itself as the level group.

Let $p>3$, let $p^n\parallel N$ with $n\ge1$ and put $M=N/p^n$.
We allow any $M$ prime to $p$ in the determination of the graph.
We will see that there are only two ordinary components. Over each
supersingular point of the curve of level $M$, these two components
meet a common central component. All the
CM branches of positive genus emanate from this component. In fact, for the
same effective stabilizer order, the tree we have to attach is precisely the
unramified tree at the center of the graph of $X_0(p^{2n})$.

\subsection{The polarized metric graph}

We put $Y=X_{\mathrm{ns}}(M)$, with $Y=X(1)$ for $M=1$, and let
$\mathcal S$ be its geometric supersingular locus at $p$. We write
$S=\#\mathcal S$ and $a_P=|\Aut(E,\eta_M)|/2$ for $P=(E,\eta_M)$,
where $\eta_M$ is the Cartan orbit of a tame basis. For
$\ell^b\parallel M$ we write $\mathcal O_\ell$ for the ring of
integers of the unramified quadratic extension of $\mathbf Q_\ell$.
We let $(\mathcal O_\ell/\ell^b\mathcal O_\ell)^\times$ act by
multiplication on the underlying free module of rank two. This
description also applies at $\ell=2$.

We first compute the index and the number of cusps of $Y$. The
norm on units is surjective modulo $\ell$ and hence modulo every
$\ell^b$, since the trace on the residue fields is surjective and
\[
 \operatorname{N}(1+\ell^j x)\equiv 1+\ell^j\Tr(x)\pmod{\ell^{j+1}}
 \qquad (j\ge 1).
\]
The norm-one subgroup thus has order $(\ell+1)\ell^{b-1}$ and index
$\ell^{2b-1}(\ell-1)$ in $\SL_2(\Z/\ell^b\Z)$. Its orbits on
primitive columns are the fibers of the norm, since a primitive
column represents a unit. The subgroup contains the sign, so by
taking the product over $\ell\mid M$ we obtain
$\mu=M\varphi(M)$ and $c=\varphi(M)$.

For $i=2,3$, let $E_i(M)$ be the number of elliptic points of order
$i$ on $Y$ in characteristic zero. We have
\[
 E_2(M)=\prod_{\ell\mid M}\bigl(2\mathbf 1_{\ell\equiv3\bmod4}\bigr),
 \qquad E_3(M)=\prod_{\ell\mid M}\bigl(2\mathbf 1_{\ell\equiv2\bmod3}\bigr),
\]
where an empty product is one. Indeed, we count the cosets fixed by
the elliptic generators with characteristic polynomials $X^2+1$
and $X^2-X+1$, respectively. If the polynomial is irreducible
modulo $\ell$, its two roots in the quadratic residue field lift
uniquely modulo $\ell^b$. Each root, together with $1$, gives a
basis of the quadratic algebra. Multiplication by the root in
this basis has the companion matrix of the polynomial. We thus
obtain two conjugates of the generator in the Cartan subgroup.
Each has centralizer equal to this subgroup, and we can adjust
the determinant of a conjugating matrix to one by the surjectivity
of the norm. This gives two fixed cosets. If the polynomial has two distinct roots modulo $\ell$,
there is no such conjugate.

It remains to consider the repeated roots at $\ell=2$ for the first
polynomial and at $\ell=3$ for the second. The reductions of the
two generators
\[
 \begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&-1\\1&1\end{pmatrix}
\]
at the respective primes are nonscalar with a single eigenvalue.
Such an element cannot belong to the multiplicative group of the
quadratic residue field. This accounts for the zero factors at
these primes. The same argument applies to the automorphisms of
elliptic curves at $p$. Indeed, if $\iota$ has order four and
$\zeta$ has order six, then $1-\iota$ and $1+\zeta$ have degrees
two and three, respectively. Thus $\iota$ cannot act as $1$ on $E[2]$,
and $\zeta$ cannot act as $-1$ on $E[3]$.

We put
$\delta_2=\mathbf 1_{p\equiv3\bmod4}$ and $\delta_3=\mathbf
1_{p\equiv2\bmod3}$. The numbers of supersingular points with $a_P=2,3$ are
then $\delta_2 E_2(M),\delta_3 E_3(M)$, respectively. In particular, we have
\begin{equation}\label{ns:mass}
 W=\sum_{P\in\mathcal S}a_P^{-1}=\frac{\mu(p-1)}{12},
 \qquad
 S=W+\frac{\delta_2 E_2(M)}2+\frac{2\delta_3 E_3(M)}3 .
\end{equation}
The formula for $W$ follows from the supersingular mass formula. To obtain $S$ we count each point with weight one,
which gives the two correction terms above.

\begin{theorem}\label{ns:graph}
The two ordinary vertices $I^+,I^-$ have the same weight $g_I$, given by
\begin{equation}\label{ns:ig}
 2g_I-2+S=\frac{W}{2}(p^{2n-1}+1)-\frac{c\varphi(p^n)}2.
\end{equation}
For each $P\in\mathcal S$ there is a vertex $U_{P,0}$ joined to each of the
two ordinary vertices. Its weight and the common length of these two edges
are
\begin{equation}\label{ns:side}
 q(U_{P,0})=\frac{p+1}{2a_P}-1,
 \qquad L_P=\frac{2a_P}{(p^2-1)p^{2n-2}}.
\end{equation}
At $U_{P,0}$ we attach a tree with levels $1\le m\le n-1$. The second column
of the table below gives the number of branches emanating from a single
vertex at level $m-1$. The third column gives the genus of each component at
level $m$, and $\ell_m$ is the length of the edge joining the corresponding
vertex to the preceding level.
\begin{equation}\label{ns:table}
 \begin{array}{@{}ccc@{}}
\toprule
 m&\textnormal{Children}&q(U_{P,m})\\ \midrule
 1 &(p+1)/a_P&p(p-1)/2\\
 m\ge 2\text{ even}&p^3&(p-1)/2\\
 m\ge 3\text{ odd}&p&p(p-1)/2\\
\bottomrule
\end{array}
 \qquad
 \ell_m=\frac{p^{m+\lfloor m/2\rfloor+1-2n}}{p+1}.
\end{equation}
The resulting graph is the polarized metric graph of a semistable model of
$X_{\mathrm{ns}}(N)$ and has first Betti number $S-1$. For $n=1$ there are
no additional branches at $U_{P,0}$. In particular, for $N=p$ we recover
\cite[Theorem~3.4]{EP}.
\end{theorem}

\noindent\textit{The normalizer at prime level.}
We briefly compare this description with \cite[Theorem~3.5]{EP} and
\cite[\S3.2]{BMV}. On the chosen determinant component we can represent the
normalizer involution by $z\mapsto u z^p$ on $\F_{p^2}$, where
$\operatorname{Nm}(u)=-1$. Indeed, Frobenius has determinant $-1$. The
involution thus multiplies the norm of a column by $-1$. For $p\equiv1\bmod
4$ it preserves each of the two square classes of norms, so each annulus has
stabilizer of order two. For $p\equiv3\bmod 4$ the involution interchanges
the two annuli. By Section~\ref{sec:descent}, the lengths on $X_{\nsc}^+(p)$
before stabilization are $4a_P/(p^2-1)$ in the first case and $2a_P/(p^2-1)$
in the second. Since $2a_P=|\Aut(E)|$, these are precisely the lengths in
\cite[\S3.2]{BMV}.

\subsection{The two ends and the specialization of cusps}

We start the proof of Theorem~\ref{ns:graph} by determining the ordinary
components. Let $\delta\in\Zp^\times$ be a nonsquare unit. We put
\[
 A=\begin{pmatrix}0&\delta\\1&0\end{pmatrix},\qquad
 G=\SL_2(\Zp),\qquad T=\Zp[A]^\times\cap G,\qquad
 H_n=T G_n ,
\]
where $G_j$ denotes the kernel of reduction in $G$ modulo $p^j$.
The norm on unramified units is surjective, so $H_n$ is the local
group on the chosen determinant component. For $T_j=T\cap G_j$ one has
$[T:T_j]=(p+1)p^{j-1}$ for $j\ge1$, whence
$[G:H_n]=(p-1)p^{2n-1}$.

To see why we obtain two ordinary components, we identify a column
$(x,y)^{\mathsf t}$ with $x+y\sqrt\delta$. The vertices at distance $j\ge1$
from the standard lattice correspond to the lines modulo $p^j$. A primitive
vector is a unit in the quadratic algebra. The square class of its norm thus
depends only on the corresponding line. Conversely, two lines with the same
square class have representatives of equal norm. Their ratio lifts to an
element of $T$. Both classes occur and are preserved by reduction. Even for
$j>n$, the action of $G_n$ preserves the square class, since we can already
distinguish the two classes modulo $p$. We thus obtain two orbits at every
distance, giving two rays in the quotient.

The stabilizer in $T$ of a line modulo $p^j$ is $\{\pm1\}T_j$, since a
scalar of norm one has square one modulo $p^j$. In particular, at $j=n$ the
stabilizer in $T/T_n$ is $\{\pm1\}$. The ordinary component at full level
carries an Igusa generator. The two rays thus give two coarse Igusa curves
of exponent $n$ over $Y$, up to a Frobenius twist, see \cite[\S7]{Wei}. The
square classes of the norms identify the ends over the different points $P$.

Each ray has framed expansion factor $[G:H_n]/2$ on every radial
interval. In fact, the two line orbits have equal size
$(p+1)p^{j-1}/2$, and the double coset index gives the asserted factor.
The radial depth is $p/(p+1)$ by \cite[\S3]{Hel}, so the length
before descent at $P$ is $2/((p^2-1)p^{2n-2})$. The effective tame
group fixes each ray and multiplies this length by $a_P$. The faithful
tangent character will also be visible on the central curve below.

\begin{lemma}\label{ns:cusps}
The geometric cusps are labeled by $(\Z/N\Z)^\times$. At each
prime $p>3$ dividing $N$, their specializations on the graph above
are given by the square class of the $p$-component of this label,
up to simultaneously interchanging $I^+$ and $I^-$. We can choose
two cusps specializing to distinct ordinary components at every
such prime.
\end{lemma}

\begin{proof}
A cusp at full level is represented by a primitive column up to sign.
In the Tate basis $(\zeta_N,q^{1/N})$ the line generated by the first
column is the inverse image of the multiplicative subgroup. More
explicitly, the stabilizer of the standard cusp is the upper unipotent
group together with the sign. The map from an adapted basis to its
first column realizes this quotient and commutes with changes of basis.
The norm-one Cartan orbits on primitive columns at each prime power
are exactly the norm fibers, and contain the sign. The Chinese
remainder theorem gives the label in the statement.

On the ordinary Tate chart the projection of $\zeta_{p^n}^b q^{c'/p^n}$
to the component group of the split $p^n$-gon is $c'$ modulo $p^n$.
Its kernel in the level module is therefore the same multiplicative
line that labels the ordinary component. Passing from the column to
this line takes its norm to its square class. A change of the generator
of the multiplicative subgroup multiplies the norm by a square, and a
change of determinant component by a Cartan element multiplies both
norms by a common unit. Thus the relative square class is independent
of these choices. By the Chinese remainder theorem we can choose
a unit $u$ modulo $N$ which is a nonsquare modulo each prime $p>3$
dividing $N$. The labels $1$ and $u$ give the required pair on the
graph before stabilization, including when an ordinary component
is rational.
\end{proof}

We now compute the genera of the two ordinary components. The coarse Igusa
cover has degree $d_I=\varphi(p^n)/2$ over $Y$. By \cite[\S12.9]{KM}, the
different exponent at a supersingular point on a fine base is
$\varphi(p^n)-1+F_n$, where
\[
 F_n=\sum_{j=1}^{n-1}(p-1)p^{n-1-j}(p^{2j}-1)
     =(p^{n-1}-1)(p^n-1).
\]
The tame indices of the auxiliary quotient are $2a_P$ upstairs and
$a_P$ downstairs. Transitivity of the different gives
$d_I-1+F_n/(2a_P)$ on the coarse cover. At a cusp the multiplicative subgroup of the Tate curve gives the
Igusa structure without ramification. In fact, a unipotent element
in the tame Cartan subgroup fixing a primitive column is trivial,
since that column is a unit. At an ordinary elliptic point of
order $i$ we have index $i$, since its automorphisms act faithfully
on the generator modulo sign. Riemann--Hurwitz and the genus formula for $Y$ now give
\[
 2g_I-2+S=d_I(\mu/6-c)+(d_I+F_n/2)W ,
\]
which simplifies to \eqref{ns:ig}.

\subsection{The center and its unramified branches}

We next determine the component corresponding to $U_{P,0}$. Over
$\overline{\F}_p$ we write the equation of the Drinfeld curve as
$XY^p-X^pY=1/(2\tau)$, where $\tau^2=\bar\delta$. If we put $u=Y+\tau X$ and
$v=Y-\tau X$, we obtain $u^{p+1}-v^{p+1}=1$.
The torus acts by $(u,v)\mapsto(\lambda u,\lambda^{-1}v)$ for
$\lambda^{p+1}=1$. Hence $x=uv$ and $y=u^{p+1}+v^{p+1}$ generate
the invariant field, since recovering $u$ requires degree at most
$p+1$ and then $v=x/u$. The automorphisms of the tame point act by
common scalars of order $2a_P$, hence through $\mu_{a_P}$ on $x$.
The final curve has coordinates $R=x^{a_P},y$ with
\[
               y^2=1+4R^{(p+1)/a_P}.
\]
The degree is even and prime to $p$, giving the genus in
\eqref{ns:side}. At the two points at infinity $y/R^{(p+1)/(2a_P)}$
has values $\pm2$. Before the last quotient $1/x$ is a uniformizer
there with faithful $\mu_{a_P}$-character.

We now determine which CM branches we have to attach to the central
component. Here it is important to distinguish the fixed generator $A$ of
the Cartan subgroup from the CM embedding, which varies with the label. For
the unramified decomposition $M_2(\Zp)=\OO_L\oplus\OO_L w_1$ with
$\omega^2=\delta$ and $w_1^2=1$, we write
\[
 A=\alpha\omega+\beta w_1,\qquad
 \delta\alpha^2+\operatorname{N}_{L/\Qp}(\beta)=\delta,\qquad
 \alpha=\frac{\operatorname{tr}(A\omega)}{2\delta}.
\]
The level $m$ matrix stabilizer is
$D_m=G\cap(1+p^m\OO_L+p^r\OO_Lw_1)$, where $r=\lceil m/2\rceil$.

\begin{lemma}\label{ns:orthogonal}
The quotient of the residue curve corresponding to a label of positive
linking level at the center has positive genus if and only if $m<n$ and
$p^r\mid\alpha$. In this case the matrix stabilizer of the label in $H_n$ is
$T_rG_n$. The effective tame group acts freely on the labels satisfying
these conditions at level one.
\end{lemma}

\begin{proof}
We put $C(X)=(1+X)(1-X)^{-1}$. If $d'=v_p(\alpha)<r$, then
$C(p^{m-d'} A)$ belongs to $D_m$. Its field coefficient after
subtracting $1$ has a nonzero trace-zero leading term at depth $m$,
since $2(m-d')>m$. Its complementary coefficient has depth at least
$r$, strictly greater for even $m$. The residue action is a nonzero
central translation of the Hermitian curve in both parities, with
rational quotient. For $m\ge n$, $C(p^m\omega)\in G_n$ gives the
same conclusion. Changing to a descendant conjugates the matrix
embedding by a field unit and a matrix congruent to $1$ modulo $p^r$,
so a failed test at $m<n$ persists.

Conversely, suppose that $m<n$ and $p^r\mid\alpha$. Then $\beta$ is a unit.
For $c'\in p\Zp$, the complementary coefficient of $C(c'A)$ has valuation
$v_p(c')$. If $v_p(c')\ge r$, then the field coefficient also satisfies the
required congruence. Since $D_m\subseteq G_1$ and $G_n\subset D_m$ when
$m<n$, we find $H_n\cap D_m=T_rG_n$.

For odd $m$ the field coefficient has depth at least $2r=m+1$, so the action
is trivial. For even $m=2r$, we can choose a representative of the label for
which $\alpha=0$. Indeed, for $j\ge r$ we conjugate by $C(p^j b w_1/2)\in
D_m$. Up to sign, the change in the field part is
\begin{equation}\label{ns:commutator}
          p^j(\beta b^\sigma-b\beta^\sigma)\pmod{p^{j+1}}.
\end{equation}
The residue map in parentheses surjects onto the trace-zero line and
has kernel $\bar\beta\F_p$. Successive conjugations remove all digits
of $\alpha$, with convergent product in $D_m$. After dividing the
Hermitian coordinates $t,z$ by $\bar\beta,\operatorname{N}(\bar\beta)$,
the residue action of $T_r$ is
$(t,z)\mapsto(t+c',z+c't+(c')^2/2)$ for $c'\in\F_p$.
Its invariant coordinates $V=t^p-t$ and $Z=z-t^2/2$ satisfy
$Z^p+Z=-V^2/2$. They generate the quotient field since $t$ has degree
at most $p$ over it and determines $z$. This proves the asserted
positive genera.

At level one the framed matrix quotient of the initial labels is
$T(\F_p)\backslash\SL_2(\F_p)$. The map
$T(\F_p)\eta\mapsto\eta^{-1}\bar A\eta$ identifies it with the
trace-zero matrices of square $\bar\delta$. Indeed the centralizer is
the torus and norm surjectivity adjusts the conjugating determinant.
The surviving labels have $\bar\alpha=0$ and hence
$\operatorname{N}(\bar\beta)=\bar\delta$, giving $p+1$ choices.
The quaternionic tame action on the right is by CM field units $z$
of norm one. Conjugation multiplies $\bar\beta$ by $z^\sigma/z$
or its inverse, which fixes a nonzero $\bar\beta$ only for $z=\pm1$.
This leaves $(p+1)/a_P$ first children whenever $n\ge2$.
\end{proof}

We can now determine the number of branches emanating from each vertex. We
suppose that the next level is still less than $n$. If the given level is
$2r-1$, the divisibility condition on $\alpha$ is the same at level $2r$.
The stabilizer acts trivially on these directions, so we obtain all $p^3$
branches.

If the given level is $2r$, we start with $[D_{2r}:D_{2r+1}]=p^3$ possible
labels. There are $p^2$ choices for the complementary coefficient $b$ modulo
$p$ and, for each of these, $p$ choices for the trace-zero coordinate. For
$\alpha=0$ we see from \eqref{ns:commutator} that the next digit vanishes
precisely when $\bar b\in\bar\beta\F_p$. The translation group acts freely
on the resulting $p^2$ labels. We thus obtain $p$ branches. There is no
further contribution from the tame group.

The matrix index $[G:D_m]=(p^2-1)p^{m+2r-2}$ and
Lemma~\ref{ns:orthogonal} give the framed expansion factor
\[
 [D_m:D_m\cap H_n]=
 \frac{[G:H_n]\,[H_n:T_r G_n]}{[G:D_m]}=p^{2n-m-r}.
\]
By \cite[Theorem~4.34 and Remark~4.35]{DHM}, the increments at an unramified
CM point of maximal order are $1/(p+1),p/(p+1)$ at odd and even levels,
respectively. We divide these increments by the expansion factor above to
obtain the lengths in \eqref{ns:table}. The effective tame group acts freely
on the first branches, so these lengths remain unchanged in the quotient.

\subsection{The remaining branches and the genus of the graph}

To finish the proof, we have to show that all the other branches contract.
We choose a basis adapted to a path starting at the standard lattice. At
distance $j$ along this path the matrix of $A$ is of the form
\[
 A_j=\begin{pmatrix}
        a_0&p^j b_0\\ p^{-j}c_0&-a_0
      \end{pmatrix},
 \qquad c_0\in\Zp^\times ,
\]
since $\bar A$ preserves no line. For $j>0$ the reduction of
$p^j A_j$ is nonzero nilpotent. Thus $C(p^j A_j)$ gives a unipotent
action on the Drinfeld curve with rational quotient, as the fixed
linear coordinate has degree $p$. At a positive unramified level
$m$, we use $C(p^{m+j}A_j)$. Its leading coefficient has nonzero
projection to the field part in every CM basis, since a nonzero
element of the complementary residue summand is invertible. It gives
a central translation and hence a rational quotient.

On the edge from distance $j$ to $j+1$, now allowing $j=0$, let
$\mathfrak P$ be the radical of the adapted Iwahori order. At level
$2s+1$, the deviation $C(p^{s+j+1}A_j)-1$ belongs to
$\mathfrak P^{2s+1}$ and has only its lower-left coordinate nonzero
modulo $\mathfrak P^{2s+2}$. A change by Iwahori units preserves
both off-diagonal lines. For a ramified generator
$\pi=\left(\begin{smallmatrix}0&1\\p\epsilon&0\end{smallmatrix}\right)$
the coefficient of $\pi$ in the field part of this deviation $B$ is
$(B_{12}+B_{21}/(p\epsilon))/2$, of valuation $s$. This gives
a nonzero translation on the Artin--Schreier curve. The even levels
are rational already. Consequently all these branches contract, and
the two rays with their central trees give the asserted incidence.

The total genus of level $m\ge1$ over $P$ is
$(p^2-1)p^{2m-1}/(2a_P)$ by \eqref{ns:table}. In particular the sum
of the genera over $P$, including the center, satisfies
\begin{equation}\label{ns:local}
 B_P:=2g_{\mathrm{loc}}(P)=\frac{p^{2n-1}+1}{a_P}-2.
\end{equation}
The $S$ paths between the two ordinary vertices give $S-1$ independent
cycles. This proves Theorem~\ref{ns:graph}. We can also check the genus
directly. If we substitute \eqref{ns:mass}, \eqref{ns:ig} and
\eqref{ns:local}, we recover the classical genus formula
\[
 2g_I+S-1+\frac12\sum_P B_P
 =1+\frac{N\varphi(N)}{12}-\frac{\varphi(N)}2
   -\frac{E_2(N)}4-\frac{E_3(N)}3 .
\]

For instance, take $N=10$ and $p=5$. We have $M=2$, $E_2(2)=0$
and $E_3(2)=2$. By \eqref{ns:mass} there are two supersingular
points, both of index three. The two ordinary components and the
two central components are rational. The four edges have length
$1/4$ and form a cycle, so that we recover $g(X_{\nsc}(10))=1$.

\begin{example}\label{ns:25}
For $X_{\mathrm{ns}}(25)$ the only supersingular point is $j=0$,
with $a_P=3$. The two ordinary vertices have genus $6$ and each is
at distance $1/100$ from the rational center. The center also carries
two Hermitian leaves of genus $10$, each at distance $1/150$. Its
valence is four, so it remains in the stable graph. The total genus
is $2\cdot6+2\cdot10=32$.
\end{example}
\subsection{Opposite cusps and the finite term}

For the remainder of this section we assume that $(N,6)=1$.
We can then use the graph just determined at every prime dividing
$N$. For the computation of the self-intersection, we would like to choose two
cusps that specialize to distinct ordinary components at every prime
dividing $N$. We call a pair of cusps \emph{opposite} if the ratio of their
norms is a nonsquare modulo every $p\mid N$. This condition is Galois
invariant. Indeed, we can change the determinant component by multiplying by
a Cartan unit, which multiplies both norms by the same factor. By
Lemma~\ref{ns:cusps}, the two sections then meet opposite Igusa components
before stabilization. At primes away from $N$, the description of the
prime-to-characteristic level structure on the Tate curve shows that
distinct cusp orbits remain disjoint.

We denote the average of the Green function over ordered pairs of opposite
cusps by $\overline G_{\nsc}$. If we fix either entry, the number of choices
for the other entry is independent of the fixed cusp. Thus each cusp occurs
equally often in either position.

We put $L_*=2/((p^2-1)p^{2n-2})$, so that $L_P=a_PL_*$, and use the notation
$B_P$ of \eqref{ns:local}. For the contribution of the attached trees, we
use $\mathcal A_U(n;2n)$ from \eqref{eq:layer} and \eqref{eq:far} with $h=n$
and cyclic exponent $2n$. Indeed, before division by $a_P$, this is
precisely the sum for the tree in \eqref{ns:table}.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:ns-square}
Suppose that $(N,6)=1$ and $g\geq2$.
The stable self-intersection of the Arakelov canonical divisor on the
nonsplit Cartan curve is given by
\begin{align}
 \stomega={}&-4g(g-1)\overline G_{\nsc}+H_{X_{\nsc}(N)}
                      +\sum_{p\mid N} B_p\log p,\nonumber\\
 B_p={}&\frac{2L_*}{W}(g^2-1)
           -\frac{L_*}{2}\sum_P a_P B_P^2-W\mathcal A_U(n;2n).
 \label{eq:ns-square}
\end{align}
Thus to evaluate the finite sum it suffices to know the number of
supersingular points for each of the three possible values of $a_P$.
\end{proposition}
\begin{proof}
We first calculate the resistance between the two ordinary vertices. The $S$
paths between them are in parallel and have resistances $2L_P$, so that
$R_p=2L_*/W$. For the centered divisor $Z_p$, the two ordinary vertices have
the same potential by symmetry. Once we contract the CM tree over $P$ to its
root, the latter has valence two and hence coefficient $B_P$. Each of the
two edges thus carries a current of $B_P/2$. This gives the second term in
the expression for $B_p$. The third term follows from \eqref{eq:bridge}.
Note that we do not need to assume that $B_P$ is proportional to $1/a_P$.

It remains to check that there are no rational tails to contract when
$g\ge2$. A rational ordinary leaf can occur only if $S=1$. By
\eqref{ns:mass} this implies that $M=1$ and $p\in\{5,7,13\}$. For $n\ge2$
the corresponding Igusa curve has positive genus. For $n=1$ the only
rational leaves occur at $5,7$, in which case the genus of the modular curve
is less than two. The result now follows from \eqref{eq:threeB}.
\end{proof}

For instance, for the graph in Example~\ref{ns:25} we find that the
resistance is $1/50$ and the centered energy is $40^2/200+2\cdot19^2/150$.
This gives $E_5(c,b)=-961/150$ and $B_5=1147/150$. In
Figure~\ref{fig:cartans} we see the additional ramified branches that occur
in the split case.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    line cap=round, thick,
    vertex/.append style={minimum height=6mm,inner sep=2pt,font=\scriptsize},
    ordinary/.append style={minimum width=12mm},
    H/.append style={minimum width=13mm},
    AS/.append style={minimum width=12mm}]
  \begin{scope}[xshift=-36mm]
    \node at (0,2.55) {$X_{\spc}(25)$};
    \node[U] (center) at (0,0) {$g=0$};
    \foreach \s in {-1,1}{
      \node[R] (root) at (2.03*\s,0) {$g=0$};
      \draw (center) -- (root);
      \foreach \b in {-1.78,-.65,.65,1.78}{
        \node[AS] (leaf) at (3.84*\s,\b) {$g=2$};
        \draw[AScolor] (root) -- (leaf);
      }
      \node[H] (herm) at (-.87,1.48*\s) {$g=10$};
      \node[ordinary] (ord) at (.87,1.48*\s) {$g=6$};
      \draw[Hcolor] (center) -- (herm);
      \draw[Ocolor] (center) -- (ord);
    }
  \end{scope}
  \begin{scope}[xshift=49mm]
    \node at (0,2.55) {$X_{\nsc}(25)$};
    \node[U] (center) at (0,0) {$g=0$};
    \foreach \s in {-1,1}{
      \node[ordinary] (ord) at (2.12*\s,0) {$g=6$};
      \node[H] (herm) at (0,1.48*\s) {$g=10$};
      \draw[Ocolor] (center) -- (ord);
      \draw[Hcolor] (center) -- (herm);
    }
  \end{scope}
\end{tikzpicture}
\caption{The two stable Cartan graphs at $5$. Each vertex is labeled with its genus $g$. In both graphs the edges to the genus-six and genus-ten vertices have lengths $1/100$ and $1/150$, respectively. In the split graph the other rational vertices are at distance $1/125$ from the center and their genus-two leaves are at distance $1/500$ from them.}
\label{fig:cartans}
\end{figure}

\subsection{The scattering constant for opposite norm classes}\label{sec:ns-scattering}

We now compute the average of the scattering constants that occurs in the
archimedean contribution. We first note that all cusp widths are $N$.
Indeed, an upper unipotent translation in a conjugate of the Cartan subgroup
fixes a primitive column. Since this column represents a unit of the
quadratic algebra at each prime power dividing $N$, the translation is
trivial modulo $N$. We put $r=\varphi(N)$, $\mu_N=Nr$, $V=\pi\mu_N/3$ and
\[
                 c_* =2\gamma-2\log 2-2\zeta'(2)/\zeta(2),
\]
where $\gamma$ is Euler's constant. We retain the notation of \eqref{eq:onegreen}.

\begin{lemma}\label{lem:ns-scattering}
For a fixed cusp $\beta$, the average of $C_{\alpha\beta}$ over cusps $\alpha$ opposite to $\beta$ satisfies
\[
 V\overline C_{\nsc}=c_*-2\log N+
                    \sum_{p\mid N}\frac{2p\log p}{p^2-1}.
\]
\end{lemma}
\begin{proof}
We first move $\beta$ to infinity by an integral change of basis. The norm
of a column representing $\alpha$, divided by the norm of the first basis
vector, is now given by a quadratic form $Q_\beta$ with $Q_\beta(1,0)=1$.
This form is anisotropic modulo each $p\mid N$. We write $\chi_p$ for the
Legendre character. To average over the cusps opposite to $\beta$, we assign
to a primitive column $(d',-c')^t$ the weight
\[
 \frac1{\varphi(N)}
 \prod_{p\mid N}\bigl(1-\chi_p(Q_\beta(d',-c'))\bigr).
\]
Indeed exactly the fraction $2^{-\#\{p:p\mid N\}}$ of all norm classes is opposite.

To see how this column enters the calculation of the constant term, we
consider a matrix with bottom row $(c',d')$. Its inverse has first column
$(d',-c')^t$. Before we take the average, the cusp Eisenstein sums together
run over all primitive bottom rows up to sign. Indeed, we can separate these
rows according to the orbit of the first column of the inverse, with
translations by the cusp width as stabilizer. The two scalings to period one
give the denominator $|Nc'z+d'|^{2s}$ and numerator $y^s$. For $c'>0$ we
group the terms according to $d'$ modulo $Nc'$ and integrate over the real
translation variable. There are $N\varphi(c')$ residue classes with
$(d',c')=1$.

If $p\mid(c',N)$, the local character is one and the weight vanishes.
Otherwise $d'$ is uniformly distributed modulo $p$ for each $p\mid N$. The
character has average $-1/p$, since the monic quadratic in $d'$ has nonzero
discriminant. Indeed, after we complete the square, we have to count
solutions of $y^2=x^2-b$ with $b\ne0$. The factorization $(x-y)(x+y)$ gives
$p-1$ solutions. By the Chinese remainder theorem the local averages are
independent. We thus obtain the following expression for the averaged
scattering coefficient.
\begin{align*}
 &\frac{\sqrt\pi\,\Gamma(s-1/2)}{\Gamma(s)}
 \frac{N^{1-2s}}{\varphi(N)}
 \prod_{p\mid N}(1+1/p)\sum_{(m,N)=1}\frac{\varphi(m)}{m^{2s}}\\
 &\qquad =
 \frac{\sqrt\pi\,\Gamma(s-1/2)\zeta(2s-1)}{\Gamma(s)\zeta(2s)}
 \frac{N^{1-2s}}{\varphi(N)}
 \prod_{p\mid N}\frac{(1+1/p)(1-p^{1-2s})}{1-p^{-2s}} .
\end{align*}
The unrestricted factor has residue $3/\pi$ and finite part $(3/\pi)c_*$ at $s=1$. Each displayed Euler factor is one there, with logarithmic derivative $2p\log p/(p^2-1)$. The residue of the full expression is $1/V$, which gives the assertion.
\end{proof}

\subsection{The height of the elliptic divisor}

To estimate the height in \eqref{eq:ellheight}, we will construct disjoint
disks around an elliptic point and a cusp at every place. We have to specify
the algebraic local parameters in which we measure the radii. For a
parameter $z$ at $x$, we use the tangent vector $v=\partial_z$, so that
$dz(v)=1$. With our convention $G=-\log G_{\rm Ar}$, we have
\[
 -\log\|v\|_{\rm Ar}=\lim_{y\to x}\bigl(G(x,y)+\log|z(y)|\bigr)
\]
by adjunction \cite[\S2]{dJ}. The change $z\mapsto az$ adds $\log|a|$ for
the new tangent vector $a^{-1}v$. For algebraic $a$ the corresponding
changes sum to zero by the product formula.

\begin{lemma}\label{lem:ell-height}
If $P$ is an elliptic point on $X_{\nsc}(N)$ and $c$ is a cusp, then
$\widehat h_\Theta([P-c])\ll 1+\log N$. Consequently
$|H_{X_{\nsc}(N)}|\ll_\epsilon N^\epsilon$ for every $\epsilon>0$.
\end{lemma}
\begin{proof}
We write $j_0=j(P)$ and put $e=3$ at $0$ and $e=2$ at $1728$. Since $P$ has
the full effective elliptic stabilizer, the coarse $j$-map is unramified at
$P$. We can thus use $z=j-j_0$ as a parameter at $P$. At $c$ we use the Tate
parameter $q_N$, where $q_N^N=q$ for the standard modular parameter. The
leading term of the cusp expansion determines a cotangent vector up to a
root of unity. We take the dual vector at $c$ and $\partial_z$ at $P$, and
enlarge $F$ so that the sections and these tangent vectors are defined over
$F$.

We claim that at every rational prime $l$ there are disjoint embedded disks
\[
       v_l(z)>r_l,\qquad v_l(q_N)>0,\qquad
       0\le r_l\le 2e\,v_l(N)+O(\mathbf 1_{l\mid6})
\]
about the two sections, in the respective coordinates. The cusp assertion
follows from the Tate curve, whose punctured parameter disk has $|j|>1$.

For $l>3$ we use $y^2=x^3+t x+1$ at $j_0=0$ and $y^2=x^3+x+t$ at $1728$. The
parameter $z$ is a fractional linear function of $t^e$ with zero constant
term and unit derivative in $t^e$. The family has good reduction over
$v_l(t)>0$. All the $N$-torsion points at $t=0$ extend analytically to
$v_l(t)>2v_l(N)$. To see this, we lift each point first to a section of the
smooth family over the complete local base after a finite extension. Its
multiple by $N$ is zero modulo $t$. In a formal parameter the correction is
the solution of a power series equation with integral coefficients, constant
term in $(t)$ and linear coefficient $N$ times a unit. Hensel iteration
converges on each smaller closed disk, with a unique solution in the ball of
valuation greater than $v_l(N)$. This gives the asserted analytic
extensions, which preserve the relations among the sections by uniqueness.
They define a map to the modular curve through $P$. The map is invariant
under $t\mapsto\zeta_e t$ near zero by local invertibility of $j$ there,
hence on the entire disk by analytic continuation. It descends to $t^e$ and
supplies the claimed inverse branch in $z$.

For $l=2,3$, we first pass to a finite extension over which the two elliptic
curves at $t=0$ have good reduction. For each curve we fix a change of
Weierstrass coordinates giving good reduction. After the same change on the
family, all coefficients are integral and the discriminant is a unit on
$v_l(t)>C_l$ for a constant independent of $N$. The torsion is prime to $l$,
and the same argument works there. If we shrink the disk by a further
bounded amount, the fractional linear map in $t^e$ gives an isomorphism of
disks. This proves the claim at all places.

We include the boundary points of these disks in a semistable vertex set,
with no vertices inside them, and resolve the nodes after extension. This is
possible by the semistable vertex set description of models \cite{ABBR}. At
almost all places one can use the original smooth model. The sections are
disjoint. In the coordinate $z$ the tangent lattice at $P$ is generated by
$\varpi_v^{e_v r_l}\partial_z$ up to a unit, where $e_v$ is the local
ramification index and $\varpi_v$ a uniformizer. In particular $\partial_z$
has order $-e_vr_l$ in this lattice. Thus the finite contribution to the
self-pairing of $P-c$ in these tangent vectors is $-\sum_l r_l\log l$.
Orthogonalization against the components adds a nonnegative energy.

At the complex places there are disjoint coordinate disks of fixed positive
radii about $P$ and $c$. At $P$ we lift a small fixed disk at $j_0$
containing no other branch value, using the unramified sheet. At the cusp
one may take $|q_N|<e^{-2\pi}$, which lies above the standard cusp
neighborhood. We choose smaller circles of radii $r_P,r_c$ in these
coordinates. The Green energy of the difference of their uniform probability
measures is nonnegative by the Dirichlet integral. It equals the regularized
pairing of $P-c$ in the chosen parameters minus $\log(r_P r_c)$. Indeed the
logarithmic kernel contributes $-\log r$ on a circle of radius $r$. After
its removal, the Laplacian in either variable of the remainder is
independent of the other variable. If we subtract local potentials in one
variable at a time, we obtain a function which is harmonic in each variable
separately. These potentials contribute zero to the integral since our
measure has total mass zero. The mean value property gives the assertion.
Thus every regularized archimedean pairing is bounded below by the fixed
constant $\log(r_P r_c)$.

By adjunction the tangent vectors give the arithmetic self-intersections of
the sections, with the diagonal regularization $\lim_{y\to
x}(G(x,y)+\log|z(y)|)$ at the center of a parameter $z$. The
Faltings--Hriljac theorem now gives $-2\widehat h_\Theta([P-c])\ge -O(1+\log
N)$. Finally there are at most $2^{1+\#\{p:p\mid N\}}$ elliptic points. The
second assertion therefore follows from the triangle inequality for the
square root of the height in \eqref{eq:ellheight}.
\end{proof}

\subsection{The asymptotic formula for the self-intersection}

\begin{theorem}\label{thm:ns-asym}
As $N$ tends to infinity through integers coprime to $6$, the stable
self-intersection of the Arakelov canonical divisor on the nonsplit Cartan
curve satisfies
\begin{equation}\label{eq:ns-asym}
 \frac{\stomega}{g}
 =4\log N-\sum_{p^n\parallel N}
            (1+\mathbf 1_{n\ge2})\frac{\log p}{p}+O(1).
\end{equation}
In particular, after division by the genus, we obtain the same leading term
and the same correction term for the two Cartan curves.
\end{theorem}
\begin{proof}
We first consider the archimedean contribution. In the normalized
coordinates at all $r=\varphi(N)$ cusps, the cylinders $y>1/N$ are embedded
and disjoint, since they are the inverse images of the standard cusp
neighborhood on $X(1)$. We claim that $B\ll1$ uniformly in $N$. Over the
compact part of the standard fundamental region of height at most two, we
restrict to small disks of fixed radius upstairs. By compactness and proper
discontinuity, the multiplicity of their projection is bounded uniformly by
that for $\SL_2(\Z)$. We can thus apply the estimate on a disk, also above
the elliptic points. For larger heights we use the upper bound on a cylinder
with lower cutoff $1/N$ and $y>2/N$. This gives $D_B^2\ll g$.

Since $g=V/(4\pi)+O(\varphi(N)+\tau(N))$ and $V\asymp N\varphi(N)$,
Lemma~\ref{lem:cylinders} gives $VR_{\rm av},VQ=O(1)$. Each cusp occurs
equally often in either position in the ordered pairs of opposite cusps. By
Lemma~\ref{lem:ns-scattering} and \eqref{eq:onegreen}, we obtain
\[
 -4g(g-1)\overline G_{\nsc}
 =4g\log N-4g\sum_{p\mid N}\frac{p\log p}{p^2-1}+O(g).
\]

For the finite contribution we put $P_0=p^{2n-1}$. We have
$g=WP_0(1+O(1/p))$ by the genus formula, and $L_*P_0=2p/(p^2-1)$. Hence the
first two terms on the right of \eqref{eq:ns-square} for $B_p$, divided by
$g$, are $4/p+O(p^{-2})$ and $-1/p+O(p^{-2})$. For the second term we use
$\sum_P a_P B_P^2=WP_0^2(1+O(1/p))$ by \eqref{ns:local}. At $n\ge2$ the
$m=1$ term of $W\mathcal A_U(n;2n)/g$ is $1/p+O(p^{-2})$ by \eqref{eq:far}.
At $m=2j+1$ and $2j+2$ the terms are $O(p^{-1-j})$ and $O(p^{-2-j})$,
respectively, so all levels from two onward contribute $O(p^{-2})$. Thus
\[
             B_p/g=(3-\mathbf 1_{n\ge2})/p+O(p^{-2}).
\]
We now combine the archimedean and finite contributions. By
Lemma~\ref{lem:ell-height} and the bound $\sum_p(\log p)/p^2<\infty$, we
obtain \eqref{eq:ns-asym}. Together with \eqref{eq:logsum}, this completes
the proof of Theorem~\ref{thm:arith}.
\end{proof}

\section{The wild quotient in residue characteristic three}\label{sec:three}

We now consider reduction at $3$. We write $N=3^nM$ with
$n\geq 1$ and $3\nmid M$. As in the proof of
\cite[Theorem~3.52]{Hel}, we first add a full level structure
of order prime to the residue characteristic and then pass to
the quotient. On the framed deformation disk we can use the
method of \cite[\S4]{DHM} to determine the metric. To descend
to the modular curve we have to take the quotient by
the automorphisms of the supersingular elliptic curve preserving
the level structure of order $M$. At $3$ the two exceptional values
$0$ and $1728$ have the same reduction, and this quotient can be
wildly ramified. For instance, an automorphism of order three
can act trivially on a residue curve and still multiply the
lengths of the adjacent edges by three. We use the Legendre family
to describe the action on the deformation parameter. On the
covering curve we determine the stabilizer of each edge and the
image of each vertex stabilizer on its residue curve separately.

The local calculation on the Lubin--Tate tower applies in odd
residue characteristic. Indeed, we can take $K=\mathbf Q_3$ in
\cite[Theorems~5.1.2 and~6.4.4]{Wei}. We use the graph and the
equivariant covering of \cite[\S\S6.3--6.4]{Wei} at the auxiliary
level. The description of the actions
on the residue curves is given in \cite[Definition~4.3.1 and
\S\S5.5--5.8]{Wei}. Here Theorem~5.1.2 of \cite{Wei} treats the
unramified case and the odd ramified levels. At even ramified
levels the residue curve is rational by the proof of
\cite[Theorem~6.4.4]{Wei}, and we use
\cite[Proposition~A.1]{DHM} for the action on the affinoid.
The latter result includes level zero and requires only that
$2$ be invertible. We thus have the same incidence relations on
the framed tube as in Section~\ref{sec:recipe}.

\subsection{The deformation disk and the map to the coarse line}

Up to isomorphism there is a unique supersingular elliptic curve
over $\overline{\F}_3$, given by $E_*:y^2=x^3-x$. Its automorphism
group has order twelve. On the $x$-coordinate we obtain the
transformations $x\mapsto a x+b$, where $a=\pm1$ and $b\in\F_3$.
These give the quotient of the automorphism group by the sign,
which is isomorphic to $S_3$.

We fix an ordering of the nonzero points of order two and consider
the Legendre family
\[
 E_\lambda:\quad y^2=x(x-1)(x-\lambda),\qquad t=2\lambda-1 .
\]
The supersingular value of the parameter is $\bar\lambda=-1$, so
that $v_3(t)>0$ on the corresponding residue disk. We claim that
$t$ is a parameter on the framed deformation disk. Indeed, since
two is a unit, the ordering of the points of order two lifts uniquely
through infinitesimal thickenings. After an affine change of the
$x$-coordinate, the first two roots are $0$ and $1$. The third root
then determines $\lambda$, and the sign acts trivially on $\lambda$.

For this local calculation we can work on a fine modular curve by
adding a full level structure of level four or five. If we want to
carry out the construction simultaneously for several curves, we can
choose an auxiliary level prime to $3M$ and lift the ordering on each
of the disks separately.

By Serre--Tate theory we can identify this disk with the deformation
disk of the formal group of height two. To compare the metrics,
let $u=f(t)$ be an integral Lubin--Tate parameter. We have
$f(0)\in3W(\overline{\F}_3)$ and $f'(0)$ is a unit. For distinct
$t_1,t_2$ in the open disk, the quotient
$(f(t_1)-f(t_2))/(t_1-t_2)$ is therefore a unit. In particular, the
depth of a disk centered at $c$ in the $t$-coordinate agrees with
the depth of its image centered at $f(c)$ in the $u$-coordinate.

In terms of $t$, the $j$-invariant and the action of the permutations
of the three roots are given by
\begin{align}
 j&=64\frac{(t^2+3)^3}{(t^2-1)^2},&
 j-1728&=64\frac{t^2(t^2-9)^2}{(t^2-1)^2},\nonumber\\
 \sigma(t)&=\frac{t+3}{1-t},&\iota(t)&=-t .
 \label{eq:threelegendre}
\end{align}
Here $\sigma$ has order three and $\iota$ has order two. Up to
conjugation, parameters on the quotients by the subgroups of
orders $2,3,6$ are given respectively by
\[
              t^2,\qquad w(t)=\frac{t(t^2-9)}{t^2-1},
                     \qquad w(t)^2=\frac{j-1728}{64}.
\]
Indeed, up to a constant unit, $w(t)$ is the product of the three
translates of $t$ under $\langle\sigma\rangle$. In each case the
given function is invariant and its degree is the order of the
subgroup, so it generates the corresponding field of invariants.

We now determine the map on the corresponding Berkovich disks.
We write $\eta_t(c,r)$ for the Gauss point of the disk given by
$v_3(t-c)\ge r$. For $0\le r\le1$, the image of $\eta_t(0,r)$ is
$\eta_j(1728,6r)$. The two points $\pm\sqrt{-3}$ above $0$ lie in
distinct directions at $r=1/2$. Similarly, the three points $0,3,-3$
above $1728$ lie in distinct directions at $r=1$. The slope on the
whole segment is six. To see how the separable and inseparable
degrees of the map on the residue curves change along this segment,
we compute the following reductions.
\[
\begin{array}{@{}cccc@{}}
\toprule
 r& z&\textnormal{Normalized reduction}&
     (\deg_{\rm sep},\deg_{\rm ins})\\ \midrule
 1/2&t/\sqrt{-3}&\overline{j/1728}=(1-\bar z^2)^3&(2,3)\\
 3/4&t/3^{3/4}&\text{a unit times }\bar z^6&(2,3)\\
 1&t/3&\overline{(j-1728)/(64\cdot3^6)}=(\bar z^3-\bar z)^2&(6,1).\\
\bottomrule
\end{array}
\]
In the second row we divide $j-1728$ by an element of valuation
$9/2$ before reducing. We will also need the different at the origin
of the disk in the special fiber. Since
$\bar\sigma(t)-t=t^2/(1-t)$ and the involutions act nontrivially on
the tangent space, the lower ramification groups are $S_3,C_3,1$.
We thus obtain a different exponent of seven.

\subsection{The framed metric at three}\label{sec:three-metric}

The projection theorem in \cite[Theorem~4.34]{DHM} is stated for
$p>3$. We only need the case of maximal CM orders on the framed
disk. We explain why the proof in this case also works for $p=3$.
In particular, we will use neither the tame quotient of
\cite[Remark~3.32]{DHM} nor a parameter on the $j$-line in the
calculation of the periods.

We first determine the depths $t_j=3^{1-j}/4$ and
$t'_j=1/(2\cdot3^j)$ of the lattice vertices and the midpoints in
the framed disk. For this we use the family $y^2=x^3+T x^2-x$.
The Hasse invariant modulo three is $T$, so we can take $T$ as a
deformation parameter. If $q$ is the inverse of the $x$-coordinate
of a nonzero point of order three, the division polynomial gives
\[
                 q^4+6q^2-4Tq-3=0.
\]
On the skeleton of the annulus $0<r=v_3(q)<1$ we thus have
$v_3(T)=\min(3r,1-r)$. The dual isogeny interchanges the two
boundary points of the annulus and hence sends $r$ to $1-r$.
We obtain the two breakpoints $1/4,3/4$ and the fixed point $1/2$
of the involution. For a noncanonical isogeny starting at height
$H\le3/4$ we have $r=H/3$. The target has height $H/3$ and the
dual isogeny is canonical. We now obtain the asserted depths by
repeating this calculation along paths without backtracking.

\begin{lemma}\label{lem:threeprofile}
For a maximal CM order, let $r_m$ be the depth of the projection of
the Shilov point at linking level $m$, measured from the corresponding
CM deformation. Then we have
\[
\begin{array}{@{}ccccccc@{}}
\toprule
 m&0&1&2&3&4&\textnormal{General formula}\\ \midrule
 U&3/4&1&7/4&2&11/4&
   r_{2s}=s+3/4,\quad r_{2s+1}=s+1\\
 R&1/2&3/4&1&5/4&3/2&r_m=1/2+m/4 .\\
\bottomrule
\end{array}
\]
In particular, for $k=0$ the increments in \eqref{eq:increments}
alternate between $1/4$ and $3/4$ in the unramified case and are all
equal to $1/4$ in the ramified case.
\end{lemma}

\begin{proof}
The calculation above gives the two depths at level zero. Let
$m\geq1$ and fix a CM point $x$ with maximal order. We write
$z=\pi_0(x)$ and let $\xi$ be the Shilov point of the affinoid
$\mathcal Z_{x,m}$ in \cite[Definition~2.45]{DHM}. The uniqueness
of $\xi$ follows from \cite[Lemma~2.49 and Corollary~2.50]{DHM},
whose proofs use \cite[Remark~5.1.3 and \S6.4]{Wei} and apply in
odd residue characteristic.

We first recall the calculation of the period at infinite level.
For the Gross--Hopkins period map and its domains of injectivity,
see \cite{HG,Lo}. Let $L$ be the CM field of $x$, let $\sigma$
be its nontrivial automorphism and let $\lambda_0,\lambda_1$
be the two eigen-quasi-logarithms of
\cite[Definitions~4.20--4.21]{DHM}, with $\lambda_0(x_0)=0$ for
the chosen CM Tate vector $x_0$. In the centered coordinates
$X_i=\alpha_i(x_0+Y_1)+\alpha_i^\sigma Y_2$ we have
\[
 \psi_{x,\infty}=\pi_0^*\psi_x
   =\frac{\lambda_0(Y_2)}{\lambda_1(x_0)+\lambda_1(Y_1)},\qquad
 \lambda_0(Y_1)\lambda_1(x_0+Y_1)
      =\lambda_0(Y_2)\lambda_1(Y_2).
\]
Both equalities follow from the rank-one condition in
\cite[Lemma~4.27]{DHM}.

We put $(q,h)=(9,1)$ in the unramified case and $(q,h)=(3,1/2)$
in the ramified case. We write $y$ for the compatible-root
coordinate associated to $\lambda_0$, $B=v_3(y(x_0))$ and
$c_0=h/(q-1)$. The defining inequalities of the affinoid give
\[
 v(y(Y_1))\ge q^m B,\qquad
 v(y(Y_2))\ge
 \begin{cases}
  3^m B & U,\\
  3^s B & R,\quad m=2s,\\
  2\cdot3^s B & R,\quad m=2s+1.
 \end{cases}
\]
Indeed, a change of integral parameter with invertible linear
term preserves the valuations. A Frobenius twist of the coordinate
multiplies both sides by the same factor. In the last row the
exponent is $(3+1)3^s/2$ by \cite[Remark~2.46]{DHM}.

We recall why these inequalities suffice to compute the valuation
at $\xi$, as in \cite[Proposition~4.28]{DHM}. The lower bounds for
the valuations of $\lambda_0$ and $\lambda_1$ at coordinate
valuation $b$ are, respectively,
\[
 \mathcal L(b)=\min_{i\in\Z}\{ih+q^{-i}b\},\qquad
 \mathcal L_1(b)=
 \begin{cases}\mathcal L(3b)-1& U,\\ \mathcal L(b)& R.\end{cases}
\]
Since $\lambda_0(x_0)=0$, we have $B=c_0 q^j$ for some integer $j$.
We have $d:=v_3(\lambda_1(x_0))=\mathcal L_1(B)$. Indeed, in the unramified
case $3B$ is strictly between two breakpoints. In the ramified case
the two terms of minimal valuation cancel for $\lambda_0(x_0)$.
For $\lambda_1(x_0)$ their relative sign changes and $2$ is a
unit. Thus $d=j-1+3c_0$ in the first case and $d=j/2+c_0$ in the
second. Since $\mathcal L_1(q^mB)=d+mh$, the denominator of $\psi_{x,\infty}$
has constant valuation $d$ on $\mathcal Z_{x,m}$.

Suppose first that we are in the unramified case or that $m$ is
odd. We choose $\beta$ of trace zero and valuation $m$ for the
discrete valuation of $L$ with value group $\Z$. We can take
$3^m$ times a trace-zero unit in the unramified case and the
$m$-th power of a trace-zero uniformizer in the ramified case.
Then $a=(1+\beta)/(1-\beta)$ has norm one and
$\operatorname{ord}_L(a-1)=m$. The point $x'=x\cdot(i_1(a),1)$
has the same determinant as $x$ and centered coordinates
$((a-1)x_0,0)$. Hence $x'\in\mathcal Z_{x,m}$, and the function
$f=y(Y_1)/y(x_0)^{q^m}$ has absolute value one at $x'$ and
vanishes at $x$. For each scalar $b$ of absolute value at most one
we obtain
\[
 |f-b|_\xi=\|f-b\|_{\rm sp}\geq
       \max\{|b|,|f(x')-b|\}=1 .
\]
The reduction of $f$ at $\xi$ is therefore transcendental over the
algebraically closed residue field. At the breakpoint $q^mB$ the
initial form of $\lambda_0(Y_1)$ is, up to scaling, $T-T^q$ with
$T$ a Frobenius power or root of this reduction, by
\cite[Proposition~4.13]{DHM}. It is nonzero. Thus
$v_\xi(\lambda_0(Y_1))=(j+m)h+c_0$.

We apply $\mathcal L$ and $\mathcal L_1$ to the lower bound for
$v_\xi(y(Y_2))$. We obtain the following lower bounds for the two
valuations.
\[
\begin{array}{@{}ccc@{}}
\toprule
  &v_\xi(\lambda_0(Y_2)) &v_\xi(\lambda_1(Y_2))\\
\midrule
 U,\ m=2s   &j+s+c_0    &j+s-1+3c_0\\
 U,\ m=2s+1 &j+s+3c_0   &j+s+c_0\\
 R,\ m=2s+1 &d+m/4       &d+m/4\\
\bottomrule
\end{array}
\]
In each row the two entries add up to $(j+m)h+c_0+d$. By the
rank-one identity both inequalities are equalities. Thus the translate of the CM
point in the first coordinate suffices to determine both
valuations in the second coordinate.

For $R$ and $m=2s>0$ we use \cite[Lemma~A.2]{DHM}. In this case a
translation in the linking group fixes $\xi$ and adds a nonzero
constant to the reduction of the normalized second coordinate.
This reduction is therefore transcendental, and the same
breakpoint calculation gives $v_\xi(\lambda_0(Y_2))=d+m/4$.
We conclude that
\[
 v_\xi(\psi_{x,\infty})=
 \begin{cases}
 s+3/4& U,\quad m=2s,\\
 s+1& U,\quad m=2s+1,\\
 m/4& R .
 \end{cases}
\]

It remains to pass to the deformation disk. In an integral
parameter $u$, let $u_z=u(z)$ and let $\eta(r)$ denote the Gauss
point of the disk $v_3(u-u_z)\ge r$. In the maximal-order case
the period profile of \cite[Corollary~4.33]{DHM} reads
\[
 v_{\eta(r)}(\psi_x)=
 \begin{cases}
 r & U,\quad r\ge 1/4,\\
 r-1/2 & R,\quad r\ge 1/2 .
 \end{cases}
\]
We recall the normalization to make clear that this calculation
is on the framed disk. In the open disk specified by the strict
inequality in either row, $\psi_x$ has just the simple zero $z$
and no pole, by \cite[Lemmas~4.26 and~4.29]{DHM}. Thus
$\psi_x/(u-u_z)$ is a unit of constant absolute value. In the
ramified case conjugation exchanges the two Hodge forms and
preserves the boundary point, so the boundary valuation is zero.
In the unramified case the canonical isogeny at depth $1/2$
preserves this depth and sends the period to $3/\psi_x$, with
the compatible framing of \cite[Lemma~4.32]{DHM}. The preservation
of depth follows also from the division polynomial above. Thus the
period valuation at that depth is $1/2$. These arguments use only
the maximal-order case of \cite[\S4.4]{DHM} and the invertibility of
$2$.

Finally, $\pi_0(\xi)$ is a Gauss point centered at $u_z$. Indeed,
for every scalar $b$ we have $|u-b|_{\pi_0(\xi)}\geq |u_z-b|$
by the Shilov property. The ultrametric inequality then gives
\[
 |u-b|_{\pi_0(\xi)}
   =\max\{|u-u_z|_{\pi_0(\xi)},|u_z-b|\}.
\]
The spectral norm on the affinoid is multiplicative by uniqueness
of the Shilov point. Thus its algebra has no nontrivial idempotent,
and its Berkovich spectrum is connected. Its image under $\pi_0$
is therefore connected and contains the segment from $z$ to
$\pi_0(\xi)$. The valuation of the period everywhere on this
segment is at least $v_\xi(\psi_{x,\infty})$, which is strictly
larger than the boundary value in either case. Thus the image
point lies inside the disk where the displayed profile holds.
The asserted depths now follow.
\end{proof}

\subsection{The quotient rule for a wild stabilizer}

We now explain how to pass from the framed calculation to the
quotient. We choose a common full level with a fine auxiliary level
prime to three and take an invariant refinement of the skeleton.
After subdividing at the inversions, the stabilizer of each edge
fixes both endpoints. Let $J$ be a finite group acting faithfully
on the connected covering curve. If $\bar e$ and $\bar v$ are the
images of an edge $e$ and a vertex $v$, respectively, then
\begin{equation}\label{eq:wildrule}
        \ell(\bar e)=|J_e|\ell(e),\qquad
        q(\bar v)=g(C_v/J_v),
\end{equation}
where $C_v$ is the smooth residue curve at $v$. To compute the genus
we use the image of $J_v$ in the automorphism group of $C_v$.
For the length we need the order of the full edge stabilizer, even
if the action on the reduction has a kernel.

Indeed, let $z$ be a coordinate on the annulus corresponding to $e$.
The norm parameter $\prod_{\alpha\in J_e}\alpha^*z$ has absolute
value $|z|^{|J_e|}$ on the skeleton. Its Laurent polygon gives a
finite map of degree $|J_e|$, so this parameter gives the quotient
annulus. The assertion on residue curves follows from the orbit
polynomial in Section~\ref{sec:residue-curves}. We can apply the
same argument with the norm on concentric closed disks containing
the orbit of the center. This shows that the quotients of the
complementary disks are again disks, see also
\cite[Remark~3.2.3(i)]{Tem}.

For a level group $H'$ written in a basis adapted to a maximal CM
order, the length on the framed quotient is
$\ell(e)=\Delta_{0,m}/[D_m:D_m\cap H']$. This formula also applies
when $H'$ is not contained in the standard compact subgroup.
Indeed, we first pass to the intersection of the two groups and
then take the two normal cores in succession. The stabilizer order
on the common refinement cancels in the ratio of the degrees.
For half of an edge in the lattice tree we use the increment $1/4$
and the determinant-one Iwahori stabilizer in a basis of the
incident lattice.

We can now apply \eqref{eq:wildrule}. For a morphism of quotient
graphs we multiply the original slope by the order of the edge
stabilizer on the target and divide by the corresponding order on
the source. We subdivide whenever either order changes. To obtain
simultaneous skeleta, we take the invariant hull of the marked
fibers and the prescribed vertices on a common normal cover. We
then pass to the intermediate quotients. Each marked point of type
one gives an infinite ray in the skeleton of the punctured curve.
For the compact curve we can truncate the rays once the marked
points have separated, forget the markings and stabilize the graph.

\subsection{Simultaneous skeleta at levels three, four and five}\label{sec:joint}

As an example, we determine simultaneous skeleta for the three
projections from the full modular curves of levels $3$, $4$ and $5$
to the $j$-line. We work with one connected component at each level
and mark the fibers over $0,1728,\infty$. Since this calculation
is local at $3$, we can also use the auxiliary level four. We put
\[
 A=\eta_j(0,0),\quad B=\eta_j(0,3),\quad D=\eta_j(1728,9/2),\quad
 C=\eta_j(1728,6),\quad E=\eta_j(0,9/2).
\]
Since $v_3(1728)=3$, the paths from $A$ to $0$ and $1728$ separate
at $B$. In particular, $D$ and $E$ have the same depth but lie on
different branches. We will see below how the point $E$ arises on
passing to a common full level.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.2cm,y=1cm,line cap=round,thick,>=stealth]
 \draw[->] (0,0)--(-1.4,0) node[left] {$\infty$};
 \draw[black] (0,0)--(3,0) node[midway,below] {$3$};
 \draw[Ucolor] (3,0)--(4.5,0) node[midway,below] {$3/2$}
     --(6,0) node[midway,below] {$3/2$};
 \draw[->,Ucolor] (6,0)--(7.38,0) node[right] {$1728$};
 \draw[Rcolor] (3,0)--(3,1.5) node[midway,right] {$3/2$};
 \draw[->,Rcolor] (3,1.5)--(3,2.38) node[above] {$0$};
 \foreach \x/\lab in {0/A,4.5/D,6/C}
   \fill[black] (\x,0) circle (2pt) node[above=2pt] {$\lab$};
 \fill[black] (3,0) circle (2pt) node[below=2pt] {$B$};
 \fill[Rcolor] (3,1.5) circle (2pt) node[left=2pt] {$E$};
\end{tikzpicture}
\caption{The marked target at three. The three arrows denote infinite rays. The extra vertex $E$ records a change in the cubic cover over the Legendre disk.}
\label{fig:joint}
\end{figure}

In the following table we write $b\times e$ if there are $b$ edges
above the given edge, each with expansion factor $e$. To determine
the length of a finite edge on the source, we divide the corresponding
length in Figure~\ref{fig:joint} by $e$. For $M=4,5$ we put $s=4,10$,
respectively.
\[
\begin{array}{@{}cccccccc@{}}
\toprule
 &AB&BD&DC&BE&E0&C1728&A\infty\\\midrule
 X(3)&4\times3&4\times3&6\times2&4\times3&4\times3&6\times2&4\times3\\
 X(M)&s\times6&s\times6&s\times6&2s\times3&2s\times3&3s\times2&(6s/M)\times M\\
 X(3M)&4s\times36&4s\times36&24s\times6&16s\times9&48s\times3&
             72s\times2&(48s/M)\times3M\\
\bottomrule
\end{array}
\]
We start with the second row. The degree of the map from $X(M)$
to the $j$-line is $6s$, and its restriction to each supersingular
disk has degree six. We have one ordinary vertex above $A$ and one
path above $A,B,D,C$ for each disk. By \eqref{eq:threelegendre}
there are two directions toward $0$ at $B$, each of degree three,
and three directions toward $1728$ at $C$, each of degree two.
The cusp widths are $M$.

For the first row we use the Hesse coordinate $T$ on $X(3)$, see
\cite[\S7.3]{KLV}. If we put $d=T^3-1$, then
\[
 j=27\frac{T^3(T^3+8)^3}{(T^3-1)^3},\qquad
 j-1728=27\frac{(d^2-18d-27)^2}{d^3}.
\]
The four vertices above $B$ are the Gauss point and the points
$\eta_T(\zeta_3^i,1)$ for $0\le i\le2$. The zeros of $j$ are
$0,-2\zeta_3^i$ and the poles are $\infty,\zeta_3^i$, so that at
each of the four vertices we have one direction toward a zero and
one toward a pole. The paths from these vertices meet at
$V=\eta_T(1,1/2)$ above $D$. On the path from the Gauss point to
$V$ the image of $\eta_T(1,r)$ has depth $3+3r$ about $1728$ for
$0\le r\le1/2$. The other three paths are conjugate under the group
of the covering.

At $V$ we put $z=(T-1)/(\zeta_3-1)$ and $H=\bar z^3-\bar z$. After
rescaling, the second formula reduces to $(H^2+1)^2/H^3$. Its six
double zeros give the six edges above $DC$, each with expansion
factor two. This accounts for the full degree twelve above every edge.

Finally, we consider the covering of $X(M)$ by $Y=X(3M)$. Its
group is $\SL_2(\F_3)$, of order $24$. The quotient by the quaternion
subgroup of order eight gives a cubic cover. The formula for $j$ in
terms of the Hesse coordinate gives $j^{1/3}$. We can now
use the formula for $j$ in the Legendre family to write the cubic
extension on the disk as
\[
                D_0^3=\lambda(\lambda-1),\qquad 4D_0^3=t^2-1.
\]
We choose $d_0$ with $d_0^3=-1/4$ above $t=0$. For
$0<u=v_3(t)<3/4$ the binomial expansion gives
$v_3(D_0-d_0)=2u/3$. At $u=3/4$ the linear and cubic terms have
the same valuation. After rescaling we obtain a separable
Artin--Schreier equation. Beyond this depth the three roots lie
in separate disks.

We now consider a direction toward a zero of $j$. If $t_0^2=-3$
and $a=v_3(t-t_0)>1/2$, we have $v_3(D_0^3+1)=a+1/2$. The linear
and cubic terms now have the same valuation at $a=1$, where
$v_3(j)=9/2$. This gives the point $E$ in Figure~\ref{fig:joint}.
The remaining cover of degree eight is tame and \'etale on each of
these open disks and hence splits there. In particular, on the
compact graph each lift of $B$ has four directions toward $E$,
and each lift of $E$ has three directions toward the marked zeros.

Before we add the markings, the compact graph of $Y$ is the
complete bipartite graph $K_{4,s}$. Indeed,
the four lines in $\F_3^2$ correspond to the ordinary components.
Up to Frobenius each is an Igusa double cover of the genus-zero
curve $X(M)$, branched at the $s$ supersingular points. Each
ordinary component thus has genus $s/2-1$. In each supersingular
disk the central curve above $D$ is the smooth quartic
$XY^3-X^3Y=Z^4$ of Section~\ref{sec:residue-curves}, of genus
three. Its four points at infinity give one annulus to each of
the ordinary components. These annuli are conjugate and each has
degree $24/4=6$ over the radial interval in the Legendre disk.
Thus each has length $1/8$, with the two parts above $AB,BD$ of
lengths $1/12,1/24$, respectively.

By the splitting just proved, there are $24$ directions at the
central vertex above $D$ over the open disk beyond depth $3/4$.
This gives the last row of the table, with total degree $144s$
above every edge. We find that the genus is
$4(s/2-1)+3s+3(s-1)=8s-7$, which gives $25$ and $73$, respectively.
For this calculation we only needed the chart at depth zero in
the tower.

\subsection{Cyclic level in residue characteristic three}\label{sec:threecyclic}

We now determine the graph for $X_0(N)$ at $3$. Let $N=3^nM$ with
$n\ge1$ and $3\nmid M$. We use the notation of Section~\ref{sec:zero}
for the chain and its ordinary leaves. We write $\mu=\mu_0(M)$,
$c=c(M)$, $g_M=g(X_0(M))$ and $e_i=e_i(M)$ for $i=2,3$. For a
supersingular point $P=(E_*,C_M)$ we put
\[
 J_P=\Aut(E_*,C_M)/\{\pm1\},\quad
 a=a_P=|J_P|,\quad w=\gcd(a,3),\quad b=a/w,\quad
 \ell_*=\frac{1}{4\cdot3^{n-1}} .
\]
The distinction between $w$ and $b$ will be important in the
calculation of the graph. At each unramified root the image of
$J_P$ on the residue curve has order $b$. We will see that the
stabilizer of each edge leading from this root to a vertex of
linking level one is the wild subgroup of order $w$.

To determine how often each stabilizer occurs, we consider the
action of $S_3$ on the $\mu$ cyclic subgroups of order $M$ in
$E_*[M]$. Its orbits correspond to the points $P$. A transposition
fixes $e_2$ subgroups and a three-cycle fixes $e_3$. Indeed, their
lifts act through the quadratic orders generated by a square root
of $-1$ and a primitive cube root of unity, respectively. At each
prime dividing $M$, the eigenlines are counted by the roots of
$X^2+1$ and $X^2+X+1$ modulo the corresponding prime power. The
discriminants are units at the odd primes dividing $M$, so
each eigenline lifts uniquely at these primes.

If $2\mid M$, we use the action of $S_3$ on the three nonzero
points of $E_*[2]$. A transposition fixes one of these points.
The corresponding line does not lift to an invariant line modulo
$4$, since $X^2+1$ has no root modulo $4$. A three-cycle fixes
none of the points. Thus $e_3(M)=0$ for even $M$, and all the
stabilizers have order one or two. If $M>1$ is odd and a
three-cycle fixes a line, a transposition interchanges its two
eigenlines at each prime dividing $M$. Hence for $M>1$
there is no line fixed by both generators.
We thus find $(\mu-3e_2-e_3)/6,e_2,e_3/2$ points with stabilizers
of orders $1,2,3$, respectively. For $M=1$ there is one point
and its stabilizer has order six. In both cases the mass, the
contribution from the wild stabilizers and the number of points
are given by
\begin{equation}\label{eq:threeMass}
 W=\sum_P\frac1{a_P}=\frac{\mu}{6},\qquad
 L_3=\sum_{3\mid a_P}\frac1{a_P}=\frac{e_3}{6},\qquad
 S=W+\frac{e_2}{2}+\frac{e_3}{3}.
\end{equation}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:threecyclic}
Let $n\geq 1$ and $3\nmid M$. The polarized metric graph of
a semistable model of $X_0(3^nM)$ at $3$ is given as follows.

The $2n$ ordinary vertices and the incidence relations at linking
level zero are the same as in Theorem~\ref{thm:zero}. The two end
vertices have weight $g_M$. The weight of $O_k^\pm$ is $I_h$ with
$h=h_U(k)=\min(k,n-k)$, where
\begin{equation}\label{eq:threeI}
 I_h=1+\frac{W(3^{2h-1}+1)-2\cdot3^{h-1}c-2S-4L_3}{4}.
\end{equation}
For $n=1$ the edge above $P$ has length $a$. For $n\ge2$ each
edge above $P$ meeting an ordinary vertex has length $3a\ell_*$,
and each edge joining consecutive roots of types $U$ and $R$ has
length $a\ell_*$. The weights of the roots of types $U$ and $R$
are $2/b-1$ and zero, respectively.

We put $h=h_U(k)$ at $U_k$ and $h=h_R(k)=\min(k,n-1-k)$ at $R_k$.
Before we take the quotient by $J_P$, the trees attached to these
vertices are given by the following table. The third column gives
the total number of vertices at the indicated level for a fixed
root. All vertices at the same level have the same number of
children. The length $\ell$ is that of an edge entering this level.
\begin{equation}\label{eq:threeattachments}
\begin{array}{@{}cclcc@{}}
\toprule
 \textnormal{Root}&\textnormal{Level and range}&\textnormal{Number}&q&\ell/\ell_*\\ \midrule
 U&m<h,\ m\ge1\text{ odd}&4\cdot3^{2m-2}&3&3^{m+\lfloor m/2\rfloor}\\
 U&m<h,\ m\ge2\text{ even}&4\cdot3^{2m-1}&1&3^{m+\lfloor m/2\rfloor}\\
 R&2s+1,\ 0\le s<h&8\cdot3^{2s}&1&3^{s+\lceil s/2\rceil}\\
 R&2s+2,\ 0\le s<h-1&8\cdot3^{2s+1}&0&3^{1+s+\lceil s/2\rceil}\\
\bottomrule
\end{array}
\end{equation}
If $w=3$, the lengths of all the first edges are multiplied by
three. We make the following changes whenever the corresponding
levels occur in the table.
\begin{enumerate}
\item At $U$ the four vertices at level one become elliptic. Each
has nine children in place of $27$. The lengths of the edges leading
to these children and the subtrees attached to them are unchanged.
\item At $R$ six of the eight vertices at level one become rational.
At each of these six vertices we retain one of the three children,
with its incoming edge and subtree unchanged.
\item The other two vertices at level one above $R$ remain elliptic.
We retain all three children of each and multiply the lengths of
the edges leading to them by three. At each of the resulting
vertices at level two we retain one of its three children, with
its incoming edge and subtree unchanged.
\end{enumerate}
If $b=2$, the first branches occur in pairs within each of the
classes described above. We retain one branch from each pair,
without changing its lengths. If $b=2$ and $w=1$, this simply
halves the counts at level one in \eqref{eq:threeattachments},
separately for each ramified field.

The first Betti number of the resulting graph is $(S-1)(2n-1)$.
\end{theorem}

\subsection{The ordinary vertices and the wild Igusa different}

We start the proof of Theorem~\ref{thm:threecyclic} by determining
the part of the graph spanned by the ordinary vertices. At distance
$1\le i\le n$ from the origin of the lattice tree we can take
$[1:0],[0:1]$ and $[1:\pm3^k]$ for $0<k<i$ as representatives of
the orbits on lines. Their sizes are $1,3^i,3^{i-k-1}$, respectively,
where the last number applies to each sign. Indeed, as in
Section~\ref{sec:zero}, the leading unit changes by a square and
every principal unit is a square. The expansion factor in
\eqref{eq:base-slope} is the orbit size multiplied by $3^{n-i}$.
We recover the incidence relations by reducing the lines. Here we
need to keep track of the lines themselves, since distinct lines
can have the same stabilizer modulo a power of three.

Recall that the depths of the roots in the initial disk are
$t_k=3^{1-k}/4$ and $t'_k=1/(2\cdot3^k)$. On the path
$U_k,R_k,U_{k+1}$ and on the two paths $U_k,O_k^\pm$ the absolute
value of the slope is $3^{n-k-1}$. The last edge toward $c_\infty$
has slope one. At the other end, the depth along the path from
$c_0$ increases to $t_0$ with slope $3^n$ and then decreases to
$t_1$ with absolute slope $3^{n-1}$. If $n=1$, the depth increases
to $t_0$ and returns to zero with absolute slopes $3$ and $1$.

We divide the differences of the depths by the corresponding
expansion factors. Before taking the quotient we thus recover
the lengths in \eqref{eq:zero-lengths} for $p=3$. Every element of
$J_P$ preserves the label of each connected line and hence fixes
the whole tree spanned by the ordinary leaves. It follows that the
quotient multiplies each of these lengths by $a$.

It remains to determine the genera of the ordinary components.
By the calculation of the multipliers in Section~\ref{sec:zero},
the curve corresponding to $O_k^\pm$ is the Igusa curve of
exponent $h$ modulo the sign. The separable degree is
$d_h=3^{h-1}$. We have to recompute the different since the two
elliptic values in characteristic zero specialize to the same
supersingular $j$-invariant.

\begin{lemma}\label{lem:threeIgusa}
At $P$ the separable coarse Igusa map has different exponent
\[
 \delta_{h,a}=\frac{\delta_h+(d_h-1)(a+w-2)}{a},
 \qquad
 \delta_h=\frac{3^{2h-1}-1}{2}-d_h .
\]
Consequently the common mixed weight is given by \eqref{eq:threeI}.
\end{lemma}
\begin{proof}
We first work on the framed disk, where the Igusa extension modulo
the sign is totally ramified. Before we take the quotient by the
sign, the first step is tame of degree two. The steps from exponent
$j$ to $j+1$ have degree three and different exponent
$2\cdot3^{2j}$ by \cite[\S12.9]{KM}. We thus obtain $\delta_h$
by transitivity of the different and passage to the quotient by
the sign.

We now compare the two ways of taking the Igusa covering and the
quotient by $J_P$ on complete local rings. On the lower framed disk
the different exponent of the quotient by $J_P$ is $D_a=a+w-2$.
Indeed, we saw in the Legendre coordinate that the nonidentity
elements of order three have ramification number two and the
involutions have ramification number one.

We claim that we obtain the same different exponent on the upper
framed Igusa disk. The group of the covering of the lower framed
disk is $C=(\Z/3^h\Z)^\times/\{\pm1\}$, of order $d_h$. By
functoriality, the action of $J_P$ on the Igusa structures commutes
with $C$. For a parameter $z$ on the upper disk we put
$i(g)=\ord_z(g(z)-z)$. If $\alpha\in J_P$ has order three, then
\[
                  \sum_{u\in C}i(u\alpha)=2d_h .
\]
To see this, we take the norm $f(z)=\prod_{u\in C}u(z)$ as a
parameter on the lower disk. By Weierstrass preparation, the
series $f(X)-f(z)$ is a unit times $\prod_{u\in C}(X-u(z))$.
We substitute $\alpha(z)$ for $X$ and use the fact that the
ramification number on the lower disk is two. This gives the
desired equality.

Since the order of $u\alpha$ is a power of three, it acts trivially
on the tangent line. Each summand is therefore at least two and
the equality shows that each is exactly two. A nonidentity
involution has ramification number one. This proves the claim.
By transitivity of the different in the two directions we obtain
$a\delta_{h,a}+D_a=\delta_h+d_hD_a$, giving the first formula.

The Igusa map is unramified at the cusps, and there are no further
effective elliptic stabilizers on the ordinary locus. The
Riemann--Hurwitz formula now gives
$2I_h-2=d_h(2g_M-2)+\sum_P\delta_{h,a_P}$. We obtain
\eqref{eq:threeI} by substituting \eqref{eq:threeMass} and
$2g_M-2=W-c-e_2/2-2e_3/3$.
\end{proof}

\subsection{The framed attachments}

We now determine the trees attached to the roots before we take the
quotient by $J_P$. At $U_k$ the reduction modulo three of the
group $H_k$ in \eqref{eq:zero-transport} acts by the signs. We thus
obtain the elliptic quotient of the Drinfeld curve with equation
$Y^2=1+4u^4$. The curve at the ramified root is rational.

For the unramified field we take $\omega^2=-1$, $w_2^2=3$, and
for each ramified field we take $\pi^2=3\delta$ with $\delta=\pm1$
and $w_2^2=-1$. The calculations of the intersections, the conjugates
of the representatives and the translation characters in
Section~\ref{sec:zero} only use the invertibility of two and the
fact that the chosen unit is a nonsquare. In particular, for the
unramified vertices that remain at level one the field coefficient
in the decomposition of $\eta^{-1}w_1\eta$ vanishes. This gives four
vertices. In the ramified case we obtain four vertices for each
field. In either case the quaternion component of a representative
with diagonal matrix part identifies the set of labels with
$\F_9^\times/\F_3^\times$.

In the unramified case the intersection with the torus at level
$m>0$ has depth $\lceil m/2\rceil$. For odd $m$ its action on the
residue curve is trivial, and all $27$ labels at the next level
occur as long as that level is in the range of the table. For
even $m$ the action has order three and the quotient is given by
$Y^3+Y=-X^2/2$. The new complementary digit must lie in $\F_3$,
so that we obtain three children after taking the quotient by
translations.

In the ramified case the intersection with the torus has depth
$\lceil m/4\rceil$. For the step $2s+2\to2s+3$ the two parity
calculations in Section~\ref{sec:zero} both give three children.
In one case the translations act freely on one digit and in the
other the next translation character vanishes. The preceding step
also gives three children. This proves the formulas for the numbers
of vertices and their genera in \eqref{eq:threeattachments}.

\subsection{The two projection degrees}\label{sec:three-projections}

To determine the lengths of the edges in \eqref{eq:threeattachments}
we use two projections. We write $F_0$ for the projection to the
initial elliptic curve and $F_k$ for the projection to the elliptic
curve at position $k$ in the chain of cyclic isogenies. At the
latter curve the CM order on a reference branch is maximal.
Consequently we can use $F_k$ to recover the lengths from
Lemma~\ref{lem:threeprofile}. We will use $F_0$ when we pass to
the quotient by $J_P$.

\begin{lemma}\label{lem:three-indices}
The expansion factors on the incoming
edges of \eqref{eq:threeattachments} are
\begin{equation}\label{eq:threeSlopes}
 \begin{array}{@{}ccc@{}}
\toprule
 &F_0&F_k\\ \midrule
 U&3^{n-k-m}&3^{n-m-\lceil m/2\rceil}\\
 R&3^{n-k-1-\lfloor m/2\rfloor}&3^{n-1-m+\lceil m/4\rceil}.\\
\bottomrule
\end{array}
\end{equation}
\end{lemma}
\begin{proof}
For $F_0$ we use the first index in \eqref{eq:annular}, where we
conjugate the initial compact subgroup as in \eqref{eq:zero-slopes}.
For $F_k$ we have to compute the index $[D_m:D_m\cap H_k]$.
We put $r_m=\lceil m/2\rceil$. In the unramified case the three
trace-zero coordinates in the basis $\omega,w_1,\omega w_1$
have depths $m,r_m,r_m$ in $D_m$. In the intersection, the two
off-diagonal entries have depths $k,n-k$ and the diagonal
difference has depth $r_m$. We thus find that the exponent of
three in the index is
\begin{equation}\label{eq:three-index-U}
 (k+n-k+r_m)-(m+2r_m)=n-m-r_m .
\end{equation}
In the ramified case the corresponding depths in the basis
$\pi,w_1,\pi w_1$ are
$\lfloor m/2\rfloor,\lceil m/4\rceil,\lfloor r_m/2\rfloor$.
Their sum is $m$. In the intersection we use the upper entry, the
lower entry divided by three and the diagonal difference. This
gives the exponent
\begin{equation}\label{eq:three-index-R}
 (k+n-k-1+\lceil m/4\rceil)-m=n-1-m+\lceil m/4\rceil .
\end{equation}
In both cases we can subtract the sums of the depths since the
change of coordinates has unit determinant and the determinant-one
equation determines the scalar part with unit derivative.
\end{proof}

By Lemma~\ref{lem:threeprofile}, at maximal CM order the differences
of consecutive depths in the unramified case are $1/4$ at odd
levels and $3/4$ at even levels. In the ramified case they are
always $1/4$. We now divide by the expansion factors for $F_k$
in \eqref{eq:threeSlopes} to obtain the last column of
\eqref{eq:threeattachments}. In particular, we only need the
projections at maximal CM order for this calculation.

\subsection{The order-three action on the residue curves}

We next determine how the trees in \eqref{eq:threeattachments}
change under the action of $J_P$. Suppose first that $w=3$. We
choose a lift $\alpha$ of order three in $\OO_D^\times$ of a
generator of the wild subgroup. For the valuation normalized by
$v_D(3)=2$ we have
\[
 \alpha^2+\alpha+1=0,\qquad
 (\alpha-1)^2=-3\alpha,\qquad v_D(\alpha-1)=1.
\]
These identities still hold after we transport the framing. Since
$\alpha$ reduces to one, it acts trivially on the Drinfeld curve at
depth zero. On the rational curve at the ramified root it fixes
the two points corresponding to the directions of the chain.
An automorphism of the projective line in characteristic three
whose order divides three and which fixes two distinct points is
the identity. Thus the wild subgroup fixes all the first edges.
By \eqref{eq:wildrule} we multiply each of their lengths by three.

We first consider an unramified vertex at level one. We write
$\alpha=A+B w_2$. Then $A\equiv1\pmod3$ and $B$ is a unit.
By the description of the quaternion action in
\cite[Definition~4.3.1 and \S5.6]{Wei} we obtain the following
noncentral translation on $z^3+z=x^4$,
\[
       (x,z)\longmapsto (x+\beta,z+\beta^3x+\gamma),
       \qquad \beta\ne0,\qquad \gamma+\gamma^3=\beta^4 .
\]
The only fixed point is the point at infinity. Here $x$ and $z$
have poles of orders three and four, respectively, so the local
parameter $x/z$ changes to order two. The different exponent is
therefore four, and the quotient has genus one.

For an outgoing edge to be fixed we would need $B\in3\OO_L$ by
the description of the quaternion projection at level two. Since
$B$ is a unit, the $27$ outgoing edges form nine free orbits.
An element fixing an edge farther along one of the branches would
also fix the first outgoing edge on that branch. Thus all subsequent
lengths and genera on a representative subtree are unchanged.

We now consider a ramified field. We write
$\alpha=1+\pi\beta\pmod{\pi^2\OO_D}$ with
$\bar\beta\in\F_9^\times$. Since conjugation by $\pi$ induces
Frobenius on $\F_9$, the identity for $(\alpha-1)^2$ gives
\[
            \operatorname{N}_{\F_9/\F_3}(\bar\beta)=-1/\delta .
\]
As we conjugate by the four initial quaternion representatives,
$\bar\beta$ is multiplied by the four units of norm one. Indeed,
the map $u\mapsto u/u^3$ has kernel $\F_3^\times$. We thus obtain
precisely the four solutions of the norm equation. By
\cite[Definition~4.3.1 and \S5.5]{Wei}, the scalar coefficient of
$\bar\beta$ in the basis $1,\bar w_2$ gives, up to sign, the
translation parameter on $z^3-z=x^2$. The character of the matrix
action of $H_k$ already vanishes at this vertex. Since
$\bar w_2^2=-1$, the scalar coefficient vanishes precisely for
$\bar\beta=\pm\bar w_2$ in the field with $\delta=-1$.

For the six nonzero translations the quotient is rational. The
only fixed point is the point at infinity, which corresponds to
the direction toward the root. The action on the three forward
directions is therefore free. For the two zero translations the
curve remains elliptic and all three edges leading to level two
are fixed. Their lengths are thus multiplied by three.

As in Section~\ref{sec:zero}, we can choose representatives in
$L^\times$ on the quaternion side for the step from level one to
level two. The complementary coefficient of the conjugate of
$\alpha$ therefore still has $\pi$-order one. At level three
the quaternion projection requires this order to be at least two.
Consequently the action on the three successors of each such
vertex at level two is free. This proves the assertions for the
wild subgroup and shows that no further wild stabilizers occur.

Suppose finally that $b=2$. A lift of an involution reduces to a
square root of $-1$ in $\F_9$. On the elliptic curve at the
unramified root it acts by $(u,Y)\mapsto(-u,Y)$, so that the
quotient is rational. On the first directions in
$\F_9^\times/\F_3^\times$ it acts by multiplication by a nontrivial
class of order two. It preserves the two ramified fields. Whenever
the order-three subgroup occurs, the involution normalizes this
subgroup and therefore preserves the distinction between zero and
nonzero translations. We thus obtain the asserted pairs of branches
without any further changes in their lengths or genera.

\subsection{Expansion after descent and the genus identity}

We now return to the projection $F_0$ to determine the expansion
factors of the map to $X_0(M)$. On the tree spanned by the ordinary
vertices, the quotient maps on the source and target of $F_0$
both have slope $a$. Thus the expansion factors of $F_0$ on this
tree are unchanged.

To determine the remaining expansion factors, let $s=t_k$ or
$s=t'_k$ be the depth at which a path leaves the radial interval.
In both cases $s<1/2$. For a disk with center $c'$ of valuation
$s$ and depth $r>s$, the depth of its image under the quotient
by $J_P$ is
\[
             r+(a-w)s+(w-1)\min(r,2s).
\]
Indeed, by the formulas for the Legendre parameter, the difference
between $c'$ and its translate has valuation $s$ for an involution
and $2s$ for a nontrivial three-cycle. The formula follows by taking
the product over the orbit. Let $d_m$ be the expansion factor in
the $F_0$ column of \eqref{eq:threeSlopes}, and let $a_e$ be the
order of the stabilizer of the incoming edge. We thus obtain the
following expansion factor on the quotient,
\[
 \frac{d_m}{a_e}
 \begin{cases}
    w & s<r<2s,\\
    1 & r>2s.
 \end{cases}
\]
By \eqref{eq:threeattachments} and \eqref{eq:threeSlopes}, the
image of the first edge attached to $U$ has length $s$. The
images of the first two edges along a branch at $R$ each have
length $s/2$. The only case in which the expansion factor changes
is thus the second edge at $R$ when $w=3$ and the translation at
the preceding vertex is nonzero. In this case we obtain $3d_m$.

To complete the proof of Theorem~\ref{thm:threecyclic}, we compute
the genus of the graph. The sums of the weights of the vertices in
the two types of trees after descent, including the root, are
\begin{equation}\label{eq:threeTot}
 G_U^{(3)}(h,a)=\frac{3^{2h-1}+w^2}{2a}-1,\qquad
 G_R^{(3)}(h,a)=\frac{3^{2h}-w}{a}.
\end{equation}
Indeed, before we take the quotient the corresponding sums are
$(3^{2h-1}-1)/2$ and $3^{2h}-1$ by \eqref{eq:threeattachments}.
In the unramified case the wild subgroup fixes the root and the
sum of the genera at each positive level is divided by three.
In the ramified case the sum at level one decreases from eight
to two and each later positive contribution is divided by three.
If there is a remaining involution, it pairs the branches at
positive levels and makes the unramified root rational.

The trees corresponding to the $S$ supersingular points have
precisely the $2n$ ordinary vertices in common. Each tree after
the first therefore contributes $2n-1$ to the first Betti number.
For $n\ge2$ we put
\[
 A_n=\sum_{k=1}^{n-1}(3^{2h_U(k)-1}+1),\quad
 B_n=\sum_{k=1}^{n-2}(3^{2h_R(k)}-1),\quad
 C_n=\sum_{k=1}^{n-1}3^{h_U(k)-1}.
\]
We now add the weights in \eqref{eq:threeI} and
\eqref{eq:threeTot}, the weights of the two end vertices and the
first Betti number. We obtain
\[
 g_\Sigma=2g_M+S-1+W(A_n+B_n)-cC_n+2L_3 .
\]
Here $2L_3$ is the sum of the corrections for the wild action on
the ordinary and supersingular components. We pair the terms from
the two halves of the chain to obtain $A_n+B_n=2(3^{n-1}-1)$
and $2C_n=c(3^n)-2$, where $c(3^n)$ is the number of cusps as in
Section~\ref{sec:zero}. For $n=1$ we have $g_\Sigma=2g_M+S-1$.
In both cases we find
\[
 g_\Sigma=1+\frac{4\cdot 3^{n-1}\mu}{12}
    -\frac{c\,c(3^n)}2-\mathbf 1_{n=1}\frac{e_3}{3}
    =g(X_0(3^nM)).
\]
For the last equality we used the fact that there are no elliptic
points of order two at level divisible by $3$ and that $X^2+X+1$
has one root modulo three and none modulo nine. By
\eqref{eq:exhaust} the graph accounts for the full genus. This
completes the proof of Theorem~\ref{thm:threecyclic}.

\begin{example}\label{ex:three81}
For $X_0(81)$ we have $a=6$, $w=3$, $b=2$ and $\ell_*=1/108$.
All eight ordinary vertices are rational, as are the three $U$ roots
and the two $R$ roots. Each ordinary edge has length $1/6$ and
each of the four edges joining consecutive roots has length $1/18$.
The two branches at $U_2$ end in elliptic curves at distance $1/12$.
Each $R$ root carries four first edges of length $1/36$, one ending
in an elliptic curve and the other three in rational curves.

We now contract the rational tails. The total length of the
contracted edges is $8/6+2/18+6/36=29/18$. Each ramified root
then has valence two. After we suppress it the edge to its elliptic
leaf has length $1/18+1/36=1/12$. We thus obtain a stable graph
of genus four with a rational center of valence four and four
elliptic leaves, all at distance $1/12$ from the center.
\end{example}

\subsection{The other level groups at three}

The isomorphism of Section~\ref{sec:sp} is defined before reduction.
For the split Cartan curve it therefore suffices to replace
$(n,M)$ by $(2n,M^2)$ in Theorem~\ref{thm:threecyclic} and to
center the chain as in Section~\ref{sec:sp}. We now explain how
to modify the framed calculation for the two remaining subgroups.
We continue to write $N=3^nM$ with $n\geq 1$ and $3\nmid M$.

\paragraph{Nonsplit Cartan.}
For the nonsplit Cartan curve we take $\mu=M\varphi(M)$,
$c=\varphi(M)$ and $e_i=E_i(M)$ in \eqref{eq:threeMass} and
\eqref{eq:threeI}. Indeed, consider the action of $S_3$ on the
prime-to-$3$ Cartan structures. As in Section~\ref{sec:ns}, we
count the structures fixed by a given generator by counting its
conjugates in the Cartan. For odd $M>1$ the lifts of the two
generators do not commute on the $M$-torsion. Since the Cartan
is abelian, no structure can have stabilizer $S_3$.

For even $M$ a transposition acts nontrivially on $E_*[2]$ and
hence cannot belong to the Cartan subgroup $\F_4^\times$.
A three-cycle, on the other hand, has irreducible polynomial
$X^2+X+1$ modulo two and contributes two fixed cosets at every
power of two, as in Section~\ref{sec:ns}. In particular, for
$M=2$ the two Cartan structures form one orbit with stabilizer
of order three. We thus obtain the same
formulas as for $X_0(N)$ for the numbers of orbits with
stabilizers of orders $1,2,3$. The calculation of the Igusa
different in Lemma~\ref{lem:threeIgusa} applies to a generator
modulo the sign, so both ordinary vertices have weight $I_n$ as
in \eqref{eq:threeI}.

Of the graph in Theorem~\ref{thm:threecyclic} we retain the two
ordinary directions and the central unramified tree, with exponent
$2n$ in $\ell_*$ and $h=n$. The edges to the ordinary vertices
have length $3a_P/(4\cdot3^{2n-1})$. Indeed, the calculation of
the two orbits on lines and the argument with transvections
excluding the noncentral branches in Section~\ref{sec:ns} still
apply. The four remaining unramified labels at level one form
a torsor under the norm-one group of $\F_9$. The wild subgroup
fixes these labels and acts on each Hermitian curve by the same
noncentral translation as before. A remaining involution acts
freely on the four labels and negates the coordinate on the base
of the hyperelliptic cover at the root. This gives precisely the
rule for $U$ in the theorem. As a check, we compute the genus
\[
 2I_n+S-1+\sum_P G_U^{(3)}(n,a_P)
 =1+\frac{2\cdot3^{2n-1}\mu}{12}
      -\frac{c\varphi(3^n)}2-\frac{E_2(M)}2 .
\]
Here we used the fact that the nonsplit torus modulo three has
no element of order three. At level nine the two rational ordinary
leaves disappear upon stabilization. The center then has valence
two, so we obtain two elliptic vertices at distance $1/6$.

\paragraph{A point of order $3^nM$.}
Suppose first that $M>1$. For $M=2$ the three nonzero points
of $E_*[2]$ form one orbit under $\Aut(E_*)$. The stabilizer
of each point has order four. For $M\geq4$ the stabilizer is
trivial. Indeed, the kernel of $1-\alpha$ for a nonidentity
automorphism $\alpha$ is $E_*[2]$ if $\alpha=-1$ and has degree
at most three otherwise, as in Section~\ref{sec:one}. In both
cases the stabilizer has order prime to three. We can therefore
use the calculation of Section~\ref{sec:one} with $p=3$ and
$w_P=4$ for $M=2$ and $w_P=1$ for $M\geq4$. The calculations
with transvections, the two actions on the residue curves and
the recurrence for the genera only require that the residue
characteristic be odd. In the cusp count we use $3^nM\geq6$,
so the sign acts freely on the translation orbits, including
when $M=2$ or $4$.

Suppose now that $M=1$. We have to take the quotient by the full
automorphism group of order twelve. This group fixes the ordinary
labels, so we multiply all the lengths in \eqref{eq:one-core} by
twelve. At the lattice roots the image of the group on the residue
curve has order four. We thus obtain $q(U_0)=0$ by substituting
four in the formula for the weight, and $q(R_0)=0$. If we first
take the quotient by the central sign, we recover the coarse Igusa
generator used in \eqref{eq:threeI}. The genus at $I_{i,u}$ is
therefore $I_{b_i}$ in that formula with $M=1$.

For the attached trees we put $p=3$ in \eqref{eq:one-attached}.
At level one we divide the number of vertices by four and multiply
the lengths of the edges by three. The following description applies
only to the levels in the range of \eqref{eq:one-attached}.

At $U_0$ we obtain six elliptic vertices at level one. Each has
nine children in place of $27$ if the next level occurs. The later
counts are unchanged. At $R_0$ we obtain four vertices at level
one. One remains elliptic and the other three become rational.
At each rational vertex we retain one of the three children without
changing the length of the edge. At the elliptic vertex we retain
all three children and multiply the lengths of their incoming edges
by three. At each of these children we retain three of the nine
successors, with the same edge lengths as before. The subsequent
counts and lengths are unchanged.

To see this, recall that the subgroup of order three is normal and
that the remaining group of order four acts freely on the first
labels before the wild correction. For an unramified label the
conjugate of $\alpha-1$ still has valuation one in the division
algebra. This gives a noncentral translation. For each ramified
field the eight framed labels at level one map two-to-one to
the four classes in $\F_9^\times/\F_3^\times$ used above. Thus
exactly four of the sixteen labels for the two fields have zero
translation. The group of order four acts freely on this set, so
we obtain one elliptic branch. By the criterion on the quaternion
projection at level three, the nine successors form three orbits
wherever the wild subgroup is still present. For instance, for
$X_1(27)$ we have two end vertices of genus six and one elliptic
vertex on a ramified branch. We thus obtain genus thirteen.

We can check the genus calculation for every $n\ge2$. To this end
we first substitute $p=3$, $w=12$ and $W=1/12$ in the formulas
for the tame case. The genus identity of Section~\ref{sec:one}
still holds formally, although the individual weights can be
fractional. The actual weight of an ordinary leaf is
\[
 I_b=\frac{3^{2b-1}-12\cdot3^{b-1}+9}{24},
\]
which is smaller by $1/6$ than the formal weight. There are
$B_n=(h_n-2)/2$ interior lattice roots and $B_n-1$ ramified
roots. The weight of each lattice root increases by $2/3$, and the
contribution at level one at each ramified midpoint decreases from
$4/3$ to one.

The sums of the genera at positive unramified levels agree. Indeed,
the six elliptic curves at level one replace two curves of genus
three, and the next multiplicity decreases from $27$ to nine.
At a ramified root the three rational vertices and the elliptic
vertex at level one have a total of six children and
$3\cdot9+3\cdot3=36$ grandchildren. We thus recover the formal
sum of the genera at level three and at all subsequent levels.
The total change in the supersingular contribution is therefore
\[
 \frac{2B_n}3-\frac{B_n-1}3=\frac{h_n}6 .
\]
This cancels the change on the ordinary leaves. For $n=1$ we have
$X_1(3)\simeq X_0(3)$, and the two rational ordinary vertices
are joined by an edge of length six.

\subsection{The local intersection at three}

We conclude by computing the local coefficient $B_3+T_3$ for
two examples. The formula for the energy in
Section~\ref{sec:arithmetic} also applies in the presence of
wild ramification. We compute $T_3$
by contracting the rational tails after taking the wild quotient.
For the calculation of the energy we retain the vertices met by
the cusps.

As we see from the terms $w^2$ and $w$ in \eqref{eq:threeTot},
the coefficients after descent need no longer be proportional
to $1/a_P$. We can still use \eqref{eq:bridge} to compute the
contributions of the attached trees. We then contract these trees
and solve the remaining Laplacian equation with the potential at
one vertex fixed to zero. By uniqueness, corresponding vertices
in copies with the same stabilizer type have the same potential.
It therefore suffices to keep one copy of the remaining graph
for each stabilizer type and to multiply its conductances and
vertex coefficients by the number of copies.

For $X_0(81)$ we recover the stable graph of \cite{McM}, see
Example~\ref{ex:three81}. We work on the tree before contraction
to retain the vertices met by the two cusps. Along the path
$\mathcal P$ from $c_0$ to $c_\infty$, the successive edge lengths
and the sums of $K$ on the sides containing $c_0$ are
\[
 \begin{array}{@{}crrrrrr@{}}
\toprule
 \ell_e&1/6&1/18&1/18&1/18&1/18&1/6\\
   P_e&-1&-1&1&5&7&7\\
\bottomrule
\end{array}
\]
with $d=6$. Off this path the absolute value of the current is
one on the edges to the six side leaves, the eight ramified
leaves and the two unramified leaves. We thus find
\[
 E_3(0,\infty)=\sum_{e\in\mathcal P}\ell_e P_e(P_e-6)
                   +\frac66+\frac8{36}+\frac2{12}=\frac{71}{18},
 \qquad R_3=\frac59 .
\]
The rational tails have total length $T_3=29/18$. We thus obtain
$B_3=-11/18$ and $B_3+T_3=1$.
In particular, the local coefficient changes sign when we include
the contribution of the rational tails.

\begin{example}[Two stabilizer orders at the same prime]\label{ex:63}
We conclude with $X_0(63)$. At $3$ the prime-to-$3$ part of the
level is seven. We have $\mu=8$, $e_2=0$ and $e_3=2$, so there
are two supersingular points, of indices one and three. The
corresponding roots $U,U'$ both have genus one. They meet the
same four rational ordinary vertices, with edge lengths $1/4$
at $U$ and $3/4$ at $U'$. We thus obtain a graph of genus five.
The canonical divisor has coefficient four at each of $U,U'$
and zero at the four ordinary vertices.

For the centered divisor $Z_3$ the two distinguished ordinary
vertices have coefficient $-4$. We take the potential to be
$-3/4$ at these vertices and zero at the other two ordinary
vertices. The potentials at $U,U'$ are then $-1/8,3/8$,
respectively. Indeed, each distinguished vertex has outgoing
current $4(-3/4+1/8)+(4/3)(-3/4-3/8)=-4$, and we check the
remaining equations by substitution. We thus obtain an energy of
seven. For a unit flow between the distinguished vertices the two
intermediate roots have the same potential by antisymmetry. The two
parallel paths of lengths $1/2,3/2$ therefore give
\[
 R_3=3/8,\qquad B_3=(5^2-1)\cdot3/8-7=2,\qquad T_3=0 .
\]
At $7$ we can apply Theorem~\ref{thm:zero} with $M=9$.
The curve $X_0(9)$ has genus zero and $e_2(9)=e_3(9)=0$.
Since $W=6\mu_0(9)/12=6$, the two ordinary vertices are joined
by six parallel edges of length one. We thus find
\[
 R_7=1/6,\qquad B_7=(5^2-1)/6=4,\qquad T_7=0 .
\]

\end{example}

\Needspace{20\baselineskip}

\section*{Local coefficients in the examples}
\addcontentsline{toc}{section}{Local coefficients in the examples}
We summarize the calculations for the examples in the preceding
sections. In each case we use the two cusps $c$ and $b$ chosen
there and compute the integral $E_p(c,b)$ before contracting the
rational tails. In the notation of Proposition~\ref{prop:twocusp},
the local coefficient is $B_p+T_p=(2g-2)R_p-E_p(c,b)+T_p$. Note that for $X_0(81)$ this coefficient
changes sign when we include the contribution of the rational tails.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Curve & $p$ & $g$ & $R_p$ & $E_p(c,b)$ & $T_p$ & $B_p+T_p$\\
\midrule
$X_0(37)$ & 37 & 2 & $1/3$ & $-1/3$ & 0 & 1\\
$X_0(5^5)$ & 5 & 288 & $11/625$ & $-191594/1875$ & $12/625$ & $210572/1875$\\
$X_1(125)$ & 5 & 536 & $7/1250$ & $-1980127/1250$ & 0 & $1987617/1250$\\
$X_{\spc}(25)$ & 5 & 48 & $9/125$ & $-4667/750$ & $12/125$ & $1963/150$\\
$X_{\nsc}(25)$ & 5 & 32 & $1/50$ & $-961/150$ & 0 & $1147/150$\\
\midrule
$X_0(81)$ & 3 & 4 & $5/9$ & $71/18$ & $29/18$ & 1\\
$X_0(63)$ & 3 & 5 & $3/8$ & 1 & 0 & 2\\
$X_0(63)$ & 7 & 5 & $1/6$ & $-8/3$ & 0 & 4\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{9\baselineskip}

\end{document}